\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage[a4paper,textwidth=159mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{10,72,86}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdfauthor={Wenxuan Chen},pdflang={en},
 pdftitle={The Generalized Riemann Hypothesis for Weight Two Newforms, Their Symmetric Powers and Rankin-Selberg Convolutions},
 pdfsubject={Automorphic L-functions and arithmetic geometry}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\OO}{\mathcal O}

\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathbb F}
\newcommand{\Qbar}{\overline{\mathbb Q}}

\newcommand{\dd}{\mathrm d}
\newcommand{\HH}{\mathbb H}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\clip}{clip}
\newcommand{\oaurl}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/build/main.tex}
\newcommand{\oapdf}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip8pt\begin{center}\large
 \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip8pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\title[Zeros of weight two $L$-functions]{%
The Generalized Riemann Hypothesis\\
for Weight Two Newforms, Their Symmetric Powers\\
and Rankin--Selberg Convolutions}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{20 December 2026}
\begin{document}
\begin{abstract}
\normalsize
We prove the generalized Riemann hypothesis for the completed
Rankin--Selberg convolution of any two symmetric powers of classical
holomorphic cuspidal newforms of weight two, twisted by any Dirichlet
character. We allow arbitrary levels, nebentypus characters and
coefficient fields. The forms may coincide or have complex
multiplication, and either exponent may be zero. We compute
the pole order and remove a completed zeta factor for each matching
pair of cuspidal constituents. The proof extends the arithmetic
restriction method of OpenAI to abelian varieties with real
multiplication. We construct the local comparisons on one family,
recover the two Frobenius actions at the same prime and obtain
the zero theorem from an inequality on two short intervals.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Let $f$ and $g$ be normalized holomorphic cuspidal newforms of
weight two over $\Q$. They may coincide. Write $N_f,\epsilon_f$
for the level and nebentypus of $f$, and similarly for $g$.
Use the unitary normalization. Thus at $p\nmid N_f$ the two
parameters of $\pi_f$ are the roots of
\begin{equation}\label{in:roots}
             Z^2-a_p(f)p^{-1/2}Z+\epsilon_f(p)=0.
\end{equation}
For $m,n\ge0$ and any Dirichlet character $\xi$ we consider
the local parameters at all places
\begin{equation}\label{in:P}
        P=\Sym^m\pi_f\otimes\Sym^n\pi_g\otimes\xi .
\end{equation}
A zeroth power is the trivial line. Throughout, $\xi$ denotes
the primitive Hecke character inducing the specified Dirichlet
character. Thus artificial zeros from deleting Euler factors
at primes dividing an enlarged modulus do not enter the question.

We allow all levels, coefficient fields and nebentypus characters
occurring in weight two. Thus $\epsilon_f(-1)=\epsilon_g(-1)=1$,
whereas $\xi$ may have either parity. The two traces are
evaluated at the \emph{same} prime.

\begin{theorem}\label{thm:main}
Let $P$ be as in \eqref{in:P} and let $e$ be the number of
contragredient pairs of cuspidal constituents in \eqref{au:e}.
For every such $P$ the function
\begin{equation}\label{in:result}
              G(s,P)=\frac{\Lambda(s,P)}{\Lambda_\Q(s)^e}
\end{equation}
is entire of order at most one. The only possible poles of
$\Lambda(s,P)$ are at $0$ and $1$, of order $e$ at each.

Every zero of $\Lambda(s,P)$ and every zero of $G(s,P)$ has
real part $1/2$. Equivalently, in arithmetic normalization the
line is $\Re s=(m+n+1)/2$.
\end{theorem}

Taking $n=0$ gives a single symmetric power, including the
newform itself for $m=1$. No coprimality between the levels
or conductors is required.

Twisting the two forms first by $\chi$ and $\psi$ replaces $\xi$
by $\xi\chi^m\psi^n$, by an identity on local parameters before
taking inertia invariants. The proof uses the arithmetic intersection theory
of \cite{OA}, in the version specified in the bibliography.
We give the construction for higher dimensional factors in
Appendices~\ref{geo:main}--\ref{cr:main} and assemble the proof
in Section~\ref{sec:scope}.

\subsection{Relation to the elliptic case}
There is a useful independent argument for a subfamily.

\begin{corollary}\label{in:old}
Suppose each modular abelian variety attached to a form occurring
with positive exponent is geometrically isogenous to a product
of elliptic curves. Then the zero assertions of
Theorem~\ref{thm:main} follow from \cite[Theorem 1.3]{NF} and
the scalar Riemann hypothesis in \cite{OA}. This includes all
CM forms, forms with rational Fourier coefficients, and their
Dirichlet twists, in either position.
\end{corollary}

\begin{proof}
For a positive exponent take the component of the Tate module
cut out by the given coefficient embedding. After a finite
extension it is a summand of a sum of elliptic Tate modules.
The tensor construction with the finite twist is therefore
of the required kind. More precisely, take the linear dual of
the covariant tensor with the twist included, and use geometric
Frobenius on that dual. Its eigenvalues are those of arithmetic
Frobenius on the original tensor, of weight $m+n$. Symmetrizers
are defined in characteristic zero, and the twist becomes trivial
after finite extension. This verifies the pure subquotient
hypothesis of \cite{NF}, also for the empty tensor.
The exponent supplied there equals $e$ by the order at $1$
in Proposition~\ref{au:split} and Lemma~\ref{au:local}.
Complete and reflect as in Theorem~\ref{win:criterion}. For
$\Lambda_\Q$ use the Dedekind statement of \cite[Lemma~3.20]{OA} at $\Q$. The CM assertion follows from
Lemma~\ref{tr:types}. A finite twist has the same restriction
after a finite extension, so the argument applies to it as well.
\end{proof}

\subsection{What the exponent measures}
A non-CM form with one positive power and one zeroth power
has $e=0$ for every twist. For two positive powers of non-CM
forms, Proposition~\ref{au:twist} gives an explicit test involving
the orientation of the twist. For example, if $g=f\otimes\eta$
and $m=n=1$, the exceptional twist is
$\xi=(\eta\epsilon_f)^{-1}$. In that case the quotient is
the completed adjoint function of $f$.

For a CM form with trivial central character, $\Sym^2\pi_f$
has two constituents, the quadratic character and an induced
cuspidal representation. Each is self-dual. Taking two copies
and $\xi=1$ gives $e=2$. Thus even when the forms coincide the
pole need not be simple. For $m=n=0$ we recover the completed
Dirichlet function, with $e=1$ precisely for the trivial character.

\begin{example}[The two embeddings at level 23]\label{in:23}
Take the orbit $23.2.\mathrm{a}.\mathrm{a}$ in \cite{LMFDB}.
It has trivial character, no CM and coefficient field
$E=\Q(\sqrt5)$. With $\beta=(1+\sqrt5)/2$, the two forms have
second coefficients $-\beta$ and $-(1-\beta)$. Their squares
are distinct. The forms cannot be twists: a twist relating them
would be quadratic by their central characters, and unramified
at $2$ since both parameters there are unramified. Thus for the
two embeddings, $m=n=1$ and every $\xi$, one has $e=0$ and the
coefficient of the test at $p$ is
$\xi(p)\operatorname{N}_{E/\Q}(a_p(f))/p$ before the smoothing
weight. At $2$ the untwisted value is $-1/2$.
Moreover the centre in Lemma~\ref{tr:types} contains
$a_2(f)^2=1+\beta$ by \cite[Theorem (5.3)]{RibetAV}.
Hence $D=E$ and the surface is geometrically simple. This
example needs the two real embeddings in the construction of
Section~\ref{sec:scope}.
\end{example}

\subsection{Proof strategy and earlier work}
Newton and Thorne \cite{NT} supply the individual non-CM
symmetric powers. The Rankin--Selberg theory of the resulting
cuspidal pairs gives meromorphic continuation. For non-CM forms
with $\max(m,n)\ge1$,
Thorner \cite[Theorem~1.1 and Corollary~1.2]{Thorner} proves
zero-free regions near $1$ for these convolutions, separating
the character factor in the case of equal powers of forms
related by a twist. One point in
passing to \eqref{in:result} is that a pole count at one does not
by itself permit division at the critical zeros of $\Lambda_\Q$.
We split off the trivial representation locally on every
matching pair before using any estimate for primes.

The geometric starting point is the theory developed for
elliptic curves in \cite{OA}. The case of two geometrically nonisogenous non-CM elliptic
curves over $\Q$, other than the trivial character on the two
zeroth powers, was treated in \cite[Theorem 1.3]{JF}.
The interpolation argument of \cite[\S11]{NF} works with
general compact phase groups. We use the subgroup generated
by the rotations that actually occur. Its fixed space has
the right dimension by comparison at $s=1$. This avoids any
classification of joint Sato--Tate groups.

Section~\ref{sec:windows} passes from nonnegative tests to signed
prime sums by averaging over thresholds. The scalar error has a
one-sided bound. Landau's argument turns this into absolute
integrability after damping. Two incommensurable lengths avoid
all zeros of the smoothing multiplier. Section~\ref{sec:inter}
derives the test from interpolation. Section~\ref{sec:transport}
treats the descent of a marked embedding, including the sign
or complex scalar introduced by the multiplicity space.
Section~\ref{sec:scope} puts the two forms on a single
restriction family. In particular the quotient by a width
decrement is taken before testing local independence. This order
is essential even for a pair of linear conditions. The appendices
give the geometric calculations in the order they are used. Line references to
\cite{OA} use the fixed source in the bibliography.
\tableofcontents

\section{The completed product and its polar part}\label{sec:auto}

\subsection{Cuspidal constituents}
Write $\omega_f=\epsilon_f$ for the central character of $\pi_f$.
Use the following list $\mathcal A_m(f)$ of unitary cuspidal
representations, counting occurrences. For $m=0$ the list
consists of $\one$. If $f$ has no CM and $m>0$, it consists of
$\Sym^m\pi_f$. This representation exists and has the prescribed
parameters at \emph{every} place by Newton and Thorne
\cite[Theorem A]{NT}, with $F=\Q$ and $n=m+1$. Discrete series
at infinity suffices here. Its central character is
$\omega_f^{m(m+1)/2}$.

In the CM case write $\pi_f=I_E(\alpha)$, with $E$ imaginary
quadratic, $I_E$ quadratic automorphic induction, $\alpha$ the
unitarization of the Hecke character of $f$, and $\alpha^c$ its
conjugate under $\Gal(E/\Q)$. See \cite[\S4]{Ribet} and
\cite[Lemma 5.1.2, (5.1.1)]{BLGG} for the CM description and
the local induction formula, respectively. We compute the
determinant directly. Denote the quadratic character by
$\delta_E$. The list contains
\begin{equation}\label{au:cm}
 I_E\big(\alpha^{m-b}(\alpha^c)^b\big)\quad(0\le b<m/2)
 \quad\text{and, for even }m,\quad
        (\omega_f\delta_E)^{m/2}.
\end{equation}
Indeed, in the two inducing lines the monomials with indices $b$
and $m-b$ are interchanged by the other coset. A matrix exchanging
the two lines with entries $u,v$ has determinant $-uv$ and acts
on their symmetric product by $uv$. This proves the factor
$\delta_E$ in the middle term directly. The inducing character
in each pair has nonzero angular weight $\pm(m-2b)$ at infinity.
Its conjugate is different and the two infinity weights are
distinct. Thus the local induction at infinity is regular and
\cite[Lemma~5.1.2]{BLGG} gives a cuspidal induction.
The calculation is an identity of Weil parameters, also at split
places where induction means a sum. It specifies the full symmetric
power at ramified places. All the resulting central characters
are trivial on the diagonally embedded positive reals.

Define the integer
\begin{equation}\label{au:e}
 e=\#\{(A,B)\in\mathcal A_m(f)\times\mathcal A_n(g):
                         B\otimes\xi\simeq A^\vee\}.
\end{equation}
It can be read off from the lists. For two induced blocks an
isomorphism requires the same quadratic field. Indeed a nontrivial
quadratic self twist has to be trivial on the inducing field by
restriction to the two characters, whose ratio has infinite order.
For $A=I_E(\beta)$ and $B=I_E(\gamma)$ a match is equivalent to
\[
 \gamma\cdot(\xi\circ\operatorname{N}_{E/\Q})
            \in\{\beta^{-1},(\beta^c)^{-1}\}.
\] These assertions
also follow by restriction of the associated Galois representations,
after the common normalization, and strong multiplicity one.
A non-CM positive power cannot pair with an induced block. Equality
of ranks would force the power to be one and the representation
would admit a quadratic self twist.

\subsection{Completion}
We use $W_{\Q_p}\times\SL_2(\C)$ for the local parameters at
finite places, or equivalently Weil--Deligne pairs $(r,N)$.
The local factor is formed on $(\ker N)^{I_p}$, where $I_p$ is
inertia. In a tensor product one first takes
$N_1\otimes1+1\otimes N_2$. We choose the reciprocity convention
giving \eqref{in:roots} at the good primes. Write
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$. Set
\[
 \Lambda(s,P)=q(P)^{s/2}L_\infty(s,P)\prod_p L_p(s,P),
 \qquad \Lambda_\Q(s)=\Gamma_\R(s)\zeta(s),
\]
where $q(P)$ is the conductor of the tensor parameter. We leave
the poles of $\Lambda_\Q$ in place.

\begin{lemma}\label{au:local}
Every individual finite and archimedean factor of $P$ and of
$P^\vee$ is holomorphic and nonzero on $\Re s>0$.
\end{lemma}
\begin{proof}
The two original representations are tempered at all finite
places by \cite[Theorem 1]{Blasius}. Boundedness on the Weil group
in the product description persists under the operations defining
$P$. On a constituent with auxiliary $\SL_2$ highest weight $a$,
the kernel of monodromy contributes reciprocal roots of modulus
$p^{-a/2}$ before taking inertia invariants. At infinity the
restriction to $\C^\times$ is a sum of angular characters. A
nonzero pair of opposite weights $\pm k$ contributes
$\Gamma_\C(s+|k|/2)$, and a real line contributes
$\Gamma_\R(s)$ or $\Gamma_\R(s+1)$. This proves the claim, also
for the dual.
\end{proof}

\begin{proposition}\label{au:split}
For all the data of \eqref{in:P} the quotient
$G(s,P)=\Lambda(s,P)/\Lambda_\Q(s)^e$ is entire of order at most
one and is nonzero at $0,1$. It satisfies
\[
       G(s,P)=\varepsilon(P)\,G(1-s,P^\vee),\qquad
       |\varepsilon(P)|=1,\qquad
       G(s,P^\vee)=\overline{G(\bar s,P)} .
\]
\end{proposition}
\begin{proof}
Take all products $A\times(B\otimes\xi)$ from the two lists.
Local Langlands compatibility for $L$- and $\varepsilon$-factors
\cite[Theorem 4.4, (4.8)--(4.9)]{Arthur} identifies the product
of their completions with $\Lambda(s,P)$. In particular the
conductor exponents add under direct sums. By Rankin--Selberg
theory in the normalization of \cite[\S\S3.1--3.2, (3.8)]{HT},
a nonmatching pair gives an entire function of order at most one
nonzero at $1$. A matching pair has simple poles at $1,0$ and
no others. There is no imaginary displacement of these poles
because of the normalization on positive reals. These facts give
the asserted order at $1$, the functional equation and, by
unitarity, the conjugation identity.

To establish entireness after division even at zeros of $\Lambda_\Q$,
split each matching pair as a direct sum at every place.
For a character the product is just $\one$. For
$A=\Sym^r\pi_f$ with $f$ non-CM, the Clebsch--Gordan identity gives
\begin{equation}\label{au:cg}
 A\otimes A^\vee=\bigoplus_{j=0}^r
                    \Sym^{2j}\pi_f\otimes\omega_f^{-j}
                  \quad\text{on parameters}.
\end{equation}
For $A=I_E(\beta)$ the two diagonal endomorphisms and the two
off-diagonal ones give respectively
\[
 A\otimes A^\vee=\one\oplus\delta_E\oplus I_E(\beta/\beta^c).
\]
The last induction is cuspidal by its angular weight. In each
case the displayed trivial line accounts for precisely one
$\Lambda_\Q$. All remaining standard completions are entire of
order at most one. These identities apply to the monodromy as
well, since they are representation identities before taking
invariants. The finite product of the remaining entire factors
has order at most one. Reflection gives nonvanishing at zero.
\end{proof}

\begin{corollary}\label{au:invariants}
Put $w=m+n$ and
$V=\Sym^m R_f\otimes\Sym^n R_g\otimes\xi_\ell$ in the arithmetic
normalization. Then
\[
 e=\begin{cases}
 \dim(V\otimes\chi_\ell^{-w/2})^{\Gal(\Qbar/\Q)},&w\text{ even},\\
 0,&w\text{ odd}.
 \end{cases}
\]
Here $R_f,R_g$ are the covariant Galois representations,
$\chi_\ell$ is cyclotomic and $\xi_\ell$ uses arithmetic Frobenius.
\end{corollary}
\begin{proof}
For odd $w$ the element $-1$ of the complex Weil subgroup acts
by $-1$ on the entire tensor at infinity. A matching pair would
contribute a trivial line there. For even $w$ form the same
lists on the Galois side from the arithmetic symmetric powers,
using in the CM case the two inducing monomials and the
middle line. The blocks are absolutely irreducible, by the
density argument in the next proof for non-CM powers and the
distinct infinity types of the inducing characters in the CM
case. A pair $A_\ell,B_\ell$ contributes one invariant exactly
when $B_\ell\otimes\xi_\ell\simeq A_\ell^\vee\otimes\chi_\ell^{w/2}$,
by Schur's lemma. This equality is equivalent to a match
in \eqref{au:e}: compare the unramified polynomials, cancelling
$p^{n/2}$ on either side, and apply Chebotarev and strong
multiplicity one in the respective directions.
\end{proof}

\subsection{Recognizing a twist}
\begin{proposition}\label{au:twist}
If $m,n>0$ and neither form has CM, then $e=1$ precisely when
\begin{equation}\label{au:character}
 m=n,\qquad \pi_g\simeq\pi_f\otimes\eta,\qquad
                    (\eta\epsilon_f)^m\xi=1
\end{equation}
for a Dirichlet character $\eta$. In every other such case $e=0$.
\end{proposition}
\begin{proof}
A match requires $m=n=r$ by rank. Use the covariant
two-dimensional Galois representations $R_f,R_g$ and fix
$\overline{\Q}_\ell\simeq\C$. Their determinants are
$\chi_\ell\epsilon_f,\chi_\ell\epsilon_g$, with $\chi_\ell$
cyclotomic. At good primes the unitary dual of $\pi_f$ is
$\pi_f\otimes\epsilon_f^{-1}$. Thus Chebotarev and semisimplicity
give
\[
    \Sym^r R_g\simeq\Sym^r R_f\otimes\epsilon_f^{-r}\xi^{-1}.
\]
Both projective images are Zariski dense in $\mathrm{PGL}_2$.
Indeed the representations stay irreducible on every open
subgroup \cite[Proposition (4.4)]{Ribet}, whereas the identity
component of a proper algebraic subgroup of $\mathrm{PGL}_2$ is
solvable and fixes a point on the projective line. This also proves
absolute irreducibility of the symmetric powers on open subgroups.

The projectivized symmetric power embeds $\mathrm{PGL}_2$ for
$r>0$. Projectivizing the isomorphism therefore normalizes its
image. Every algebraic automorphism of $\mathrm{PGL}_2$ is inner,
so after conjugation $R_g=R_f\otimes\eta$ for a scalar character.
Its square is $\epsilon_g/\epsilon_f$, hence it has finite order.
Class field theory and strong multiplicity one give the indicated
automorphic twist. The resulting self twist of $\Sym^r R_f$ is
trivial by Schur's lemma on the kernel of the twisting character.
This proves the last equality in \eqref{au:character}. Conversely,
the three conditions give the match directly.
\end{proof}

\section{A test on two intervals}\label{sec:windows}

Here is the analytic part of the argument. Only first powers of
primes will enter the inequality. This allows us to compare two
intervals using a single crossing at each prime.

\subsection{The inequality}
Let $S$ be a finite set of primes containing all ramified primes of $P$. Let $H$ be a compact matrix group,
with Haar probability $dx$, and let $h_p$ for $p\notin S$ have
specified Borel laws on $H$. The set $S$, the group and the laws are
fixed for both lengths and all test parameters. Expectations are taken separately at
each prime. Write $U$ for a continuous finite dimensional unitary representation with
\begin{equation}\label{win:match}
              \Tr U(h_p)=\Tr P_p\quad\text{almost surely}.
\end{equation}
Here and below $P_p$ in a trace at a good prime denotes its
unitary Frobenius class. For a bounded nonnegative Borel function $Q$ on
$\R\times H$ of compact support set
\[
 m(Q)=\int Q(t,x)\,dt\,dx,\qquad M(Q)=\int e^t Q(t,x)\,dt\,dx,
\]
\[
 \mathcal B(Q)=
 \sum_{p\notin S}\log p\int e^t Q(t,x)\,
            \E Q(t+\log p,xh_p)\,dt\,dx .
\]
The sum is finite. We use $\clip(v)=\min(1,\max(0,v))$.

\begin{definition}[The two-interval bound]\label{def:windows}
Fix $d_1,d_2\in(0,\log 2)$ with $d_1/d_2$ irrational. For each $d\in\{d_1,d_2\}$ use
$I=(0,d)$ and $J=(X,X+d)$ for $X>d$. A test on the band
$(T,T+d)$, $T=0,X$, is
\[
 Q_T(t,x)=e^{-T/2}\one_{(T,T+d)}(t)\,\clip(l(x)-r)
\]
where $l$ is real affine in the real and imaginary matrix entries
of the given embedding of $H$ and $r\in\R$. Also admit zero and
the full height. Each test has a nonnegative cost $c_T$, measurable in $r$, uniformly bounded
for the two constant choices and satisfying
\begin{equation}\label{win:cost}
 \int_{-B}^B c_T(l,r)\,dr\ll_{d,B,l}1\qquad(B>0),
\end{equation}
uniformly in $T$. Infinite cost is allowed on a null set of levels.
For any two finite cost tests, $Q=Q_0+Q_X$ satisfies
\begin{equation}\label{win:two}
              \mathcal B(Q)\le m(Q)M(Q)+c_0+c_X .
\end{equation}
\end{definition}

This is a one-sided inequality for nonnegative functions. It involves
neither an error term for a signed prime sum nor a choice of
conjugation invariant local laws.

\begin{lemma}[Averaging thresholds]\label{win:hinge}
Let $v$ be a real or imaginary part of a matrix coefficient of a
finite dimensional unitary representation of $H$. For some $\delta>0$
the functions $1/2\pm\delta v$ are means of random test shapes
$\clip(l-r)$ and constants, with expected costs bounded independently
of $T$.
\end{lemma}
\begin{proof}
The restrictions of real coordinate polynomials form a dense
algebra in $C(H,\R)$. Its complexification is stable under
translations and translations preserve a degree bound. Convolution
with an irreducible character times the dimension, with the
appropriate conjugation, therefore preserves the algebra. By Schur
orthogonality its image on $C(H,\C)$ is the finite dimensional
space of coefficients of that irreducible representation. Density
gives the entire space. Thus $v$ is a real polynomial on $H$.

By polarization this polynomial is a finite sum of $q(l)$, where
$q$ is a polynomial in one variable and $|l|\le 1/2$ after rescaling.
There is a polynomial $b$ such that
$\int_{y-1}^y b(r)\,dr=q'(y)$, since averaging over this interval
is triangular with unit diagonal on the monomials. Differentiation gives
\[
        q(y)=C+\int_{-2}^2 b(r)\clip(y-r)\,dr,\qquad |y|\le1/2 .
\]
For negative coefficients use $1-\clip(y-r)=\clip(1-y+r)$.
The resulting expression is a constant plus a positive mixture
of finite mass with bounded densities on bounded intervals. Apply
this to both $v$ and $-v$. After multiplication by a sufficiently
small $\delta$ and addition of $1/2$, the constant is nonnegative
and its sum with the mass is at most one. Complete to a probability
with the two constant tests. Equation~\eqref{win:cost} gives the
asserted expectation.
\end{proof}

\subsection{The scalar term}
Put $f_d(t)=e^{t/2}\one_{(0,d)}(t)$ and define
\begin{align}
 K_d(v)&=\int_{\R} f_d(t)f_d(t+v)\,dt,\nonumber\\
 \Phi_d(z)&=\int_{\R} K_d(v)e^{-zv}\,dv
   =\prod_{\pm}\frac{e^{d(1/2\pm z)}-1}{1/2\pm z}.\label{win:phi}
\end{align}
Values at removable singularities are understood. In particular
$\Phi_d(1/2)=d(e^d-1)$. For coefficients $b_p$ write
\[
 S_b(X)=\sum_{p\notin S}(\log p)p^{-1/2} b_p K_d(X-\log p).
\]
The support of every summand lies in $X>0$. Let
\[
 F(X)=S_1(X)-\Phi_d(1/2)(e^{X/2}+e^{-X/2}).
\]

\begin{lemma}\label{win:scalar}
Under the bound in Definition~\ref{def:windows}, $F(X)\le C_d$ on $[0,\infty)$
and $\int_0^\infty |F(X)|e^{-\sigma X}\,dX<\infty$ for every
$\sigma>0$. The Riemann hypothesis for $\zeta$ follows.
\end{lemma}
\begin{proof}
Use two full heights. Since $d<\log 2$, only a shift from $I$ to $J$
contributes. For $l=\log p$ its time integral is
\[
 e^{-X/2}\int_I e^t\one_J(t+l)\,dt=e^{-l/2}K_d(X-l).
\]
The cross terms of $mM$ give precisely the two exponentials
subtracted in $F$. Each diagonal term is $d(e^d-1)$. This gives
the bound for $X>d$, and the remaining compact interval is harmless.

Write $D_\zeta=-\zeta'/\zeta$. On $\Re s>1$,
\[
     \sum_{p\notin S}(\log p)p^{-s}=D_\zeta(s)-R_S(s),
\]
where $R_S$ comprises all higher powers and the omitted first
powers. It is holomorphic on $\Re s>1/2$ by absolute convergence.
For $\Re z>1/2$ the Laplace transform of $F$ is
\begin{equation}\label{win:landau}
 \Phi_d(z)(D_\zeta(1/2+z)-R_S(1/2+z))
 -\Phi_d(1/2)\left(\frac1{z-1/2}+\frac1{z+1/2}\right).
\end{equation}
This expression is analytic near every point of the positive real
axis. The pole at $1/2$ cancels and $\zeta(s)$ has no real zeros
in $(1/2,1)$ by the alternating series.

For clarity, apply Landau's argument to $G=C_d-F\ge0$, taking
$C_d\ge0$. If its Laplace integral had positive abscissa of
convergence $\sigma_0$, the continuation just obtained would give
a Taylor disk centred at $a>\sigma_0$ reaching to the left of
$\sigma_0$. In the variable $a-z$ its coefficients are
$\int_0^\infty X^j e^{-aX}G(X)\,dX/j!$. Summing at a positive
argument reaching past $\sigma_0$ and using monotone convergence
contradicts that abscissa. This proves the integrability assertion
since $|F|\le G+C_d$.

Thus \eqref{win:landau} is holomorphic on $\Re z>0$. The zeros
of $\Phi_d$ there are $1/2+2\pi i n/d$ for $0\ne n\in\Z$.
The two lengths have disjoint such sets. Hence $D_\zeta$ has no
pole in $\Re s>1/2$ except at one. Reflection gives the assertion.
\end{proof}

\subsection{The trace}
\begin{theorem}\label{win:criterion}
Suppose \eqref{win:match} and the bound of Definition~\ref{def:windows} hold.
Then the conclusions about zeros in Theorem~\ref{thm:main} hold,
and $\dim U^H=e$.
\end{theorem}
\begin{proof}
Let $W$ be the orthogonal complement of the fixed space in $U$,
and $c=\dim U^H$. Each coefficient of $W$ has Haar mean zero.
Choose real or imaginary parts $v,w$ of entries of $W$ and
independently draw shapes on the two intervals with means
$1/2+\delta v$ and $1/2\pm\delta w$. Use a common $\delta>0$
from Lemma~\ref{win:hinge}. Take expectations in \eqref{win:two}.
Independence gives the product of the means in the two cross
terms of $mM$ and in $\mathcal B$. The same-interval terms of
$mM$ are bounded by the corresponding full heights. Right
invariance kills the linear terms. With
$b_p=\int_H v(x)\E w(xh_p)\,dx$ this gives
\[
                 F(X)/4\ \pm\ \delta^2 S_b(X)\le C_{d,v,w}.
\]
It follows that $S_b$ is absolutely integrable with every positive
exponential damping. By unitarity,
\[
  \sum_{i,j}\overline{W_{ij}(x)}\,W_{ij}(xh_p)=\Tr W(h_p).
\]
Expansion into real and imaginary parts proves the same assertion
for $b_p=\Tr P_p-c$. The bounded range $0\le X\le d$ causes no
difficulty in either calculation.

The Laplace transform is now holomorphic on $\Re z>0$. Initially
on $\Re z>1/2$ it equals
\[
       \Phi_d(z)\sum_{p\notin S}
           (\log p)(\Tr P_p-c)p^{-1/2-z}.
\]
Use the two lengths to divide locally by a nonvanishing factor.
If $L_i$ denotes the transform for $d_i$, then
$\Phi_{d_2}L_1=\Phi_{d_1}L_2$ throughout the half-plane by
analytic continuation. Hence the local quotients agree. Adding
the absolutely convergent higher powers gives the holomorphic
continuation of the negative logarithmic derivative of
$L^S(s,P)/\zeta^S(s)^c$ to $\Re s>1/2$.
All omitted factors and the archimedean and conductor factors
are invertible there by Lemma~\ref{au:local}. A zero or a pole of
the meromorphic completed quotient would give a pole of its
logarithmic derivative. At $s=1$, Proposition~\ref{au:split}
therefore forces $c=e$.

The quotient is entire by that proposition. Its functional
equation and complex conjugation carry the exclusion of zeros
to $\Re s<1/2$. For the original completion also use
Lemma~\ref{win:scalar}.
\end{proof}

\subsection{A criterion stated only in terms of the newforms}

One can remove the phase group entirely from the formulation of
a necessary and sufficient test. Write
\[
 u_{f,m}(p)=\sum_{j=0}^m\alpha_{f,p}^{\,m-j}\beta_{f,p}^{\,j}
\]
for the two roots of \eqref{in:roots}. For instance,
$u_{f,2}(p)=a_p(f)^2/p-\epsilon_f(p)$. With $S$ a finite set containing
all primes dividing $N_f N_g$ or the conductor of $\xi$, define
\begin{equation}\label{ct:sum}
 A_d(X)=\sum_{p\notin S}\frac{\log p}{\sqrt p}K_d(X-\log p)
      \big(\xi(p)u_{f,m}(p)u_{g,n}(p)-e\big).
\end{equation}
Only $e^{X-d}<p<e^{X+d}$ contribute.

\begin{theorem}\label{ct:iff}
Fix $d_1,d_2\in(0,\log 2)$ with irrational ratio. The following
conditions are equivalent, with no geometric assumption.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every zero of $G(s,P)$ has real part $1/2$.
\item For $d=d_1,d_2$ one has $A_d(X)=O_{P,S,d}(1)$ for $X\ge0$.
\item For $d=d_1,d_2$ and every $\sigma>0$,
$\int_0^\infty |A_d(X)|e^{-\sigma X}\,dX<\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
The second condition implies the third. The last part of the proof
of Theorem~\ref{win:criterion}, with $c=e$, proves that the third
implies the first. We detail the converse to keep track of the
smoothing and of the prime squares.

Suppose (i) and write $D(s)$ for the negative logarithmic derivative
of $L^S(s,P)/\zeta^S(s)^e$. On $1/4\le\Re s\le2$ its difference
from $-G'/G$ is holomorphic and $O_{P,S}(\log(3+|\Im s|))$
by Stirling's formula and Lemma~\ref{au:local}. At $\Re s=2$
the series for $D$ is bounded. By the canonical product of
Proposition~\ref{au:split}, with zeros $1/2+i\gamma$ counted
with multiplicity,
\[
 \sum_\gamma \frac{3/2}{(3/2)^2+(t-\gamma)^2}
            =\Re\frac{G'}G(2+it)+O_P(1)\ll_{P,S}\log(3+|t|).
\]
Indeed the real parts of the regularizing terms $1/(1/2+i\gamma)$
are absolutely summable. The formula includes an empty set of
zeros. Subtracting the logarithmic derivatives at $s$ and
$2+i\Im s$ shows that the contribution of zeros at distance
greater than one in ordinate is $O_{P,S}(\log(3+|\Im s|))$.
The same bound thus holds for $D$ on $\Re s=1/4$. One can choose
heights tending to both infinities, in successive unit intervals,
at distance $\gg_{P,S}1/\log(3+|t|)$ from every ordinate:
the displayed estimate bounds the number in the enlarged
interval by $O_{P,S}(\log(3+|t|))$. On the horizontal segments
at these heights $D=O_{P,S}(\log^2(3+|t|))$.

By inversion of \eqref{win:phi} the integral of
$\Phi_d(z)D(1/2+z)e^{zX}$ on $\Re z=3/2$, divided by $2\pi i$,
is the sum in \eqref{ct:sum} with all powers $p^j$ inserted,
using $\log p$, $p^{-j/2}$ and $\Tr P_p^j-e$. Move to
$\Re z=-1/4$ along the selected heights. The multiplier is
$O_d((1+|\Im z|)^{-2})$ in this strip. The integral on the new
line is $O_{P,S,d}(e^{-X/4})$ and the residues sum to
\[
                    -\sum_\gamma\Phi_d(i\gamma)e^{i\gamma X}.
\]
This sum is uniformly absolutely convergent by the local count.
Powers $j\ge3$ contribute a bounded amount by absolute convergence.
The squares are bounded by a constant times
$\sum_{|\log p-X/2|\le d/2}(\log p)/p=O_d(1)$ by Chebyshev's
bound. This proves (ii).
\end{proof}

\section{Interpolation for the group generated by the rotations}\label{sec:inter}

We explain how to obtain the preceding test from arithmetic geometry.
This section gives the precise input needed from a construction of
marked sections. The group generated by the rotations can be smaller
than the group in which the initial coordinates take values.

\subsection{The arithmetic data}
We use the full restriction families of \cite[Chapters 5--6]{OA},
in the notation of \cite[\S2]{NF}. For ease of comparison we give
the relevant conventions. Ranks are lengths in the generic abelian
category, normalized by the common multiplier. A rational cut
is a generic subobject represented by a saturated subbundle of
finite degree. Local length is the mean of lengths over evaluations
$\omega$ at $p$; the length of a bundle on a local interval is
rank times duration. For an integral map of bundles generically
an isomorphism, the sum over distinct primes of the mean local
cokernel lengths, on any prescribed finite intervals, is at most
the target degree minus the source degree
\cite[Lemma 5.24]{OA}.

At width $w\ge0$ the source $T(w)$ is neutral, of rank $w$ and
degree zero. A box consists of a short log frequency interval $I$
and a thickness $b>0$. Its target $S_{I,b}(w)$ is called a slot,
with rank $|I|b$. The second coordinate $u\in[0,b]$ measures
thickness from the initial end and is called age. Evaluation to
a finite family of slots on disjoint bands has maximal generic
rank. Fullness means that the degree loss of evaluation to one
slot tends to zero as $w\to\infty$. Changes of width, subbands,
age quotients and local crossings are those of
\cite[Definition 6.25, (6.1)--(6.4)]{OA}.

\begin{definition}[A marked restriction family]\label{def:family}
Let $K$ be a compact matrix group. On one full restriction family
of positive multiplier suppose the following data are given.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In each box there are compatible Borel projections in the
coordinates $(t,k)\in\R\times K$, commuting with age prefixes,
restriction and changes of width. The rank measure $\lambda$ of
$(t,k,u)$ has marginal $dt\,du$. The projections and their graphs specialize,
preserving ranks multiplied by duration, also on age subquotients.
\item At every $p\notin S$ a local evaluation gives a measurable
$h_p\in K$. At that evaluation the crossings, in both directions
on every allowed interval, intertwine the projections under
\begin{equation}\label{ip:shift}
             (t,k)\longmapsto(t+j\log p,kh_p^j),\quad j\ge1.
\end{equation}
More precisely, put $\eta=e^{\inf I}\log p$ on the lower band.
In a common thick slot the dual packets $J_\pm(a,D)$ of matched
cells of thickness $a$ on a prefix of duration $D$ satisfy
\begin{equation}\label{ip:inc}
             J_\pm(a,D)\subset J_\mp(a+D/\eta,D)
\end{equation}
on all subintervals, with strict restriction on cutting. A packet
is the image of the dual of the indicated quotient in that slot.
\item Put $w=|I|b$. On a dual cut $E$ with primal annihilator $Y$
in the slot $S_{I,b}(w)$ use the normalized cost
\[
 c(E)=\big(\deg S_{I,b}(w)-\deg Y\big)/(|I|b),
\]
with value $+\infty$ for a nonrational cut. For each sufficiently
small fixed length $|I|$, every real affine coordinate function
$l$ of $k$, and $B>0$, suppose that
\begin{equation}\label{ip:layers}
 \int_{-B}^B c\{l(k)-u/b>r\}\,dr\ll_{l,B,|I|} e^{\inf I} b.
\end{equation}
The cuts in this formula are the strict subgraphs in the slot.
\end{enumerate}
\end{definition}

Let $H$ be the closed subgroup generated by the supports of all
the laws of $h_p$. Assume that at three different retained primes
the supports contain elements whose eigenvalues in the given
faithful representation are algebraic.

\begin{proposition}\label{ip:conclusion}
For any two sufficiently short lengths with irrational ratio
these data give the bound of Definition~\ref{def:windows} on
$H$ with these same $h_p$.
\end{proposition}

\subsection{Separation and removal of the extra cosets}
For a profile $P(t,k)$ between zero and $b$ on $I$, write $C_w(P)$
for the unnormalized cost of its strict subgraph at width $w$.
A profile of finite cost is called regular. We will use
\begin{equation}\label{ip:affine}
 C_w(P)=w\int_{u<P(t,k)} e^t\,d\lambda+\xi(P).
\end{equation}
Indeed each subband contributes its rank times a slope between
its extreme frequencies by the width isogenies. Refinement gives
the displayed slope. The remaining constant is independent of the
enclosing slot by fullness, since the degree loss on a further
quotient lies between zero and the original loss
\cite[(9.33)]{OA}, \cite[\S11.1]{NF}. At $w=|I|b$ costs are
nonnegative by generic surjectivity from the neutral object.
They are submodular and lower semicontinuous in rank distance by
degree supermodularity and relaxation \cite[Theorem 5.62]{OA}.

For a compact set $A$ in an open subset $O$ of $K$, choose
a finite maximum of finite minima of affine functions $\varphi$
which is greater than two on $A$ and negative off $O$.
To do this first separate a point of $A$ from each point off $O$
and take a finite subcover of the latter set, then cover $A$.
Integrating the submodular cost inequality for unions and
intersections proves \eqref{ip:layers} for $\varphi$. Some $r\in(0,1)$
therefore gives a regular profile
\[
 b\one_{I\times A}\le b\one_I\clip(\varphi-r)
            \le b\one_{I\times O},\qquad C_{|I|b}\ll e^{\inf I}b^2 .
\]
This works before the phase measure is known.

Consider the measures
\[
 \mathcal M_Y=\sum_{p\notin S}\frac{\log p}{p}\,
              \delta_{\log p-Y}\otimes\operatorname{law}(h_p).
\]
They are uniformly bounded on strips of unit length. All vague
limits as $Y\to\infty$ have first marginal $dt$ by the prime
number theorem. We use the frame lemma \cite[Lemma 11.2]{NF}.
It applies to any compact metrizable group with the projections,
specialization, transport and separation above. For a closed
subgroup $L\subset\R\times K$ containing the support of one such
limit, the projections on Borel parts of $(\R\times K)/L$
extend to integral idempotents of the entire family, with rank
in each box proportional to its area. The point of the lemma
is the extension from the slots to the source. Its proof compares
two collections of full boxes of area $w$ using vanishing on late
bands, and then moves a full box to the left to make the cost
of its source projection zero. This uses no generation assertion.

Apply the lemma to $L=\R\times H$. Write $a=kH$ and choose a
Borel representative $s(a)$ in the coset. For instance, successively
refine finite compact covers of $K$ and choose the first child
meeting the coset, with diameters tending to zero. The new label
\[
                        x=s(kH)^{-1}k
\]
lies in $H$ and satisfies $x(kh)=x(k)h$ for $h\in H$. Thus all
transport and specialization assertions persist on pulling back
Borel sets. The cost assertion needs an additional argument.

For every Borel part $A$ of $K/H$, its slot and the complementary
slot are integral summands. Their costs add to the full cost, so
each normalized cost is $O_{|I|}(e^{\inf I} b)$ by
\cite[(6.2)]{OA}. We recall the level integral argument of
\cite[\S\S5.7--5.8]{NF}. For bounded variables with subgraph cuts the
integral of the costs of positive levels is subadditive under
addition of nonnegative variables. For sums of indicators,
sort their levels by repeated maxima and minima and apply
submodularity at every step. Approximate a general variable
from below by a step function on an equally spaced grid with
a common random offset, then use lower semicontinuity and Fatou.
Shifting by bounded constants allows signed variables on bounded
ranges of levels. In particular multiplication by a Borel weight
$0\le b_0(a)\le1$ preserves the bound in \eqref{ip:layers}:
for a nonnegative $V$ and one indicator use
\[
 \int_0^\infty c\{V\one_A>r\}\,dr
 \le \int_0^\infty c\{V>r\}\,dr+\|V\|_\infty c(A).
\]
Average this over upper level indicators of $b_0$. For signed $V$
shift it first and then subtract the corresponding bounded
function of $a$, whose levels are integral summands.

The coefficient vector of $l(s(a)^{-1}k)$ is bounded and Borel
in $a$. Multilinear interpolation in a containing cube writes it as
a convex combination of fixed vertices with Borel weights. Apply
the preceding rule to the affine test at each vertex with the
term $-u/b$ included. The weights sum to one. This proves
\eqref{ip:layers} and hence separation in the $H$ coordinate.

\subsection{Time and rotation}
Let $L_*$ be the closed subgroup generated by all
$(\log p,h)$ with $h\in\supp\operatorname{law}(h_p)$. Its
projection to $\R$ is closed by compactness and contains the
logarithms of two different primes, so is onto. Its projection
to $H$ is dense. Thus $B=\{h:(0,h)\in L_*\}$ is normal in $H$,
and the fibres yield a continuous homomorphism
$\R\to H/B$ with dense image. Continuity follows by taking
converging subsequences of representatives. If the quotient
were nontrivial it would be a positive dimensional torus. A
character would then give
\[
            \chi(h)=p^{i\tau}\qquad(\tau\ne0)
\]
on the indicated supports. On the closure of the powers of a
unitary matrix any character is a monomial in its eigenvalue
coordinates, by density of the monomials and orthogonality.
At the three chosen primes these values would all be algebraic.
Apply the six exponentials theorem \cite[Theorem 10]{Wald} to
$1,i\tau$ and the three logarithms. This contradiction proves
$L_*=\R\times H$.

We give the precise use of \cite[Lemma 11.3 and Theorem 11.4]{NF}.
For any limiting measure on $\R\times H$, take the closed subgroup
$L$ generated by its support. The frame lemma makes every coset
projection commute with the crossings. In a bi-invariant metric
on the product, the distance of $zL$ from $z(\log p,h_p)L$
is independent of $z$. If positive, take a finite Borel partition
of the compact quotient of smaller mesh. Transport sends each
cell outside itself and commutation sends it inside itself.
This would annihilate a surjective crossing of positive duration.
A sequence of partitions suffices outside one null set at each
prime. Hence $L$ contains $L_*$ and equals $\R\times H$.
This replaces the generation step of that lemma. The proof
of Theorem 11.4 there now applies verbatim: it uses compactness,
the rank loss on distant bands of Lemma 11.1 there, and generation
by the support of each limit. It gives
\begin{equation}\label{ip:haar}
 d\lambda_H=dt\,dx\,du,\qquad
       |K_w(P)|=(w-m(P))_+ .
\end{equation}
Here $K_w(P)$ is the kernel on the source of evaluation to
the profile quotients. In particular the second formula applies
to a union of disjoint bands, including the equality case.
No hypothesis about the axes of individual rotations enters.

\subsection{The loss for two intervals}
\begin{proof}[Proof of Proposition~\ref{ip:conclusion}]
Choose any two sufficiently short lengths as in
Definition~\ref{def:windows}. Set $b=e^{-T/2}$ on each band and
take $c_T=C_{db}(Q_T)$. Multiplication of \eqref{ip:layers} by
$db$ proves \eqref{win:cost}, since $e^T b^2=1$. The full
height obeys the same estimate by \cite[(6.2)]{OA}.
If $m(Q)=0$ the inequality is immediate. Otherwise at
$w=m(Q)$ evaluation into both quotients is generically an
isomorphism by \eqref{ip:haar}. Its total loss is
$w M(Q)+\xi(Q_0)+\xi(Q_X)$ by \eqref{ip:affine}, bounded above
by the right hand side of \eqref{win:two}.

Fix a contributing $p$ and an evaluation. Align the overlapping
parts by \eqref{ip:shift} for $j=1$. Subdivide into matched cells
of equal mass $m_0$ within each pair and round the two heights
down to $a,b'$ on that pair. Since $d<\log p$ there is no
second occurrence in either band. Put $\eta=(\log p)\inf e^t$
on the earlier cell. The defect in the sum of its two dual packets
has length at least $m_0\eta ab'$. Here is the two-cell area
calculation of \cite[(9.43)]{OA}. Work on duration
$D\ge\eta(a+b')$. In the two packets take the rectangles
of thickness $t$ and prefix duration $s$ with
$s\le\eta(a+b'-t)$, clipping $t$ at $a$ and $b'$ respectively.
By strict cutting, successively finer staircases of rectangles
attain the two clipped areas times $m_0$ in the limit. Indeed
the slice on each duration step contains the thickness at its
right endpoint. On projecting their joint sum to the suffix
after duration $u$, \eqref{ip:inc} puts each remaining rectangle
in the later packet of thickness at most
$t+(s-u)/\eta\le a+b'-u/\eta$. Integration bounds the joint
length by the whole triangle times $m_0$. The two clipped areas
minus that triangle equal $\eta ab'$. Enlarging either packet
cannot decrease the defect.

The dual evaluation factors through the sum of these packets
on each pair by compatibility of the local paths. Pair kernels
in its domain add directly. Taking the mesh to zero and using
bounded convergence gives the $p$ summand in $\mathcal B(Q)$
after averaging. One duration bound suffices at each prime for
all subdivisions. The resulting integral is measurable in $h_p$,
so the subdivisions may be chosen at the individual evaluation.
Only finitely many primes contribute. The degree inequality over
these primes proves \eqref{win:two}.
\end{proof}

\section{From modular abelian varieties to the local matrices}\label{sec:transport}

This section identifies the precise geometric objects to which we
apply the construction. We use the rationality of each modular
abelian variety to avoid any permutation of its simple isogeny
classes. The finite Galois action on its endomorphisms still matters.

\subsection{The marked varieties}
For a form $f$, let $A=A_f$ and let $E=\Q(a_n(f):n\ge1)$.
The Eichler--Shimura construction gives $A/\Q$ of dimension
$g=[E:\Q]$, with $E$ acting over $\Q$ and $V_\ell A$ free of
rank two over $E\otimes\Q_\ell$. The determinant and trace of
arithmetic Frobenius for $p\nmid \ell N_f$ are $p\epsilon_f(p)$
and $a_p(f)$ in this module \cite[pp.~45, 50--51]{Ribet80}.
Use a rigidified symmetric ample line over $\Q$, obtained from
an ample line $L_0$ by $L_0\otimes[-1]^*L_0$ and rigidification.
We can take a sufficiently high even power, preserving its
Rosati involution $\dagger$. For an elliptic factor use an
even multiple of the origin.
Put $D=\End^0_{\Qbar}(A)$.

\begin{lemma}\label{tr:types}
In the non-CM case $D$ is central simple over a totally real
subfield $F_0\subset E$ fixed pointwise by Galois. At every real
embedding of $F_0$ it is a matrix algebra $M_d(\R)$ with positive
orthogonal involution, where $d=[E:F_0]$. In the CM case
$D=M_g(L)$ for an imaginary quadratic field $L$. In either case
there is a totally real degree $g$ field $F\subset D$ fixed
pointwise by $\dagger$. In the first case $F$ contains $F_0$.
\end{lemma}
\begin{proof}
Use \cite[Propositions (5.1), (5.2) and Theorem (5.3)]{RibetAV}.
For clarity, take a finite normal field over which all endomorphisms
are defined and the nebentypus is trivial. In the CM case the
Galois representations of all conjugate newforms split into
characters after enlarging this field by the inducing quadratic
field. Thus every irreducible Galois constituent has dimension
one, possibly with multiplicity. Apply Faltings's commutant
theorem \cite{Faltings} to a geometric simple factor, enlarging
the field to define the factor and its endomorphisms. With
endomorphism division algebra of index $b$ and rational homology
of rank $t$ over that algebra, each Galois constituent has
dimension $bt$ by the double centralizer theorem. Hence $b=t=1$.
Proposition (5.1) gives a power of one CM elliptic curve.

In the non-CM case no such factor occurs by absolute
irreducibility on open subgroups for every conjugate. The
cited results give $F_0$, $d^2=[D:F_0]$ and the description
of $F_0$ by $a_p(f)^2/\epsilon_f(p)$ at good primes.
All conjugates of these generators are real, by purity and
the determinant. The involution fixes $F_0$ by positivity.
At an embedding of $F_0$ the representation on homology over
algebraically closed coefficients is a tensor of the simple
$d$-dimensional matrix module with an irreducible plane. The
plane has determinant $\chi_\ell$ on our open subgroup, since
restriction to an $E$-eigenline of the matrix module selects
one of the conjugates of $R_f$. The alternating polarization
therefore factors as a symmetric form on the matrix module
times the determinant pairing on the plane, by Schur's lemma.
Thus $\dagger$ has orthogonal type. Suppose a real factor
$D_{\R}$ were a matrix algebra over $\HH$. Take a primitive
idempotent $e$. In the positive trace inner product the adjoint
of left multiplication by $e$ is left multiplication by
$e^\dagger$. Orthogonal projection onto $eD_{\R}$ is a real
polynomial in left multiplication by $ee^\dagger$, taking
value zero at zero and one at the positive eigenvalues.
It is therefore given by a self-adjoint primitive idempotent.
The induced involution on its corner is still orthogonal,
since after complexification it restricts to a nondegenerate
subspace of a symmetric form. Yet the only positive involution
on $\HH$ is quaternion conjugation, of symplectic type.
Indeed a twist by a pure imaginary unit makes a perpendicular
imaginary unit self-adjoint, contradicting positivity. This
excludes the nonsplit real case.

In the first case choose an orthonormal basis at each real place.
In the CM case diagonalize the positive Hermitian polarization over
$L$ to a form with positive rational diagonal. Use the subalgebra
of real rational matrices in this basis and put $F_0=\Q$, $d=g$
for this construction. In both cases there is an odd finite
place at which the matrix algebra with involution used here has
the standard transpose model, by taking a completely split place
in a field of definition of the orthonormal basis.
Over the residue field $\mathbb F_q$ choose a generator of
$\mathbb F_{q^d}$. Multiplication by it is self-adjoint for
$\Tr(cxy)$. Varying $c$ varies the discriminant by all nonzero
norms, so the form can be made isometric to the identity.
Lift the resulting symmetric matrix and approximate in the
self-adjoint $F_0$-space. The reduced characteristic polynomial
stays irreducible modulo the place and has real roots at all real
places. The generated field is the required $F$. In the CM case
it is fixed by entrywise conjugation $\iota$.
\end{proof}

\subsection{Removing the action on the multiplicity space}
Use one finite Galois extension of $\Q$ for both varieties, their marked
actions and all geometric endomorphisms. Include the fixed field
of the kernel of the Galois character sending arithmetic
Frobenius at $p$ to $\xi(p)$ at unramified primes.
Write $\Sigma$ for its Galois group and $\phi_a$ for the action
of $a\in\Sigma$ on $D$. Fix the embedding of $E$ giving $f$ and,
in the non-CM case, extend its restriction on $F_0$ to a real
embedding $\sigma$ of $F$. In the CM case choose any $\sigma$
and one embedding $\rho:L\to\C$. Each form uses one marked type.
On colour $b$ the horizontal copy has marking $\phi_b|_F$.
These finitely many markings are kept distinct.

Let $\iota=1$ in the real case. In the CM case it is entrywise
conjugation in the preceding basis. Write $\epsilon_a=0$ or $1$
according as the action on the centre is trivial or conjugation,
using zero throughout the real case. By Skolem--Noether choose
$Q_a\in D^\times$ with
\begin{equation}\label{tr:Q}
              \operatorname{Int}(Q_a)\phi_a=\iota^{\epsilon_a},
              \qquad Q_1=1 .
\end{equation}
Both maps respect $\dagger$, so $Q_a^\dagger Q_a$ is totally
positive central and fixed by $\dagger$. Let $R$ be the real or
complex matrix representation of $D$ in the orthonormal basis at
the chosen embedding. In the CM case normalize the diagonal
Hermitian form by a positive real diagonal change of basis,
so $R(\iota x)=\overline{R(x)}$. Define
\[
   t_a^2=R(Q_a^\dagger Q_a)>0,\quad t_a>0,\qquad
   O_a=t_a R(Q_a)^{-1}.
\]
Scalar matrices are identified with their scalars. Then $O_a$ is
unitary, real orthogonal in the first case. For $a,b'\in\Sigma$
there is a central $z$ such that, with $b=ab'$ and
$\zeta_z=R(z)/|R(z)|$,
\begin{equation}\label{tr:cocycle}
 Q_a\phi_a(Q_{b'})=zQ_b,\qquad
 O_a\,c^{\epsilon_a}(O_{b'})
             =\zeta_z^{-1}O_b.
\end{equation}
Here $c$ denotes entrywise complex conjugation. These formulas follow by
composition in \eqref{tr:Q} and $t_at_{b'}=|R(z)|t_b$.
In the real case $\zeta_z$ is a sign.

Write homology in two blocks of dimension $d$, using the
chosen centre embedding in the real case and both embeddings
in the CM case. In these coordinates put
\[
 C(O)=\diag(O,\bar O),\qquad
 B(u+v\mathbf{j})=
  \begin{pmatrix}u I_d&v I_d\\-\bar v I_d&\bar u I_d\end{pmatrix}
              \quad(|u|^2+|v|^2=1).
\]
In the real case $D$ acts by two copies of $R$, in the CM case
by $R,\bar R$. The symplectic form pairs the two blocks in
standard coordinates. All changes of basis used to set up the
matrix algebras can be made over algebraic numbers.

\subsection{A local evaluation}
Use the maps $b_\omega$ of Proposition~\ref{cr:graph}, and denote
the ordinary map by $b_{\mathrm{gen}}$ to distinguish it from a colour.
In the CM case normalize on the base marked object by conjugating
the quaternion coordinates so that the copy of $L$ is $\rho(L)$.
Two embeddings of $L$ into $\HH$ are conjugate by a unit since
the image of a fixed imaginary generator specifies a point on a
sphere. At the other labelled objects use compatible changes at
the two ends of each arrow. They preserve adjoints and compositions. More explicitly, a
basis change by units $u_b$ at the horizontal ends replaces the
relative coordinate from $b'$ to $b$ by $u_b r u_{b'}^{-1}$.
Keeping the vertical end fixed replaces $\gamma_b$ by
$\gamma_b u_b^{-1}$, which preserves \eqref{cr:rule}.

Let $\Pi$ be the $p$-power Frobenius and $a$ the arithmetic
Frobenius of the selected place. The identity
$\Pi d_0=\phi_a(d_0)\Pi$ for $d_0\in D$ implies that
$Q_a\Pi$ commutes with the base marking $F$. Define
\begin{equation}\label{tr:matrix}
    h_a=\frac{b_\omega(Q_a\Pi)}{t_a\sqrt p},\qquad
    M_p=C(O_a)B(h_a),\qquad
    s_b=\frac{b_{\mathrm{gen}}(Q_b:b\longrightarrow1)}{t_b}.
\end{equation}
The arrow in $s_b$ is from the transported marking to the
base marking. Both quaternions have norm one. In the CM case
$h_a\rho(z_0)=\rho(\iota^{\epsilon_a}z_0)h_a$ on the centre,
so $B(h_a)$ is block diagonal or block antidiagonal accordingly.

\begin{lemma}\label{tr:match}
$M_p$ preserves the plane cut out by the chosen embedding of $E$.
On it $M_p$ has the eigenvalues of \eqref{in:roots}.
\end{lemma}
\begin{proof}
Compare the actual Tate module in the same matrix coordinates.
After left multiplication by $R(Q_a)$ on the first block and
its conjugate on the second, Frobenius commutes with the entire
real matrix algebra in the first case. In the CM case it acts
by $\iota^{\epsilon_a}$ on the two matrix factors. Hence its
normalized matrix before this multiplication has the form
$C(O_a)B(h'_a)$, now using $B$ also for a two by two matrix
tensored with $I_d$. The symplectic similitude of $Q_a\Pi$
is $pt_a^2$ on this component, so $h'_a\in\SL_2(\C)$.

In the real case $T=Q_a\Pi$ commutes with $D$, and
$T+T^\dagger\in F$ by \eqref{cr:norm}. It therefore belongs
to $F_0$. On the plane the adjoint is the adjugate. It follows
that both two by two matrices have trace
$\sigma(T+T^\dagger)/(t_a\sqrt p)$. Frobenius acts semisimply
over a finite field, since it is central in the endomorphism
algebra over that field. The orthogonal $O_a$ is semisimple,
so $h'_a$ is semisimple as well. Consequently $h_a,h'_a$ are
conjugate by an element of $\SL_2(\C)$ even at a repeated root.

In the CM case with $\epsilon_a=0$, the centralizer of $D$
in the geometric special endomorphism algebra equals $L$. Indeed
the faithful Tate realization after scalar extension bounds its
dimension by two, by the two matrix factors. Hence $T\in L$
and the diagonal matrices agree by compatibility with reduction.
For $\epsilon_a=1$ any two antidiagonal matrices of determinant
one are conjugate by a determinant one diagonal matrix.

In all cases the conjugation commutes with $D$. Since $\phi_a$
fixes $E$, the plane survives and the actual Frobenius polynomial
on it gives the assertion.
\end{proof}

\subsection{Right multiplication}
In the ambient group $\Sigma\times\prod_f U(2d_f)$, with the
product over the active forms as a list, put the following matrix
in the position belonging to a form:
\begin{equation}\label{tr:raw}
       k_b=B(\gamma_b s_b^{-1})\,C(O_b^{-1}).
\end{equation}
Use $b^{-1}$ in the finite position. Here $\gamma_b$ is the
phase of Section~\ref{mom:main} on this colour. For the crossing
from $b=ab'$ to $b'$, let $r$ denote the coordinate of relative
Frobenius from marking $b'$ to marking $b$. Composition in
Proposition~\ref{cr:graph} gives
\[
             h_a s_{b'}=\zeta_z s_b r
\]
by applying $b_\omega$ to $Q_a\Pi Q_{b'}=zQ_b\Pi$.
Since $B(h_a)$ moves past a multiplicity matrix with conjugation
exactly when $\epsilon_a=1$, \eqref{tr:cocycle} gives
\begin{align*}
  k_b M_p
  &=B(\gamma_b s_b^{-1}\zeta_z^{-1}h_a) C(O_{b'}^{-1})\\
  &=B(\gamma_b r s_{b'}^{-1}) C(O_{b'}^{-1})= k'_{b'} .
\end{align*}
The last equality uses \eqref{cr:rule}. Only the actual $h_a$
was commuted past a multiplicity matrix. The raw phase need not
normalize the CM circle. This is why we use the full unitary
group as ambient space. The coordinate change is real linear on
each colour. It preserves the threshold estimate and the packet
rule \eqref{ip:inc} by the local thickness bound (6.4) of
\cite{OA} and Proposition~\ref{cr:transport}. At a fixed evaluation
iteration uses the same element $(a,(M_p)_f)$ at every step.

Now represent $\Sigma$ faithfully by permutation matrices and
let $H$ be the closed group generated by the supports of these
elements. All eigenvalues in this embedding are algebraic, by
the preceding comparison with the full Frobenius action and
finite order in the permutation coordinate. By Lemma~\ref{tr:match}
the group $H$ acts on both chosen planes. Symmetric powers, tensor
product and the finite character on $\Sigma$ give $U$ satisfying
\eqref{win:match}. This includes coincident forms and different
coefficient embeddings. In particular we have never assumed
that the two rotations vary independently.

\section{Proof of the zero theorem}\label{sec:scope}

The two forms must be measured at the same prime, including
the same action on the coefficient embeddings and on the finite
character. The following result gives this compatibility before
we take symmetric powers.

\begin{proposition}\label{sc:deduction}
For any finite list of weight two newforms and any finite Galois
extension containing the fields of Section~\ref{sec:transport},
there is a marked restriction family as in
Definition~\ref{def:family} with phase group
$\Sigma\times\prod_f U(2d_f)$. At every retained prime the same
local evaluation gives one Frobenius in $\Sigma$ and the matrices
of \eqref{tr:matrix} for all the forms. Each matrix restricts on
the chosen plane to the class with polynomial \eqref{in:roots}.
\end{proposition}

\begin{proof}
For each form use the marked variety of Lemma~\ref{tr:types},
its horizontal conjugate markings and countably many disjoint
copies of each. In each finite request take the exterior product
of the coefficient spaces with one scalar restriction. At all
real embeddings other than the marked one the polarization
tends to the fixed positive background. Thus \eqref{geo:rr}
gives a determinant for each marked block, also if two of the
forms come from the same abelian variety.

We recall the main points in the construction. Appendix~\ref{geo:main}
uses ordinary sections on the varieties. A packet is the row
space of Taylor coefficients up to a specified order. A wall
amounts to multiplication by a power of a section along a
homomorphism. Lemma~\ref{geo:search} searches all branches of
a finite cover in one space. The comparison for the last
coordinate on each cover uses its full degree. In the movement
of the point the contribution of one branch is the reciprocal
of this degree. These factors cancel in \eqref{geo:tail}.
The minimizer comparison with an arbitrary bounded first flag
then gives the local charges on this same restriction.

For the tables needed here there are three steps. The first
is to identify the quotient by all removed walls with the
space of sections at the remaining width. The second is to
check independence there, allowing a common subspace for a
pencil. The multiplication matrix for a divisor and the Taylor
matrix for the additional points are composed on that remaining
space in Section~\ref{co:replacement}. The third is to apply
Lemma~\ref{geo:compare}. Equation~\eqref{geo:quotcharge}
descends the charge to the quotient. In \eqref{geo:defect}
the model makes the charge difference zero and the error
vanishes on every fixed prefix. Proposition~\ref{geo:finite}
does this for all the indicated tables and the translates used
in the width changes. The new auxiliary points are chosen on
the finitely many requested fibres before taking limits.
Only the original finite list of varieties, markings and field
of colours contributes to the fixed geometric exclusions.

Proposition~\ref{fl:action} supplies commuting elliptic actions
on the vertical axes using one filtration for all types.
Section~\ref{eu:ordinary} gives the ordinary horizontal action,
and Proposition~\ref{eu:cycle} gives a common basis of quaternionic
tests. For an extra trial require the margins of
Proposition~\ref{co:law} at half widths. They hold by taking
the physical widths sufficiently large compared with the
threshold. The two-axis calculation of
Proposition~\ref{co:ordinary} now applies on the same local
intervals. The joint laws of Appendix~\ref{co:main} and
the calculation in Appendix~\ref{mom:main} give complementary
projections with their graphs, the calibrated form
\eqref{mom:cal} and the bound \eqref{ip:layers}. The degree
$g$ of the age polynomial in \eqref{mom:density} accounts for
the $g+1$ thresholds used there.

At a fixed evaluation the graph comparison of
Proposition~\ref{cr:graph} uses these ordinary matrices.
Proposition~\ref{cr:transport} and \eqref{mom:cal} give
\eqref{cr:rule} on every required duration. Finally
\eqref{tr:raw} changes the labels by a fixed real linear
map on each colour. This gives \eqref{ip:shift} and
\eqref{ip:inc} while preserving the level integral estimate.
Lemma~\ref{tr:match} identifies the two eigenvalues on each
chosen plane. The field of colours is shared throughout,
which proves the assertion about the finite coordinate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Proposition~\ref{sc:deduction} for $f$ and $g$, enlarging
the field so that the Galois character of $\xi$ factors
through $\Sigma$. Keep both
forms even if one exponent is zero. Let $H$ be the closed
subgroup generated by the supports of these local rotations.
For fixed $p$, Lemma~\ref{tr:match} and its proof identify the
characteristic polynomials on the two selected planes and the
full ambient blocks with those of the normalized Tate module
blocks. The finite Galois coordinate and these polynomials take
only finitely many values, since there are finitely many places
above $p$ in the chosen number field. Preservation of the planes
and membership in this finite set are closed conditions. They
therefore hold on the supports, and the spectra are algebraic.
Take any three retained primes in Proposition~\ref{ip:conclusion}.
We obtain the bound of Definition~\ref{def:windows} on $H$.

The representation of $H$ on the product of the two symmetric
powers of the selected planes, twisted through $\Sigma$ by
$\xi$, has trace $\xi(p)u_{f,m}(p)u_{g,n}(p)$ at every retained
prime. Thus \eqref{win:match} holds. Proposition~\ref{au:split}
gives the pole count and the entire quotient, and
Theorem~\ref{win:criterion} proves both assertions about zeros.
In particular the invariant dimension for this concrete group
is exactly \eqref{au:e}. Theorem~\ref{ct:iff} now gives the
bounded sums \eqref{ct:sum}.
\end{proof}

\subsection{Prime sums for the completed family}

The theorem gives a square root bound up to logarithms for
the unsmoothed von Mangoldt sum. We state the normalization
explicitly, since the main term for a convolution need not
vanish and can have multiplicity greater than one.

\begin{corollary}\label{sc:primes}
Take the data of Theorem~\ref{thm:main} and a finite set $S$
containing the prime divisors of $N_fN_g$ and of the conductor
of $\xi$. For $x\ge2$ one has
\begin{align}
 \sum_{\substack{p\notin S,\ j\ge1\\p^j\le x}}
       (\log p)(\Tr(P_p^j)-e)&\ll_{P,S}\sqrt x\log^2(2x),
       \label{sc:power}\\
 \sum_{\substack{p\notin S\\p\le x}}
      \xi(p)u_{f,m}(p)u_{g,n}(p)
   &= e\,\pi_S(x)+O_{P,S}(\sqrt x\log(2x)).
       \label{sc:prime}
\end{align}
Here $\pi_S(x)$ counts primes outside $S$ up to $x$. The quotient
$L^S(s,P)/\zeta^S(s)^e$ is holomorphic and nonvanishing on
$\Re s>1/2$. At every $t\in\R$, its logarithmic derivative at
$1/2+\alpha+it$, multiplied by $\alpha$, tends as
$\alpha\downarrow0$ to a nonnegative integer.
\end{corollary}

\begin{proof}
The last assertions follow from Lemma~\ref{au:local} and
Theorem~\ref{thm:main}. The integer is the multiplicity of the
zero of $G$ at $1/2+it$, with value zero at a regular nonzero
point. For the first estimate use the function $D$ in the proof
of Theorem~\ref{ct:iff}. We can take $x$ a half integer by
changing it by at most $1/2$ without changing the sum. Use the
truncated Perron integral of $D(s)x^s/s$ at
$c=1+1/\log x$, with $T\in[x,x+1]$. For $x$ large take $T$
so that both $T$ and $-T$ have distance
$\gg_{P,S}1/\log x$ from every zero ordinate. This is possible
by the local count there.

For clarity, the truncation error is bounded by a constant times
\[
 \sum_{r\ge2}(\log r)(x/r)^c
       \min\{1,(T|\log(x/r)|)^{-1}\}.
\]
This follows by integrating the kernel for $(x/r)^s/s$ by
parts on its two tails, using the bounded sine integral near
$r=x$. Outside $[x/2,2x]$ the bound is $O(\log^2 x)$ by
absolute summation. Inside that interval use
$|\log(x/r)|\gg |x-r|/x$ and sum the reciprocals of positive
half integers.

Move to $\Re s=1/4$. The bounds in the proof of
Theorem~\ref{ct:iff} give $O_{P,S}(x^{1/4}\log^2 x)$ on the
vertical segment and $O_{P,S}(\log^2 x)$ on the horizontal
segments. The residues have total absolute value at most
\[
       \sqrt x\sum_{|\gamma|\le T}|1/2+i\gamma|^{-1}
                 \ll_{P,S}\sqrt x\log^2(2x).
\]
This proves \eqref{sc:power}. The terms with $j\ge2$ have
total absolute value $O_P(\sqrt x)$ by Chebyshev's estimate.
Partial summation gives \eqref{sc:prime}.
\end{proof}

\appendix
\section{Restriction of ordinary sections with real multiplication}
\label{geo:main}

The main difficulty in changing the coefficients of
\cite[Chapter~6]{OA} occurs before introducing the marked objects.
Moving a point of a variety of dimension $g$ seems to require
simultaneous congruences in $g$ coordinates. We move one rational
parameter at a time, keeping \emph{every} branch of a finite cover.
We give the normalizations in the search and in the local comparison
separately.

We use the arithmetic systems, first coordinate model, Gaussian lift,
realization and completion theorems of \cite[Chapters~4--6]{OA}.
In the terminology of that paper, a tape of width $w$ is neutral,
a slot on an interval $I$ of log frequencies and an age interval
$[0,h)$ has rank $|I|h$, and these ranks are multiplied by the
normalized coefficient dimension. In the dual orientation a family
of conditions is represented by its row span, called a cut.
The join is the sum. A flag assigns decreasing nested cuts to its
successive score thresholds. A strict level is denoted by $[f>a]$.
Cost is the degree of the corresponding quotient in the original
orientation. The first system permits direct computations with
matrices. In the second one uses cuts obtained by restriction of
the lifts. We specify the tests for which the laws agree.

\subsection{Polarizations and the top width}

Let $A$ have dimension $g$, with a symmetric rigidified ample line
$\Theta$ and a pointwise self-adjoint action of a totally real field
$F$ of degree $g$. Write $\kappa=\chi(\Theta)$. A symmetric matrix
$M$ over $F$ specifies a rational symmetric line $L_M$ on $A^s$
relative to the product polarization. We clear the denominators and
the possible two-torsion in choosing symmetric representatives at
divisible levels. The canonical metrics respect the resulting
rigidified identities. For $M_\tau=\tau(M)>0$ at every real embedding,
\begin{equation}\label{geo:rr}
 h^0(A^s,nL_M)=n^{gs}\kappa^s\prod_\tau\det M_\tau.
\end{equation}
Indeed the polarization pairs different real summands orthogonally.
On each summand its alternating form is the tensor product of a
two-dimensional alternating form and $M_\tau$. Taking the top
exterior power gives the ratio to the product polarization.
Riemann--Roch and vanishing for ample lines give \eqref{geo:rr}.
The formula persists at good reduction, where one can prove
vanishing by pullback by a large integer prime to the characteristic,
the trace splitting and Serre vanishing.

For a chosen embedding $\sigma$ let $e_\sigma$ be its idempotent in
$F\otimes\R$. Take $f_j,\lambda_j\in F$ with $\lambda_j$ totally
positive and
\[
 f_j\longrightarrow e_\sigma,\qquad
 \lambda_j\longrightarrow 1-e_\sigma,\qquad
 M_j(B)=\lambda_j I_s+f_j^2 B .
\]
For a positive rational matrix $B$, normalization by
$n^{gs}\kappa^s$ gives limiting multiplier $\det B$. More generally
one obtains $\det(\sigma B)$ for $B$ over $F$ with $\sigma B>0$.
For ordinary marks take $n=D^2$ and the map $[D]f_j$ on each
variable. This realizes increments of $B$ by pullback, while the
actual variables retain positive background polarizations. Jets
always refer to the actual variable.

For a finite diagram choose the finite set of translations in
\cite[\S6.15]{OA} first, then the top scalar width $W$ and the top
matrix $R I_s$. Start all actual variables at $T I_s$ with $T$
large and fixed. Remove the common background
$(T-\lambda_j-f_j^2 R)I_s$ and then the indicated increments of
$R I_s-B$ along rows multiplied by $f_j$. The background is a
sum of squares with positive rational coefficients. Indeed for
a rational basis $u_i$ of $F$ the equation
$\sum H_{ij}u_i u_j=a$ for a totally positive $a$ has a positive
definite real solution by working in the embedding coordinates.
It has a nearby rational solution, to which rational diagonalization
applies. When the variable is $y=[k]x$, use initial width $k^2 T$
on $x$ and divide ranks by the additional factor $k^{2gs}$.
The top rank is then $WT^{gs}$ for all $k$. For several types take
the product of the coefficient factors with just one scalar tape.
Write $G$ for the total dimension of the product.

\subsection{Coordinates and jet costs}\label{geo:bases}

For a fixed number field and a fixed symmetric ample line $L$ on
an abelian variety of dimension $r$, the sup norms of sections of
$nL-H$, with $H$ fixed symmetric, admit simultaneous coordinates
with total logarithmic distortion $O(\log^2(n+2))$ in both directions.
We give details since the coefficient dimension need not be linear
in $n$.

Choose $r+1$ sections of $eL$ with no common zero and clear their
finite denominators. Pull back by multiplication by
$\lfloor\sqrt{n/(2e(r+1))}\rfloor=a$. The Koszul complex with last
term $nL-H$ is exact on sections for large $n$, since the earlier
lines $(n-i e a^2)L-H$ are ample. Thus the integral sup norm
lattice contains spanning vectors of polynomial norm by recursion
of depth $O(\log n)$. A nonzero lattice vector has norm at least
one at some infinite place, by evaluation at a torsion point off
its divisor and the product formula.

Outside a fixed finite set the lattice norm equals the geometric
norm by reduction of sections. At the remaining finite places use
the translation kernel of $nL-H$, of order $h^0(nL-H)^2$.
The theta group pairing is perfect. A maximal isotropic subgroup
has at most $2r$ generators, with commuting lifts which one scales
to their original orders. They act isometrically since translation
changes the canonical metric under a lift by a constant and the
lifts have finite order. The character spaces have dimension one
by transitivity under the entire translation kernel. The orders
of the points and degrees required to define them, the roots of
unity and the scaled lifts are polynomially bounded in $n$.
For a vector on one character line with a maximal lattice coordinate
equal to one, the trace from this extension has that coordinate
equal to the extension degree. The lattice definition over the
ground field gives a geometric lower bound by the absolute value
of that degree times the absolute value of a uniformizer.
The character projections lose at most the order of the subgroup.
This gives polynomial local comparison on the geometric space,
as in \cite[Chapter~6, source lines 35931--35943]{OA}.

At infinity use Euclidean norms within a polynomial factor of the
sup norms. Successively take a shortest vector in the direct sum
over infinite places, then orthogonally project out its number
field line. The saturated line lattice is $\mathfrak a_i v_i$,
with $\mathfrak a_i$ containing the ring of integers. Minkowski's
bound on that line implies that the local lengths of $v_i$ are
comparable to its total length $l_i$ and that the indices of the
ideals are bounded in terms of the field. Indeed the covolume is
a field constant times the product of the local lengths with local
multiplicities, divided by the index. The shortest length is $l_i$.
The projected spanning vectors bound every $l_i$ polynomially
from above. On the part from $i$ through $j$ in the $i$th projection,
Minkowski gives, for $m=j-i+1$,
\[
 l_i\le C\sqrt m\,(l_i\cdots l_j)^{1/m}.
\]
Deleting the first term from the average of the logarithms decreases
it by at most $\log(C\sqrt m)/(m-1)$ for $m>1$. The lower bound on
$l_1$ gives $\log l_j\ge-O(\log^2(n+2))$. The quotient lattices
are projective. In lifting their bases, reduce the triangular
matrix by splitting the indices into halves recursively as in
\cite[Chapter~6, source lines 35959--35964]{OA}. After reduction
within the halves, round the upper right block in the coordinates
of the first half modulo the appropriate ideals
$\mathfrak a_i\mathfrak a_j^{-1}$. There are finitely many such
ideals. Each block shear and its inverse thus cost $O(\log(n+2))$
in logarithmic norm at each of $O(\log(n+2))$ levels. This proves
the comparison. Scaling the finitely many ideal types by local
generators chosen by approximation gives model bases at any
prescribed finite list of good places.

\begin{lemma}\label{geo:jets}
Let $L$ range over rational points of a compact subset of the ample
cone in a fixed rational space of symmetric lines. Fix an ample
symmetric $\Theta_0$. There is a uniform $b_*>0$ with the following
property. For each rational $L$ as above and $0<b<b_*$, at all
sufficiently large divisible levels $n$ the Taylor map at any point
$P$ through total orders $<nb$ is surjective.
Its rows can be cleared together at finite places
and balanced at infinity with logarithmic cost divided by $n$
at most
\begin{equation}\label{geo:row}
 \widehat h_L(P)+C b\big(\widehat h_{\Theta_0}(P)
                    +\log(e/b)\big)+o_n(1).
\end{equation}
The error is taken with the geometric data and field of definition
fixed. For fixed $P$ the map $J$ at a fixed sufficiently small cutoff,
a right inverse $U$ and $1-UJ$ have joint logarithmic height $O_P(n)$.
\end{lemma}

\begin{proof}
Choose a very ample line $B_0$ with $L-2b_*B_0$ ample uniformly.
Write $L-b_*B_0$ as a bounded positive combination of finitely many
very ample lines using a finite rational simplicial cover. Local
parameters given by ratios of sections of $B_0$ yield all monomials
of order below $nb_*$, after multiplication by a nonvanishing frame
of the remaining line. This proves surjectivity also on prescribed
good fibres. The monomials give the inverse in those coordinates.
A change of parameters and frame involves fixed algebraic power
series and units raised to powers $O(n)$. On a fixed small polydisc
at each exceptional place, their norms and inverse transformation
norms are at most exponential in $n$, and elsewhere the expansions
are integral. Coefficient estimates through order $O(n)$ give
the assertion on $U$ and $1-UJ$.

For the sharper row estimate choose the parameters by translation
from the origin. In the finite list of projective embeddings choose
coordinate frames nonzero at $P$, and write $a_v$ for the smallest
of their projective norms at $P$. With normalized local weights $n_v$,
\[
 \sum_v n_v\log a_v^{-1}\le C(1+\widehat h_{\Theta_0}(P)).
\]
This follows by summing the projective heights and comparing ample
lines. At the exceptional places the logarithmic ratio of the
canonical and projective metrics is H\"older continuous with some
common exponent $\alpha>0$. Indeed after taking fixed powers, doubling
is given by quartics without common zeros on the variety. Its
one-step metric discrepancy is bounded and Lipschitz in chordal
distance, by the projective ideal identity on coordinate charts.
If doubling has Lipschitz constant $D_v$, choose $\alpha\le1$ with
$D_v^\alpha<4$ and sum the iterates with weights $4^{-i-1}$.
The addition law on the same charts moves $P$ by $O_v(|z|)$
in translated parameters $z$, uniformly in $P$. On the polydisc
of radius $c_v a_v b^{1/\alpha}$, the log norms of the chosen
frames therefore change by $O_v(b)$. At the good places the radii
$a_v$ suffice and the norms are constant on the open discs.
Cauchy's inequality, using the Gauss norm at finite places, costs
$nb$ times the logarithm of the inverse radius. The central frame
contributes $n\widehat h_L(P)$ in the sum over places. The basis
comparison above costs $o(n)$, as do the ideal representatives and
unit balancing over a fixed field. This gives \eqref{geo:row}.
\end{proof}

\subsection{Finite covers with a reserve for jets}\label{geo:cover}

First work on one block $X=A^s$ of dimension $r=gs$, with
a fixed ample $L=L_M$. There are $r$ very ample symmetric lines
$B_i$ and positive rational numbers $a_i$ for which, with
$d=B_1\cdots B_r$ the intersection number,
\begin{equation}\label{geo:volume}
 H=L-\sum_i a_i B_i\ \text{is ample},\qquad
 (1-\varepsilon)\chi(L)< d\prod_i a_i\le\chi(L).
\end{equation}
Decompose each real matrix $M_\tau$ into $s$ independent
row squares. Extend each square by zero on the other embeddings.
Approximate the row multiplied by $m$ by an integral row in an
order of $F$ acting on $A$, with bounded error in the full real
lattice. Pull back a fixed very ample multiple of $\Theta$ and add
a fixed very ample line on $X$. After division by the corresponding
multiple of $m^2$ these lines tend to the individual squares.
In \eqref{geo:rr} the coefficient of the product of $r$ independent
variables multiplying the limiting squares is $\chi(L)$. Taking
slightly smaller rational weights gives \eqref{geo:volume}.

Take a general pencil on each $B_i$ with parameter $z_i$.
The resulting rational map to $Y=(\mathbb P^1)^r$ has degree $d$.
Indeed the general complete intersection avoids the pencil base
loci, by imposing one extra hyperplane at a proposed base point.
The first $r-1$ general members cut out a smooth geometrically
integral curve by Bertini and connectedness of ample complete
intersections. On the normalized graph write $p$ and $q$ for the
projections to $X$ and $Y$, and $F_i=q^*\OO_Y(e_i)$. Each difference
$p^*B_i-F_i$ is effective. For $c=1/2$ choose $\varepsilon<(1-c)^r$
and a small $\delta>0$ with
\[
 F'=\sum_i(a_i-2\delta)F_i,\qquad
 d\prod_i(a_i-2\delta)>(1-(1-c)^r)\chi(L).
\]
Then $F'-cp^*L$ has an effective rational representative. Indeed,
$q_*\OO$ is torsion free of rank $d$, so the leading coefficient
of $h^0(nF')$ is the left side of the inequality. Multiply by a
section for $n(p^*L-F')$. Its image in $H^0(nL)$ meets a general
section of $ncL$ times $H^0(n(1-c)L)$ nontrivially by dimension.
The general section has no common component with the fixed effective
difference. Dividing it out proves the assertion.

Precompose the pencils with $[m]$ and a torsion translation.
The new degree is $d_m=m^{2r}d$, and the widths are $R_i=a_i/m^2$.
The new last curve is still smooth and connected, being an
\'etale pullback and an ample complete intersection.
On the new graph pull back the preceding effective difference and
divide by $m^2$. It leaves $cL$ and a reserve of $2\delta/m^2$ on
each parameter. Choose a generic basis $e_1,\ldots,e_{d_m}$ of the
new direct image over $Y$. After a fixed twist this sheaf embeds
into a free sum of line bundles in these coordinates by clearing
the poles of the coordinate maps. On a nonempty open set the
cover is finite \'etale, the basis is regular and all fixed
multipliers used in the embedding are units. Consequently the space
\begin{equation}\label{geo:box}
 S_n=\sum_{a=1}^{d_m}e_a\,
  \overline{\Q}[z_1,\ldots,z_r]_{\deg_i<nR_i}
\end{equation}
contains the sections of $ncL$ up to a common local unit even
after decreasing any $R_i$ by $\delta/m^2$. Indeed the twist adds
only $O(1)$ to each degree. Hence the box still gives all jets
of depth $<nr_0$ for a fixed $r_0$ with $cL-2r_0 B_0$ ample.
For initial width $k^2T$ take $r_0$ proportional to $k^2 T$.
The open set can accommodate finitely many prescribed points by
translating once more by a torsion point, using their Zariski density.
The jet assertion holds integrally away from a finite set for each
fixed chart. To obtain one exceptional set for all divisible $n$,
spread out the fixed sheaf maps and use products of generators
of a fixed divisible multiple of $cL-r_0 B_0$ and the monomials
of the proof of Lemma~\ref{geo:jets}.

Conversely \eqref{geo:box} embeds into $H^0(nL)$ with small cost.
For pencil sections $s_{i0},s_{i1}$ with pulled back versions
$s_{i0}',s_{i1}'$, send $e_a z^\beta$ to
\[
 \xi_n(\xi e_a)\prod_i (s_{i0}')^{nR_i-\beta_i}
                            (s_{i1}')^{\beta_i}.
\]
A fixed section $\xi$ of $n_1H$ clears the poles of the $e_a$.
Choose $\xi_n$ in $(n-n_1)H$ from bounded integer combinations
of the spanning sections above so that the common multiplier is
a unit at the prescribed points. Each point excludes one proper
linear subspace. Independence over the function field proves
injectivity. The normalized width increase is at most
$m^{-2}\sum_i a_i C(s_{i0},s_{i1})+o_n(1)$ since the pullbacks
are isometric. Choose the pencils first, then $m$, then take
$n$ divisible and large. The missing rank and the increase both
tend to zero by \eqref{geo:volume}.

On dual tapes the transposed map in \cite[\S6.23]{OA} is a
surjection from width $w$ plus this increase to width $w$.
Its neutral kernel has rank tending to zero and local length
tending to zero on each fixed interval. The same is true for the
identity projection removing the width increase. The resulting
identification preserves relaxed costs. Indeed joining approximating
cuts with the neutral kernel increases neither their cost nor their
limiting rank, and taking inverse images gives the reverse inequality.
This permits local checks on the original models even when the
auxiliary charts vary and have bad reduction at the place in question.

\subsection{One search on several covers}\label{geo:tables}

Use a separate chart for each actual factor, and their exterior
product for the top space. In this subsection $d_a$ denotes the
degree \emph{after} precomposition in block $a$, $d=\prod_a d_a$,
and $R_i$ are the parameter widths in \eqref{geo:box}. At an
unramified fibre over $s$, the $d$ by $d$ matrix of the values
of the basis on the $d$ branches is invertible. The matrix of
their Taylor expansions is therefore invertible modulo
$(x_i^{nR_i})_i$, with $x=z-s$. A lower set of exponents in that
box on every branch gives exactly the rows for the same lower
set on the $d$ coefficient polynomials. One branch accounts for
$1/d$ of this rank. For larger lower sets we use the reserve in
Section~\ref{geo:cover} on the individual branch.

On a band of length $\ell$ in a prescribed colour of a Galois
field of degree $d_0$, a branch score and its tail in units of
the entire tape are
\begin{align}
 f&=\left(1-u/h-\sum_{i=1}^{G} y_i/B_i\right)_+,\nonumber\\
 |[f>s]|&=\frac{\ell h}{Wd_0}\frac{\prod_i B_i}{d\prod_i R_i}
             \frac{(1-s)^{G+1}}{(G+1)!},\qquad 0<s<1 .
 \label{geo:tail}
\end{align}
Here $y_i$ is the Taylor index divided by $n$, and each aperture is
strictly within the jet reserve of its block. The band and age must
give an available box. This calculation uses only row independence,
the uniform scalar age distribution and the volume of a simplex.
The coordinate parameter used to move a row is $B_i$, even when
$B_i>R_i$.

We recall the geometric conditions for the Gaussian search in
\cite[\S\S6.35--6.39]{OA}. Put $D=G+1$, $T_N=N^{100D}$, and use
the scales $s_i$ of (6.103) there. Write
$\ell_*=h_*=N^{-2}s_0$ and $B_{*i}=N^{-1}s_i$. Choose an increasing
Galois field $F_*$ containing the fixed chart data, with
$d_*=[F_*:\Q]\le\log N$ and $\log|\Delta_{F_*}|/d_*\le N$,
by sufficiently slow exhaustion. On each parameter axis use the
primitive roots of unity of a distinct prime order
$\asymp NT_N^2$ unramified in $F_*$. The grid is one orbit over
$F_*$, since the inertia groups at these primes generate the
product of the cyclotomic groups. A nonzero polynomial over $F_*$
of fixed multidegree cannot vanish on the whole grid for large
$N$. Thus the grid lies in the required open set, also for the
integrality of the last curves. All its geometric branches are kept.
For the band use $T_N^2 N^4$ negative integral centres as in (6.109)
there, sufficiently far to the left.

Search in block order, replacing $R_i$ by $R'_i=d_a R_i$ on the
last axis of block $a$ only. With $v'_0=\ell_*h_* /(Wd_*)$,
$v'_i=B_{*i}/R'_i$ for $i>0$, set
\[
 m_*=\frac{\prod_{i=0}^{G}v'_i}{(D+1)!},\quad
 \sigma_*^2=\frac{2m_*}{D+2},\quad
 \Lambda_*=\frac{T_Nm_*}{\sigma_*},\quad
 K'_i=\frac{(D+2)T_N^2}{2v'_i}.
\]
These are the mean, second moment, scale and sampling factors of
the small simplex. The first two follow by integration of
\eqref{geo:tail}. Given the earlier parameters in a block,
the last labels are the points over every last parameter, hence
$d_a$ times as numerous as the last parameters.

Here are the independence and refinement checks on these lists.
For every earlier axis ordinary polynomial interpolation gives
independent prefixes of total depth at most $R_i$. After the
earlier parameters are fixed, restrict the basis to the smooth
last curve $C$. Its values in a single complete \'etale fibre
show independence over the last rational function field. If
$D_\infty$ is the pole divisor of the last parameter, the $d_a$
polynomials of degrees $<nR_i$ times these basis functions span a
subspace of
\[
 H^0(C,(nR_i-1)D_\infty+E)
\]
of bounded codimension, for a fixed pole bound $E$. Indeed
$\deg D_\infty=d_a$. Riemann--Roch gives simultaneous interpolation
up to bounded defect at any total length strictly below $n d_aR_i$
by a fixed proportion. In an interval of earlier Taylor indices
one must first eliminate by increasing earlier multi-index,
in a linear extension of the coordinate order. The matrix is
triangular, with precisely these curve matrices on its diagonal.
The loss summed over earlier indices and unused coefficients
is $O_N(n^{G-1})$. Endpoints follow by continuity. For one
small simplex the individual diagonal blocks are injective on
the specified rows by the invertible fibre matrix. This gives the
individual score distributions on the successive grades. Joining
other independent prefixes to the bottom of an interval respects
these statements by the modular law.

At a history where the later labels have yet to be chosen, the
part already set aside for an observation can be completed as follows.
For the finitely many prospective score levels $U$ in a coefficient
grade of dimension $b$, use a flag $L_j$ satisfying
\[
 \dim(L_j\cap U)=(j+\dim U-b)_+ .
\]
The nonvanishing minors defining these open conditions have
a product of degree polynomial in $n$ at fixed $N$ and fixed mesh.
An integer grid with more elements per coordinate than this degree
suffices. Lift in a basis selected from the spanning rows of the top
of the interval. Only the forward rows are needed, with logarithmic
size $O_N(n)$, so \cite[Lemma~6.112]{OA} applies. After splitting
the scalar age and offset into cells, the possible scores in
each such grade have a common distribution, or are identically
zero when the candidate band omits the cell. This flag puts
the scores in increasing order. Refine at the common cumulative
masses, with rounding disappearing in the rank limit.
The central intervals reserved for later probes retain both
endpoints. The last permutations must be made conditionally on
the earlier labels, with the same number of labels on each curve.

\begin{lemma}[Search on the product of covers]\label{geo:search}
For the above lists and the Gaussian lift of \cite[Theorem~4.41]{OA},
let $p_*$ be the mass of a single group at threshold zero as
in (6.108) there. For every fixed $z$ and every nonnegative,
uniformly bounded first flag $w'$ depending on $N$ and the fixed
diagram but independent of the auxiliary scales, the observation
trees of \cite[\S6.35]{OA} can be chosen with
\begin{equation}\label{geo:searchlaw}
 \frac{\text{mass of successful paths}}{p_*\prod_i K'_i}
      \longrightarrow e^{-z},\qquad
 \E_{\mathrm{success}}Q_{w'}\le\tau w'+o(1).
\end{equation}
Here $\tau$ is normalized integration of scores and $Q_{w'}$
is (6.133) there, the average of trace increments weighted by
the sampled scores on a successful path. Limits use the scale
filter of (6.103), common to all tests.
\end{lemma}

\begin{proof}
Use the search of \cite[\S\S6.35--6.39]{OA}. We verify the two
points affected by the covers, namely the law on a fixed path and
the placement of the intervals used to estimate the trace.

Before choosing scales, number the labels on every last curve of
block $a$ by the same index set of size $d_a(p_i-1)$, where $p_i$
is the prime order on that axis. Use the numbering for the selected
earlier parameters at every history and in every factor. The
numbering may depend on those parameters. Use the normalized age
$y_i/R'_i$ on each positive axis. The full age has mass one and
the segment for a trial has mass $v'_i$. Put
$\epsilon=1/\lceil\log N\rceil$ and $k_0=\lfloor\sqrt{\log\log N}\rfloor$.
There are enough distinct indices for the candidates and spare
labels in (6.139) of \cite{OA}. Indeed the ratio of the number of
labels to $K'_i$ is $\gg s_i$ on a positive axis and
$\gg s_0^2/d_*$ on the band axis, with constants for the fixed
charts. Both ratios dominate $1/\epsilon$.

Use the initial, central and outer cells and the probe lists of
(6.136) there. Only initial and outer cells require completion
before the later indices are known. Within each such cell order
the remaining grid cells by increasing sampled score and split
ties in a fixed order. The transverse flag above gives precisely
these grades for every later choice. The same order works for
every band containing that column, and the other bands give zero.
Keep a completed probe unchanged when extending the chain. Thus
each target cell of the selected tuple occurs once in each factor,
and the increments actually used in a trial of a selected label
are those same increments in the final test. All other trials
use disjoint increments. On a fixed path these are independent
centred Gaussians of variance the cell mass divided by the number
of factors, by the chain law of \cite[\S6.35]{OA}.

Consequently (6.137)--(6.143) there apply with $v'_i,K'_i$.
In detail, summing squared sampled scores on one block of probes
sets the current normalized trial age to zero with error
$O_D(\epsilon)$ on the unit cube. Integration over the other ages
gives $2/(D+1)!$, so the sum of the parameters in (6.137) is
$(1+o(1))K'_i/k_0$. A prescribed candidate of parameter $I_0$
has total statistic of variance $2I_0$ and covariance $2I_0/T_N$
with each standardized band score in the bin. The overlap
covariances for choosing the bin are unchanged, as the column
was retained in every completion. These are exactly the Gaussian
laws used for the stopping calculation in \cite[\S6.38]{OA}.
The mass for a prescribed bin and tuple is therefore
$(1+o(1))\epsilon^{D+1}e^{-z}p_*$, uniformly. Summing gives the
first assertion and makes the bin and the selected blocks jointly
uniform up to relative error $o(1)$.

For the second assertion rescale to $0\le w'\le1$ and put
$J(U)=\int_0^1|U\cap[w'>s]|\,ds$. This is supermodular with
increments bounded by rank increments. Permute the index sets
uniformly and independently across axes. Path masses are
unchanged by the preceding calculation of the path laws.
At a central history $H$ before axis $i$, write $[A_H,B_H]$ for
its interval, $\rho_H$ for its mass and
\[
 b_H=\E\big[J(B_H)-J(A_H)\big]/\rho_H .
\]
The expectation is over permutations at fixed decisions. In
each factor the probes through the selected block use one
nonselected label per position, using the spare when needed.
The selected label then contributes its initial part and the
central cells in their prescribed order. Any probe already made
on this label is included in its initial part. Hence the joins
giving the two endpoints have the law of sampling without
replacement followed by one fresh label. This holds conditionally
on the earlier indices, even on a last curve. The assignment of
candidates to positions drops out of this law. In particular
the interval law depends only on the earlier scales if probe
shapes are chosen successively as in \cite[\S6.39]{OA}.

For clarity, at $H$ measure the cost of a list of prefixes by
its expected increment of $J$ divided by $\rho_H$. For nested
lists with joins $A\subset B$ relative to the bottom of the
interval, a fresh entry $C$ satisfies $(A+C)\cap B=A$ whenever
the total mass is at most one. This follows from the prefix
independence above. Coupling the samples on their common
entries, supermodularity shows that the gain from a fresh entry
increases with the list. Choose $k_0$ probe blocks maximizing
$\sum_{j=1}^{k_0} k_0^{-j}d_j$ as in (6.144), with $d_j$ the
successive cost increments. Let $\lambda_H$ be the excess of
the maximum allowing all prefixes over the probe maximum.
Every full menu at one scale is in the next probe menu.
The shared prefixes define the same cuts for the same indices,
and the history law and $w'$ are fixed before the current scale.
Thus the maxima interlace and $\sum_{s_i}\lambda_H\le1$.

For $j<k_0$ let $r_j$ be the largest gain per unit mass from
one full menu entry after block $j$. Replacing block $j+1$
by repetitions of such an entry on fresh labels gives
\[
 \frac{r_j}{k_0}\le d_{j+1}+N^{-1/2}
             +k_0^{k_0}\lambda_H+\frac1{k_0(k_0-1)}.
\]
Indeed the new block has mass at least $1/k_0-N^{-1/2}$,
and the last term bounds the weighted loss from subsequent
blocks after division by the weight of block $j+1$. Since
$\sum d_j\le b_H$, the average of $r_j$ is at most $b_H+e_H$,
where $e_H\ll k_0^{-1}+k_0 N^{-1/2}+k_0^{k_0+1}\lambda_H$
has mean $o(1)$ over the current scale, uniformly in earlier data.

With $m'$ the sampled mean, the central contribution after
permutation averaging is $\sum_H\rho_H\xi_H b_H/m'$ over full
central histories, with sampled scores $\xi_H$. The other cells
contribute $O_D(\epsilon)$ by their mass within the score support.
For an initial segment $\mathcal I$ of central cells on axis $i$,
the initial part followed by $\mathcal I$ is one full menu entry.
Writing $\mu(C)$ for the cell mass gives
\[
 \sum_{C\in\mathcal I}\mu(C)b_{HC}
 \le r_j\left(\mu_{\mathrm{init}}+\sum_{C\in\mathcal I}\mu(C)\right).
\]
Integrate on the initial segments cut out by the decreasing
scores and work backwards through the axes. The initial mass
is at most $2\epsilon v'_i$, costing $O_D(\epsilon)$ per axis
after normalization. Averaging over block $j$ replaces $r_j$
by the bound $b_H+e_H$. Since $m'\sim\prod_i v'_i/(D+1)!$,
the coefficient of $e_H$ is at most
$C_D\rho_H/\prod_{l<i}v'_l$. These bounds sum to at most $C_D$
and are fixed before choosing the current scale. Thus the total
error has mean $o(1)$ over the scales. Markov's inequality and
the filter of (6.103) give $o(1)$ for each prescribed sequence
$w'$. The root value is $\tau w'$. Choosing permutations whose
success average is at most its mean proves \eqref{geo:searchlaw}.
\end{proof}

\subsection{Local comparison with a common field}\label{geo:movement}

We give the deduction from Lemma~\ref{geo:search}, keeping track
of the change from $R'_i$ back to $R_i$. Write $v_0=v'_0$,
$v_i=B_{*i}/R_i$ for $i>0$, and $K_i=(D+2)T_N^2/(2v_i)$.
After $i$ moves let $\mathcal P_i(z)$ be the join of the remaining
high levels at Gaussian threshold $\sigma_*(T_N+z/T_N)$.
Use the normalizations
\begin{equation}\label{geo:account}
 a_i=d\,p_*\prod_{i\le j<D}K_j,\qquad
 a_0=p_*\prod_jK'_j,\qquad a_D=d\,p_* .
\end{equation}
First translate the band to a group at $x$, then replace each
parameter list by one parameter. Every tuple still carries all
$d$ branches. The comparison at one place matches a given old
branch with just one new branch, which may depend on the place.

Here are the height estimates needed for these moves. At a
parameter tuple $s$ of total height $H_s=\sum h(s_i)$, the
simultaneous logarithmic width increase of Taylor rows
$y_i\le b_i\le R_i$ is at most
\begin{equation}\label{geo:height}
 \sum_iR_i h(s_i)+
 C\sum_i b_i(1+H_s+\log(eR_i/b_i))+o_n(1).
\end{equation}
On the \'etale open take a primitive element with separable
equation and expand it at the chosen root. In the equation for
its increment, solved for the linear term, the coefficients have
joint height $O(1+H_s)$ by the root height bound. In the expansion
tree of a coefficient of total degree $l$, at most $l$ vertices
contain a parameter increment and all remaining vertices have at
least two children. There are at most $2l$ vertices and at most
exponentially many labelled trees. This bounds all coefficients
through order $l$ jointly by $O((l+1)(1+H_s))$ in logarithmic
height. The same argument applies to the basis functions. The
binomial coefficients in translating the polynomials contribute
the logarithms in \eqref{geo:height}. At larger fixed apertures
one still has a bound $O_s(n)$ before division by $n$.

Write $R_E=\log|\Delta_E|/[E:\Q]$. The discriminant term in
\cite[(6.65)]{OA} for one branch is $h_*R_E$ up to an absolute
factor, where $E$ contains the label and the required fixed data.
Indeed the colours extending a fixed embedding of $E$ can be
grouped even for nonnormal $E$. In the local calculation of
(6.70)--(6.72) take the compositum of the selected completion
with the maximal unramified subfield of the top completion.
It has the full residue field. The remaining extension is totally
ramified and its different is computed by the uniformizer derivative.
Summation with local weights subtracts the relative log different
$R_{\mathrm{top}}-R_E$. For horizontal label $P$ the row at colour
$\gamma$ uses $\gamma^{-1}P$, whose stabilizing coset is given by
an embedding of a conjugate of the point field. The initial fields
cost $R_{F_*}+O(\log N)$ by the derivative of the cyclotomic
equation and the bounded degrees of the branches. When a new
parameter of height $H$ is rational, the new cost is
$C_{\mathrm{old}}+O_d(1+H)$ with the chart fixed. For a simple extension
$E=E_0(\alpha)$ of relative degree $b$, the bound used here is
\[
 R_E-R_{E_0}\le (b-1)(2h(\alpha)+\log 2).
\]
At each finite place make the conjugates integral by an integral
projective change after an unramified extension with sufficiently
large residue field. The power basis discriminant bounds the
maximal order discriminant by the sum of projective contacts of
ordered pairs. The product formula gives the displayed inequality.

For the band move the initial grid with all its branches is stable
under $\Gal(\overline{\Q}/F_*)$. At a fixed test first refine
colours to a fixed normal field containing the chart and its data.
Conjugate the equations, basis and point together on each colour.
Translation to the identity colour then uses the original chart.
By the Chebotarev calculation of \cite[(6.113)--(6.114)]{OA},
the comparison parameter divided by $M=We^x$ has total weight
asymptotic to $v_0$ for the small trials and to
$V_0=h(1-e^{-\ell})/(Wd_0)$ for \eqref{geo:tail}.

For the new small trials compute the cost in the polynomial
coordinates of \eqref{geo:box}. Each parameter $\zeta_i$ is a root
of unity, so $\sum_i R_i h(\zeta_i)=0$ in \eqref{geo:height}. The point on a
branch need not be torsion. Its basis function occurs only once
in each monomial. With $R_E\le N+O_{\rm chart}(\log N)$ as above,
the height of a new small trial $F$ satisfies
\begin{align*}
 \frac{\mathfrak h(F)}{m_*}
 &\le e^{x+O(\ell_*)}\!
 \left[W+C_{\rm chart}\left\{
 h_*(\log(2/\ell_*)+R_E)+
 \sum_i B_{*i}\log(eR_i/B_{*i})\right\}\right]\\
 &\le M(1+O_{\rm chart}(N^{-1+o(1)})).
\end{align*}
Here $h_*=N^{-2+o(1)}$ and $B_{*i}=N^{-1+o(1)}$.

For a parameter move choose one large positive integer $t$ in
a progression keeping its contact with every old coordinate bounded
at the finitely many excluded places. Avoid the finitely many bad
values on each parameter line. At the remaining places the contact
$c_v(t,s_i)$ satisfies
$\sum_v n_v c_v(t,s_i)=H+O_{\mathrm{old}}(1)$, $H=\log t$, by
the product formula for $t-s_i$. In the common residue disc
the \'etale chart lifts the new parameter uniquely from the old
branch. Changing the centre in one coordinate from order $l$ to
order $l'>l$ gains divisibility of logarithmic depth
$(l'-l)c_v(t,s_i)$. To check this even past the polynomial box,
write $L_{\alpha,s}$ for a Taylor row. On the matched branch
we have the convergent identity
\[
 L_{\alpha,s}=\sum_{j\ge0}\binom{\alpha_i+j}{j}
                (s_i-t)^j L_{\alpha+je_i,t}.
\]
All later rows remain integral by the \'etale model. Work with
$\operatorname{ord}_p(p)=1$. The old data are unramified at
the comparison place, and the matched branch lifts over the
same unramified local field. Thus
$k=c_v(t,s_i)/\log p=\operatorname{ord}_p(t-s_i)$ is a positive
integer, even if the final common field ramifies there.
Let the two score levels be $s_0>t_0$. For a term lying beyond the
allowed prefix by extra thickness $\delta\ge0$, in the units
of (6.79) of \cite{OA}, one has
$j/n\ge B_i(s_0-t_0+\delta/h)$. Thus
$kj/n-\delta\ge kB_i(s_0-t_0)$ when $h\le B_i$.
At finite level allow $o(1)$ in the normalized index gap
from rounding. First take any strictly shorter duration, then
pass to the endpoint by continuity of length. This cuts off
the entire tail at the required depth. The retained lower jet
prefix has an integral right inverse.
Consequently (6.79) there applies
with duration parameter $\nu_- B_i c_v$ provided $h\le B_i$,
where $\nu_-=\inf_I e^t$ with $t$ now the frequency variable.
The retained test after the band move has age $1/N$, so this
condition holds eventually. With $M=e^xR_iH$ the total ratios
are asymptotic to $v_i$ and $V_i=B_i/R_i$ respectively.
For the auxiliary comparison of (6.119) at a parameter move,
take the full polynomial prefix at a different fixed rational
centre on axis $i$, with aperture $R_i-B_{*i}$ and age $1/N$.
Its total comparison weight divided by $M$ tends, up to the
band factor $1+O(\ell_*)$, to $1-B_{*i}/R_i$ as $H$ grows.
Complementary polynomial interpolation gives prediction zero
before moving this prefix to $t$. Afterwards the prediction on
each new small trial is at least
$1-Nh_*-B_{*i}/(R_i-B_{*i})$. For the band move use the ramp
on $(0,1/N)$ of thickness $W(N-1)$ on all colours, translated
to cover the new group as in \cite[lines 38913--38915]{OA}.
Its relative weight is
$(N-1)(1-e^{-1/N})+O(N\ell_*)+o_x(1)$, with the same change
from zero to $1+O(N^{-c})$ in the prediction for some $c>0$.
These auxiliary comparisons use the whole coefficient space
on the other axes and incur no factor $d$.

At a parameter move, by \eqref{geo:height} and the discriminant bound
the cost of a new small trial is at most $m_*M(1+O(N^{-c}))$.
The terms multiplying $H$ in the error have coefficients
$N^{-1+o(1)}$ and $N^{-2+o(1)}$, respectively.

Choose \emph{all} comparison lists for a given $N$, including the
lists for every scale and every possible matched branch, before
taking their common normal closure $K_0(N)$. For each fixed
outer diagram include the first $N$ subdivisions of the
generator bands and the first $N$ finite replacement apertures
in the exhaustion for omitted coordinates and digit tests.
The initial negative band centres and labels are common to
every list. The replacements may depend on the initial generator
and the tuple of scales. At each step for this choice use one
new centre, one $M$ and one new join $\mathcal P_{i+1}(z)$
for all old small trials, all possible retained branches and
the auxiliary comparison. Only the matching of branches varies
with the place. There are finitely many choices at this stage.
To justify this order, let $q_N$ denote the standard
normal tail at $T_N$. For an old test in a list at durations
$\alpha_v$ the common subobject in the proof of
\cite[Lemma~6.118]{OA} bounds the local distance by
$2\sqrt{\alpha_v C_v}$, where $C_v$ is the kernel length of the
old slot map at that duration. By the isogeny bound
$\sum_v n_v C_v\le C_{\mathrm{old}}$ independently of the later field
by the preceding grouping of colours. Places failing the distance
bound $\alpha_v q_N^3$ therefore cost at most
$4q_N^{-6} C_{\mathrm{old}}$ in total weighted duration. This loss can
be allowed for before choosing the new height. With $N$ fixed
take the height large enough to make the relative loss $<N^{-10}$
and the old lifted level costs $\le M q_N^3$, using (6.97) there.
The local comparison requires that inertia fix the participating
labels. Then $\gamma^{-1}P$ is constant on $I_v\gamma$, an entire
coefficient component in (6.68). Ramification of unrelated labels
does not split the comparison. Choices of branches at individual
places are made from the lists already included in $K_0(N)$.

With these normalizations the proof of (6.132)--(6.134) in
\cite{OA} and \eqref{geo:searchlaw} give
$p_0(z)\ge e^{-z}$, where $p_i(z)$ denotes the limiting ratio
$|\mathcal P_i(z)|/a_i$. For $\mathcal B u(z)=\int_z^\infty u(r)\,dr$
the subcut and height inequalities (6.119)--(6.122) there give
$\mathcal Bp_i\le p_{i+1}$. We detail the grid error in this
deduction. At a parameter move ($i>0$), the new join at $z$
contains the level at threshold $z$ of the branch matched at
the given place. At the band move ($i=0$), translation by $\log p$
can put the centre between grid points.

Write $T=T_N$ and $\epsilon=1/\lceil\log N\rceil$. On the same
matched branch let $X,Y$ be the standardized Gaussian scores at
the translated centre and the nearest grid centre, respectively.
The mesh is at most $\ell_*\epsilon^6/T^2$ by
\cite[Definition~6.131]{OA}. On the overlap the scores use the
same Taylor rows and ages. Thus the normalized covariance is the
fractional overlap, and $\rho=\E(XY)\ge1-\epsilon^6/T^2$.
In the proof of \cite[(6.121), p.~689]{OA} use the interval
from $T+(z+\epsilon)/T$ to $T+r/T$ in standardized units, for
each fixed endpoint $r>z$ of the partition. For
$X\ge T+(z+\epsilon)/T$ the conditional mean $\rho X$ exceeds
$T+z/T$ by at least $\epsilon/(2T)$ for large $N$, and the
conditional standard deviation is at most $2\epsilon^3/T$.
Consequently the rank missed by the new join is bounded by
\[
 \Pr\{X\ge T+(z+\epsilon)/T,\ Y<T+z/T\}
       \ll_z q_N\exp\{-1/(32\epsilon^4)\}.
\]
This bound is uniform in the place. The comparison uses just
one branch per old trial at that place, with the weights summed
as in (6.113). The number of levels times $q_N/a_i$ is $N^{o(1)}$
for the fixed covers, so the loss remains negligible after
summation, even with the polynomial factors in (6.121).
For a fixed finite partition $(r-z-\epsilon)/(r-z)\to1$.
The coefficient of $r-z$ is therefore asymptotic to
$\sigma_*v_i/(T_N\Lambda_*)=1/K_i$, and $a_i/a_{i+1}=K_i$.
Taking the limit before refining the partition proves the
claimed inequality. The end consists of $d$ groups each of rank
$(1+o(1))p_*e^{-z}$ by (6.108). Hence
\[
 e^{-z}\le\mathcal B^D p_0(z)\le p_D(z)\le e^{-z}.
\]
One may first integrate over bounded intervals using lower sums.
Monotonicity and continuity of the common bound force equality at
every stage. For clarity, the cut is fixed in the equality
argument of \cite[\S6.35]{OA}. For two bounded inputs $f,g'$
choose the observation tree for $w'=f\vee g'$ shifted by a
constant to be nonnegative. On this one tree the sampled trace
for $w'$ dominates the maximum of the two shifted sampled
traces. The success estimate and (6.132) there bound the two
restricted laws from the same samples. Applying
$\min(x,a)+(y-a)_+\le\max(x,y)$ gives
\[
 \tau\min(Sf,a)+\tau((Sg'-a)_+)\le\tau(\bar f\vee\bar g').
\]
The single input version bounds every upper tail integral by
the original one. Here bars denote first limits and $S$ denotes
restriction of the rescaled lifts. These are the bounds in
(6.102) for arbitrary uniformly bounded first flags independent
of the auxiliary scales. The reverse estimates for equality of
laws will be used only for the specified generators. For a specified branch
the final predicted score tends to one on its matched group.
Thus the terminal lower bound for the quantity defined in (6.125) is $e^{-z}/d$ for
each positive test threshold below one.

\subsection{Apertures larger than the polynomial widths}

There is a further issue in (6.126) of \cite{OA}. An aperture $B_i$
can exceed $R_i$, giving an integration interval shorter than is
needed to recover \eqref{geo:tail}. In a parameter move all new
small trials are supported on one cut $T_i$, the polynomial
prefix of depth $B_{*i}$ at the new centre on the whole fibre
and all other coordinates, in the common band and colour at age
$1/N$. The old branch support meets $T_i$ trivially. Indeed use the
reserve of Section~\ref{geo:cover} to decrease $R_i$ by $B_{*i}$
and then multiply by $(z_i-t)^{\lceil nB_{*i}\rceil}$, allowing
one further degree in the reserve. The multiplier kills the new
prefix and is a unit at the old point. This proves the assertion
for coefficients, hence on age cells by \cite[Lemma~6.112]{OA}.

Let $H_f$ denote the Gaussian lift of $f$ divided by $\Lambda_*$.
For a test $f_i$ on a single branch at a parameter move
$1\le i\le G$, with all apertures within the jet reserve as in
\eqref{geo:tail}, we claim for each fixed $a>0$ that
\begin{equation}\label{geo:reverse}
 \big|[H_{f_i}\ge a]\cap\mathcal P_{i+1}(z)\big|
       =o(q_N N^{-b})\quad\text{for every fixed }b.
\end{equation}
At fixed $N$, sample $f_i$ from below on a sufficiently fine
finite grid in the age and Taylor indices. Fix the grid before
the divisible level limit, with error below $q_N^3$ in flag
distance. This leaves only finitely many coefficient groups
and age cutoffs.
Split in the first lattice by completing its coefficient rows
and those of $T_i$ together to a basis. For the age chains one
uses relative complements. If a full prefix is $A\oplus A'$
with $A$ in a coefficient summand $B$ and $L$ complements that
full prefix, then $(A'\vee L)\cap B$ complements $A$ in $B$
when the splitting is taken inside the box. A complement of the
whole prefix can be obtained using disjoint bands of the remaining
mass. Repeating on nested intervals gives a splitting with $T_i$
in the zero part. Negate the rounded scores on this splitting
to get a flag $f_i'$. Every new small trial has prediction zero
against $f_i'$ by (6.107). The lower bound following that formula
puts their entire join in $[H_{f_i'}\ge-a/2]$ up to negligible
rank. The two split flags have midpoint zero. The Gaussian lift
preserves their midpoint, so the two lifted scores are opposite
in the pair law. In particular the level at $3a/4$ of the
rescaled lift of the rounded flag has zero intersection with
$[H_{f_i'}\ge-a/2]$. The rank of $[H_{f_i}\ge a]$ modulo this
$3a/4$ level is at most $16q_N^6/(a^2\Lambda_*^2)$ by the
second moment of the score difference. This proves \eqref{geo:reverse}.

Let $t_i(z,a)$ denote the expected intersection of $\mathcal P_i(z)$
with $[H_{f_i}\ge a]$, divided by $a_i$ in the limit, under the
successive place choices with probabilities proportional to
$n_v\alpha_v$. For these single branches and $i>0$ integrate
over $[a,1]$, $0<a<1$, in the proof of (6.126). The term
left over from (6.118) and (6.120) is
\[
 ((1-a)V_i-1+o(1))\,
 \big|[H_{f_i}\ge a]\cap\mathcal P_{i+1}(z)\big|.
\]
It disappears on division by $a_{i+1}$ by \eqref{geo:reverse}.
Each $V_i$ is fixed at this stage. The other terms use the
matched branch as before, by the order comparison in
\cite[Lemma~6.135]{OA}. At the band move $V_0\le1$, so the
original interval already suffices. Iteration gives
\[
 \mathcal B^D t_0(\cdot,a)(z)\ \ge\
 \frac{e^{-z}}d\left(\prod_{i=0}^G V_i\right)
                   \frac{(1-a)^D}{D!}.
\]
The right side is $e^{-z}$ times \eqref{geo:tail} at $a$ times
$(1-e^{-\ell})/\ell$. Subdivision removes the last factor.
The reverse bound on integrated tails is (6.102).
Consequently the branch laws agree.

For full polynomial tests the old support can meet $T_i$.
Here each coordinate already ranges over $[0,R_i]$, and the
original interval $[a,a+1/V_i]$ in (6.126) gives precisely the
uniform increment on $[0,R_i/B_i]$. All terminal branches
contribute, so the terminal share is one. For prime digit flags
use the same intervals with $V_0=1$, taking the finite replacement
apertures on the omitted axes to infinity as in
\cite[(6.127)--(6.128)]{OA}. Neither calculation uses
\eqref{geo:reverse}. The two-flag argument of
\cite[\S6.34]{OA} now gives the pair laws and joins for the
class generated by these tests, constants, shifts and positive
dilations.

For transfer of degrees and local comparisons use one composite
filter throughout \cite[Lemma~6.85 and Proposition~6.87]{OA}.
For a fixed sector of weight $\delta$, reference scores bounded
by $A$ and $B$ give a first minimizer bounded by $A+\delta B$
by the emitter bound in \cite[\S6.40]{OA}. It depends on the
whole first diagram and $K_0(N)$, independently of the auxiliary
scales, so (6.102) applies. The common Gaussian lift preserves
the minimization before restriction. Above any fixed upper cutoff
strictly larger than the input bound, the restricted mass tends
to zero by the successful path estimate. Below a fixed cutoff
strictly smaller than the lower input bound, both mass and second
moment tend to zero by (6.107) and the estimate following it.
Thus after clipping above we have convergence of second moments,
and further clipping below has vanishing $L^2$ error
\cite[lines 39328, 39716]{OA}. Since the top rank $WT^G$ stays
bounded for the fixed diagram, the lower tail integral tends to
zero as well. This is the minimizer argument of
\cite[\S6.40]{OA} with $WT^G$ in place of $WR^g$ after restoring
the coefficient units. The relaxation uses that same filter
before passing to a quotient by any neutral kernel.

These assertions refer to the fixed top model. We make the
passage required across different decrements explicit at the end
of this appendix.

Here is the realization step. In probability units take the
restricting cut $C=\mathcal P_0(0)$ and rescale scores by
$1/\Lambda_*$. If $A_0$ denotes the top rank including the
coefficient multiplier of the chart, multiply units on the
restricted side by $A_0/|C|$. This gives rank $A_0$ and height
$A_0\mathfrak h_{\mathrm{old}}(C)/(\Lambda_* |C|)$ in the new units.
The latter tends to zero since the initial band centres can be
chosen to make the old height less than $\exp(-2T_N^2)$,
by (6.97) and \eqref{geo:height}, whereas
$|C|\sim p_*\prod_i K'_i\ge (1+o(1))q_N$.
Apply \cite[Lemma~6.101]{OA} to these restricted arrays.
Indeed the fields exhaust all fixed fields, the Gaussian
realizations have the coordinate graphs, separating flags and
binary permutations of Theorem~4.41(3) there, and the restricted
ranks have finite limit. Group the places above each fixed
place before this limit. Hence the realization preserves the
specified generic lattice operations and local lengths for each
fixed duration. The same lemma allows passage to the opposite
convention. This step uses bounded rank only after restriction.

\subsection{From point tests to walls and fibres}\label{geo:transfer}

A wall along a homomorphism $v$ removes thickness $s$ by
multiplication with
\[
 \theta([l]v x)^{ns/(e l^2)},\qquad \theta\in H^0(A,e\Theta).
\]
To clear a row denominator $r$, replace $v$ by $rv$ and $s$ by
$s/r^2$. This preserves the removed polarization.
The cost in width is $O(l^{-2})+o_n(1)$ in canonical coordinates.
Choose divisors with no common component for different labels.
For independent rows this follows from surjectivity to $A^2$.
On proportional rows avoid the finitely many components already
chosen by using base point free systems. Repetitions of one label
use the same section. Thus joins of the dual kernels take the
maximum thickness for each label by divisibility. If the remaining
matrix fails to be positive definite, approach the first boundary
along the segment of removals. The determinant tends to zero, so
the join fills the space. For a single row the determinant is
affine in its thickness, which gives the two-label cover whenever
the starting matrix is positive.

We explain why these kernels are among the transferred cuts.
On an irreducible divisor $Z$ in a block of dimension $r$, a finite
set of smooth points detects orders $j\le Cn$ up to $\epsilon n$,
uniformly in $n$. Otherwise, dividing a section of $nL$ by its
true order $k<j-\epsilon n$ leaves on $Z$ a nonzero section of
$(nL-kZ)|_Z$ vanishing to order at least $\epsilon n$ at all
these points. Use a finite projection $\pi:Z\to\mathbb P^{r-1}$
and a complementary section to embed this line into the pullback
of $\OO(C'n)$, uniformly for $k\le Cn$. The norm is a nonzero
polynomial of degree at most $C'n$ times the degree of the
projection. A Cartesian grid in the \'etale open with more than
$2rC'\deg(\pi)/\epsilon$ points per direction, and one lift of
each grid point, contradicts successive univariate Hermite
interpolation. A zero-dimensional $Z$ is tested directly. For
a fibre of a primitive integral row one can take the row as first
coordinate. Multiply into a larger product line by a section
nonzero at the generic point of the fibre, and apply the same
grid argument to every normal coefficient on the remaining factors.
This also treats weighted total orders on separate blocks.
Give every parameter of a block the same weight and free blocks
a fixed positive weight after normalizing the intercept to one.
A deficit $\epsilon n$ in weighted order forces the coefficient
to vanish to order at least $\epsilon n$ divided by the largest
weight at the grid points. Thus finite tests suffice. All
apertures fit by choosing $T$ large for the finite list.
In particular the normalized free aperture stays fixed in the
test for small points below.

The coefficient $d_Z$ in a required order $nd_Z/l^2$ may tend
to zero when row denominators are cleared. For each $d_Z>0$
divide a band of length $1/2$ into $l^2$ equal parts and use
the score
\[
 \big(1-u/l-l^2y/d_Z\big)_+
\]
at each detecting point, where $y$ is the total Taylor order
divided by $n$. For all occurrences of the same component in the
finite diagram use a common grid of accuracy at most $l^{-3}$
times its smallest positive coefficient. These scores are bounded
by one. For fixed rows the aperture $d_Z/l^2$ lies within the jet
reserve for large $l$. At the subsequent parameter moves the age
is $1/N$, with $N$ tending to infinity at fixed rows and $l$.

In each part take the age prefix through $2w$. These prefixes
have total area $w$ and fill the generic tape by scalar
interpolation. At a fixed positive continuity threshold $\eta<1$,
the tested orders there recover at least the fraction
\[
 1-\eta-(2w+1)/l-o_n(1)
\]
of every prescribed order. Indeed the age costs at most $2w/l$,
the grid costs at most $1/l$ after division by $d_Z/l^2$, and
rounding vanishes in the innermost limit in $n$. Conversely each
positive level lies in the wall kernel by divisibility.

To bound the missing rank, decrease all removed thicknesses by
the same relative fraction $\delta$. For top matrix $TI$ this
replaces the remaining matrix $M_j$ by
$(1-\delta)M_j+\delta TI$. The matrices stay bounded on the fixed
diagram, so by \eqref{geo:rr} and continuity of the determinant
extended by zero outside the positive cone, the loss tends to zero
with $\delta$, uniformly in $j$. Thus for any $\delta>0$ we may
take $\eta<\delta/2$ and then $l$ sufficiently large. Passing to
the inner limits and exhausting the strict positive support through
such thresholds identifies it with the entire kernel. This
transfers the kernel with cost zero. Only the prefixes through
$2w$ were required to be independent.

Take the prime and wall quotients, average over the finite
translations of \cite[\S6.15]{OA}, and then exhaust the finite
diagrams. Matching indices give the same compositions by
multiplication of sections, and unmatched boundary indices have
proportion tending to zero. This uses the scalar part of the
assembly proof, with the prime projections and empty coefficient
tests of \cite[Proposition~6.111]{OA}. Completion from large widths
and extension of the wall arrows use Lemmas~6.69 and 6.55 there.
The assembly in Section~\ref{geo:assembly} gives full restriction
families of multiplier $\prod\det B$ with these wall laws. No triangle for theta
divisors is used here.

\subsection{Ranks, projection and cost of point packets}\label{geo:packets}

For a primitive column $v$ in $A^s$ let $Y_v(P,b)$ denote the
dual packet for normal orders $<nb$ along $v^tx=P$. Choose
$c$ sufficiently large with $c\Theta$ very ample. We require
\[
 cb<\min\big\{(v^tB^{-1}v)^{-1},\ \|v\|^{-2}\big\},
\]
omitting the second bound for $g=1$. After dividing out the slot
area its rank is
\begin{equation}\label{geo:packet}
 \det B\,(v^tB^{-1}v)\frac{\|v\|^{2g-2} b^g}{g!\kappa}.
\end{equation}
In integral coordinates with $v^t x$ first, the fibre has trivial
normal bundle. Its restricted line has
\[
 n^{g(s-1)}\kappa^{s-1}\prod_\tau
 \big[(\det M_\tau)(v^t M_\tau^{-1}v)\big]
\]
sections by the cofactor formula, where $M=M_j(B)$.
Each normal layer consists of copies of that
line. The remainder $M-cb vv^t$ is ample at all embeddings.
Its large divisible powers restrict surjectively to the fibre
by Serre vanishing. Multiply these sections by monomials in
$c\Theta$ with prescribed leading Taylor monomial of degree $<nb$,
homogenized to degree $nb$ using a unit at $P$. Successive
elimination proves surjectivity onto all layers. Their total
multiplicity is $\binom{nb+g-1}{g}$. This proves \eqref{geo:packet}
and the same argument on good fibres gives saturated model rows
by base change. For a point of a separate block of $s$ axes
the rank factor for orders $<nb$ is $b^{gs}/((gs)!\kappa^s)$.

To pass from top to remaining widths, multiplying by the removed
walls changes total normal order at the generic point of a fixed
fibre by $O_j(n/l^2)$. Each fixed section has bounded order at
every point by intersection with curves. Smooth pullback preserves
the order and the orders add, since the associated graded ring at
the generic point of the fibre is a polynomial ring. This applies
also to positive weights on separate blocks. The order error gives
a vanishing rank error by integration in the age variable. Thus
the same top scores $(t-u-\sum_i\beta_i y_i)_+$ give the
corresponding scores after projection. This is an assertion
about strict levels, since projecting a cut amounts to joining
it with the specified kernel and then taking the quotient.

For a fixed list of separate blocks use one point per block, with
normalized total orders $y_i$. Up to the small permitted cutoff,
their distribution is the product of
\[
 \Pr(y_i<b)=b^{r_i}/(r_i!\chi(L_i)),\qquad r_i=\dim X_i,
\]
and uniform age, by tensoring the independent coefficient rows.
The complement beyond the cutoff is one last cell. The scores
above with $t/\beta_i$ below the cutoff on all active coordinates,
and the age ramps, generate a cone by sums, maxima, positive
multiples and subtraction of nonnegative constants followed by
positive part. Expand each expression as a maximum of affine
functions including zero. The larger apertures of this finite
expansion were allowed for in choosing $T$. At each index, replace
a nonpositive term selected from an original ramp by its zero
choice. This can only increase the score and frees the corresponding
unused variables. Hence the joined rows are spanned by the indicated
small prefixes and free factors. On a free factor a row above the
cutoff expands in the full basis. Lower rows expand within the
lower prefixes. This verifies the cone calculation without any
independence assertion past the cutoff. Pair laws preserve the
midpoint relation, and \cite[Lemma~6.96]{OA} gives all the finite
lattice operations in this one frame.

For clarity, a projection with kernel $K$ maps the intersections
in this frame onto their counterparts when both widths are allowed.
For one strict level $U$ the identity
$|K\cap U|=|U|-|U'|$ follows from the preceding projection rule.
Inductively let $Z$ be $K$ intersected with a list of earlier
levels. For a further score $f$ the integral
$\phi(f)=\int_0^\infty |Z\cap[f>t]|\,dt$ is additive on the cone
by the induction hypothesis, being a difference of two integrals.
By the two-flag inequality \cite[(6.60)]{OA},
\[
 \phi(f)+\phi(g)=\phi(f+g)
       \ge\phi(f\vee g)+\phi(f\wedge g).
\]
The reverse inequality holds at each level by modularity and
containment. Thus equality holds almost everywhere and by limits
for strict levels at zero. Shifting the two scores gives arbitrary
positive levels. Inclusion-exclusion with the join, which is again
a level, proves the induction. The rank identity gives surjectivity
on the intersections. Intersecting $u+\beta y_i<\beta b_i$ with
$u<h$ and letting $\beta\to\infty$ now gives the rectangular packets.

For a whole inverse image by an isogeny $q:X\to X'$ of degree $d$,
use a common symmetric auxiliary line $H$ on $X'$ with
$q_*\OO_X\otimes H$ globally generated. Choose $d$ sections forming
a basis at the generic points of the specified fibres, and one
section of $H$ nonvanishing there. This is a finite open condition
over an infinite ground field. Multiplication gives injections
\[
 H^0(nL)^{\oplus d}\ \longleftarrow\
 H^0(nL-H)^{\oplus d}\ \longrightarrow\ H^0(nq^*L).
\]
Their codimensions are $O(n^{\dim X-1})$ and normalized width
increases are $o(1)$. The right arrow uses the sum of the pulled
back sections multiplied by the chosen basis. Finite flatness
gives $q_*(J^a\OO_X)=J^a q_*\OO_X$ for the base ideal $J$,
so that the conditions agree on the entire inverse image.
In particular the sheets of $[k]$ cost only the field of the
original point. When using $[kd_i]x_i$ on different axes with
$d_i\in 2^\Z$, clear all denominators with $k$ and list the
branches on a common finer cover before taking limits. On a
noncoordinate column, complete $v$ to an $M^{-1}$-orthogonal
basis over $F$ and clear denominators in the other rows.
This is an isogeny with first target width $(v^tM^{-1}v)^{-1}$.
Consequently the estimate on a separate factor applies. All
local rank checks are still made in the original model.

For the indicated rectangle $Y$ supported on a band of length
$\ell$, age $h$ and slot width $w$, its cost satisfies
\begin{align}
 \frac{C_w(Y)}{|Y|}\le \bar\nu\bigg(&w+
 C h\big(\log(2/\ell)+R_E\big) \nonumber\\
 &+\sum_i\big\{\widehat h_{L_i}(P_i)
 +C b_i\big(\widehat h_{\Theta_i}(P_i)+\log(e/b_i)\big)\big\}\bigg).
 \label{geo:cost}
\end{align}
Here $\bar\nu=\ell^{-1}\int_I e^t\,dt$, the lines on active
factors are in fixed compact positive sets and $E$ contains
the labels and fixed data. The constants are independent of
unrestricted spectator factors. We detail the transfer of this
bound. For age bound $h$ and order bounds $b_i$, grouping the
rows by their age cutoff as in \cite[(6.77)]{OA} and applying
\eqref{geo:row} gives the bound in the first system at large
width $w'$. For asymptotic additivity of integrated costs in
\cite[Proposition~6.121]{OA}, one needs bounded shifts for the
integral operator rounding of (6.85) there. At a fixed mesh use
the rows of $J$ and ordinary supplementary rows. The annihilator
of any prefix is spanned by the later columns of $U$ and the
columns of $1-UJ$. Choose nested bases from these lists. Their
outer products with the adapted rows span the spaces of operators
respecting the prefix conditions, since in such bases the
conditions set individual matrix entries to zero.
Lemma~\ref{geo:jets} supplies the required logarithmic bound
$O_P(n)$, also with identity coefficients on unused axes.
Integral splittings use projectivity of the saturated successive
quotients. In the uniform mass parameter the inverse distribution
is H\"older of exponent $1/r_i$ up to the last cell, sufficient
for the mesh approximation in (6.81)--(6.85). One first lets $w'$
grow at fixed mesh and then refines the mesh.

Take $f_0=(h-u)_+$, $f_i=(\beta b_i-u-\beta y_i)_+$ and
$g=\min(\epsilon,f_0,f_1,\ldots)$. Both $\sum f_i$ and
$\sum f_i-g$ are in the cone since the latter is the maximum of
the sum minus $\epsilon$ and the sums missing one term.
The integrated cost argument of \cite[Chapter~6, source lines
37259--37273]{OA} bounds the second cost integral for $g$ by
the first plus $o(1)$. Choose a common threshold in $(0,\epsilon)$
after averaging over translations. In lowering $w'$ to $w$ both
bounds lose exactly $\bar\nu(w'-w)$ per unit rank by Lemma~6.55 of \cite{OA}, as explained after (6.64).
Letting $\beta$ grow and $\epsilon$ decrease to zero proves
\eqref{geo:cost} by lower semicontinuity. This argument both
establishes rationality of the cuts and pays the age term only once.

\subsection{Completion of independent lists}\label{geo:complement}

Use independence of a finite table of packets when the
corresponding simultaneous jet map is onto, allowing a defect
$o(n^r)$ on a block of dimension $r$. For a local assertion
require the same on the geometric special fibre with unramified
labels. Indeed one can use the independent rows on each age level
of the sloping tests above. On a model use the rows of a unit minor,
losing the stated defect. The generic assertion transfers by joins
and ranks of strict levels, the local one by the local comparison
for independent cuts in \cite[Chapter~6, source lines
37200--37207]{OA}. Intersecting with the prescribed age prefix
retains independence since the specialization of an intersection
is contained in the intersection of the specializations. Finally
pass to the limit in slope. A different prime gives an isomorphism
at the specified place for changing the slot width.

Suppose the table stays independent after arbitrarily small
decreases of the limiting polarization, or can first be shortened
to such a table at arbitrarily small cost in rank. Given $\epsilon>0$,
it can be enlarged by finitely many point packets to fill a proportion
$>1-\epsilon$ while preserving independence. This holds simultaneously
at the generic point and at any prescribed finite list of good places
where the hypotheses hold. The added table is independent of all
unused axes. Start just below the limiting polarization
with a rational ample line $L$ so close that its volume deficit
is less than a quarter of the allowed error. Use units $n^r$ in
this paragraph. While the common kernel has limiting dimension
at least $\delta>0$, choose $a\in(0,1)$ rational with
$\chi(L)(1-(1-a)^r)<\delta/2$. At some divisible level $n_0$ a
nonzero section of $n_0(1-a)L$ satisfies all old conditions.
Indeed multiply by a section of $n_0aL$ nonzero at all old points
and all generic fibre points and intersect with the old kernel
by dimension. Division does not decrease the required orders.
Normal layers are locally free on the fibre, so their vanishing
at its generic point suffices. This construction works separately
over the generic and each residue field.

Choose a point $Q$ avoiding the zero sets of these sections $s$,
the old points and the old fibres. Then
$s^{n/n_0}H^0(naL)$ vanishes on the old table and interpolates
a new packet at $Q$ of depth $a b_0$, where $b_0$ is fixed by
Lemma~\ref{geo:jets}. Take a common multiple of all the levels.
Each step adds at least $(a b_0)^r/r!$ in these units, so finitely
many steps suffice. The additional ample difference up to the
actual polarization is absorbed by multiplying by a section nonzero
at the new point. Taking $\delta$ sufficiently small proves the claim.
To choose $Q$ simultaneously, in a very ample embedding take
$r$ hyperplanes with transverse finite intersection in the required
open sets, also avoiding the finite sets of forbidden conjugate
subvarieties at the specified places. This can first be done over
finite extensions of the residue fields, lifted by unramified
extensions and approximation, then arranged generically by avoiding
proper closed conditions. The entire finite intersection is \'etale
at those places. Thus each conjugate of a point in it satisfies the
required local conditions.

For an age prefix of relative mass $\theta$, every packet in
the enlarged table meets it in generic rank $\theta$ times
the packet rank. Each specialized intersection has at least
the corresponding length after multiplication by duration.
Their sum is at most the prefix length by local independence.
Sending $\epsilon$ to zero proves equality for the original
packets. The two-chain calculation of \cite[\S6.16]{OA}
then gives the same compatibility for the sloping cuts. For
separate coordinates complete the table on each factor. The
sum over products of table entries gives the identical squeeze
for their intersections, since the generic proportions multiply
and independence can be checked successively on each axis.

At an unramified place where $P$ and $P'$ agree modulo $p^j$,
the fibre ideals satisfy $\mathcal I_{P'}\subset
\mathcal I_P+(p^j)$. Taking powers gives a factor $p^j$ for
each lost order. Applying the thickness calculation (6.79) of
\cite{OA} to the saturated rows gives the inclusion from
$u+y<t$ at $P$ to $u+y<t+\eta$ at $P'$ for duration
$\nu_-\eta j\log p$, for thresholds strictly in range. This uses
the actual order $y$ even in dimension greater than one.
In the band translation the equations and points are conjugated
together, so matched rows agree. In fact if $\gamma=a\gamma'$
and $P=aP'$ for the chosen Frobenius $a$, the vertical labels
$\gamma^{-1}P$ and $(\gamma')^{-1}P'$ coincide. The local
comparison of the strict levels therefore applies before cutting
back to the required age prefix. The exact intersections just
proved permit this last cut. For two separate coordinate axes
the packet intersection is contained in the packet on their sum
at the sum of depths, if all three depths are allowed. This follows
from containment of the sum-fibre ideal in the ideal of the joint
fibre, since total order on both variables dominates the rectangular
jet requirements. It also holds with a minus sign and at the
specified good reductions.

\subsection{Neutral packets at a second multiplication scale}
\label{geo:micro}

Keep $j$ fixed in $M_j(B)$, write $z$ for the actual variable
after the first multiplication, and now take $z'=[l]z$,
$n'=n/l^2$. A packet $E_v(P,b)$ means all preimages of
$v^t z'=P$ with normal order $<n'b$ and a fixed vertical label
on all colours. Use the independent larger multiplication $lL$
for walls and let $L$ grow first. The isogeny comparison above
identifies this packet with $l^{2gs}$ copies in the smaller
coordinates. At fixed $j$ the row map, right inverse and
complement of Lemma~\ref{geo:jets} now have width budget
$O_{P,j,B}(l^{-2})+o_n(1)$ on the original scale. This gives a
neutral direct summand on the whole first tape. The wall error is
$O_j(n/(lL)^2)$, negligible relative to $n'$.

To transfer the summand, on the $l^2$ bands used for wall detection
take the score $(b(1-u/l)-l^2y)_+$ on each preimage, with $y$
measured in $z$ in units of $n$. For $u<2w$ and a fixed sufficiently
small positive threshold this includes every row of depth
$b-\eta$ measured in $z'$ once $l$ is large, and includes only
rows of depth at most $b$. The prefixes through $2w$ fill the
tape. By continuity in \eqref{geo:packet} the strict positive
support therefore gives the entire neutral cut. This argument
transfers the image by specified tests without requiring transfer
of an arbitrary matrix idempotent.

Complete an independent list of these cuts as in
Section~\ref{geo:complement}, here using only characteristic zero.
For a single column, one can complete on that column in its
separated isogeny coordinates. In the second system the images
and the added finite joins are neutral. Their ranks add, and
on the dual tape at width $w$ their intersections with every
available scalar box of area $m\le w$ have ranks in ratio $m/w$
to their tape ranks by the transferred pair laws. Send the
unfilled proportion to zero in an unscaled strong extension
as in \cite[Theorem~5.62]{OA}. This gives a neutral direct sum.
Every box is preserved by its projections since the intersection
ranks fill the box. The prime projections preserve each term
by the common coefficient construction. Thus the projections
extend uniquely to the full restriction families by
\cite[Lemma~6.55 and Theorem~6.58]{OA}. They intertwine with the
walls on unused blocks. For separate blocks use the product
intersection ranks of the two completed lists to obtain commuting
projections. For a finite increasing chain of images choose
projections downwards, composing each on the right with the
already chosen projection on the next larger image. This gives
commuting projections with the prescribed images.

The order of choices is relevant. For each finite list first
fix the translations, widths and depth margins, then the
multiplication scales, all detecting grids, the charts, the
search parameter $N$ and the field $K_0(N)$. The divisible level
$n$ tends to infinity first. Subsequent limits reverse the order
of the choices, with a single composite filter for relaxed costs.
Only after taking the specified quotients and the finite translation
averages does one exhaust the lists. At that point the ranks of
the fixed states are bounded independently of the choice of top
width.

\subsection{Local intersections after a change of width}\label{geo:joint}

We give the comparison on the quotient by the \emph{whole} list
of decrements. One has to check independence in the model of
the remaining line. For example, over $\Z_p$ the rows $e_1$ and
$e_1+pe_2+e_3$ are independent modulo $p$, but their images
modulo $e_3$ become equal after reduction.

For a finite-height cut $U$ write $U_v[D]$ for its saturated
reduction through duration $D$ at a fixed sector $v$. This notation
also applies to a limit in rank distance, since reduction is
$D$-Lipschitz. For a bounded nonnegative flag $f$ write $R_v(f)$
for its specialization, the join of the reductions of its positive
levels through the corresponding durations. Its length is $\tau f$.
The charge $J_v(V,R_v(f))$ is the length of the intersection
of $R_v(f)$ with the reduction of $V$ on any sufficiently long
interval, as in \cite[(6.46)]{OA}. Call a flag \emph{specified}
if it is generated by our tests, constants, simultaneous
shifts, positive dilations and finite joins. For example,
$\bigvee_i [f_i>a_i]=[\bigvee_i(f_i-a_i)>0]$.

\begin{lemma}[Local comparison]\label{geo:compare}
Work on the two sides of the restriction of
Section~\ref{geo:movement}, in the quotients by corresponding
finite-height specified strict levels $B$. Let $U=[f>0]$ for
a bounded nonnegative specified flag on the quotient. Let $V$
be an earlier join of specified strict levels of finite height.
If $K\subseteq U\cap V$ is a corresponding finite-height
specified cut and the model gives
\begin{equation}\label{geo:model}
       U_v[D]\cap V_v[D]=K_v[D]\qquad(D>0),
\end{equation}
the same holds after restriction. Here $K,V$ may also be
limits in rank of corresponding finite-height specified strict
levels. The assertion extends to $f$ obtained as a limit of
uniformly bounded specified flags in integrated rank distance,
with its strict support obtained by exhaustion.
\end{lemma}

\begin{proof}
Write $B=[g>0]$, with $g$ nonnegative. A hat denotes a lift
to the initial tape. Start with specified finite-height levels
and take $\widehat V$ to be the inverse image of $V$.
Choose a nonnegative representative $\widehat f$ of $f$,
using the positive part if necessary. On either side one has
\begin{align}
 J_v^{/B}(V,R_v^{/B}(f))
  =\lim_{T\to\infty}\big(&J_v(\widehat V,R_v(\widehat f\vee Tg))
       \nonumber\\[-2pt]
                  &-J_v(B,R_v(\widehat f\vee Tg))\big).
 \label{geo:quotcharge}
\end{align}
Indeed, for any specialization $R$ its image in the quotient is
represented by $B_v\vee R$. Since $B_v\subseteq\widehat V_v$,
the valuation identity gives
\[
 |\widehat V_v\cap(B_v\vee R)|-|B_v|
       =|\widehat V_v\cap R|-|B_v\cap R|.
\]
Above $\|\widehat f\|_\infty$ all generators in
\eqref{geo:quotcharge} project to zero. At each fixed positive
level $t$ below that bound the cuts
$\widehat f_t\vee g_{t/T}$ increase to $\widehat f_t\vee B$.
Reduce the \emph{joined} cut and project it. Monotone convergence
on this bounded interval gives \eqref{geo:quotcharge}, as in
\cite[Lemma~6.85(2)]{OA}. Both terms on the right agree for every
fixed $T$ by \cite[Proposition~6.87]{OA} and the minimizer
argument following \eqref{geo:reverse}. The quotient charges
therefore agree as well.

For $n>0$ put
\[
 \Delta_n=J_v^{/B}(V,R_v^{/B}(nf))-J_v^{/B}(K,R_v^{/B}(nf)).
\]
We suppress the quotient superscript henceforth. In the model,
$R_v(nf)$ lies in the reduction of $U$ on a sufficiently long
interval. Thus \eqref{geo:model} implies $\Delta_n=0$. The two
charges can be positive. It is their difference that vanishes.

For the limiting assertion, at fixed $n$ and $\|f\|_\infty\le H$
a rank error $\delta$ in a comparison cut changes either charge
by at most $nH\delta$. For flags use the rank distance
$\partial(X,Y)=|X\vee Y|-|X\cap Y|$. Monotonicity of
specialization and its trace formula give
\[
 \partial_v(R_v(nf),R_v(nf'))
 \le n\{\tau(f\vee f')-\tau(f\wedge f')\}
 =n\int_0^H\partial(f_t,f'_t)\,dt .
\]
The meet in this estimate is taken separately on the two sides.
Only the approximating specified flags are compared.
For approximants $V_j,K_j$ replace $V_j$ by $V_j\vee K_j$.
This preserves convergence since joining is contractive
in each variable and $K\subseteq V$. Passing
to the detecting limit at fixed $n$ gives $\Delta_n=0$ on
the second side. No bound uniform in the number of detecting
points is required for their heights.

Now fix $D$. On either side we have
\begin{equation}\label{geo:defect}
 0\le |U_v[D]\cap V_v[D]|-D|K|
       \le \Delta_n+D\,|[0<f\le D/n]|.
\end{equation}
To see this on an interval containing both $D$ and the
specialization, let $P$ be the prefix of duration $D$.
Write $V_*,K_*$ for the reductions on the long interval and
$R=R_v(nf)$. The inner cut $I=[f>D/n]_v[D]$ lies in $P\cap R$.
Replacing $U_v[D]$ by $I$ loses at most the last term of
\eqref{geo:defect}. The join of $I\cap V_*$ and $K_*\cap R$
lies in $V_*\cap R$, and their intersection lies in $K_*\cap P$.
The valuation identity gives
$|I\cap V_*|-|K_*\cap P|\le\Delta_n$.
As $n$ increases the inner levels exhaust the strict support.
This proves the lemma.
\end{proof}

For ordinary independence take $K=0$ and put the entire
preceding join in the position of $V$. Induction on the list
now gives local independence. At each step the join
of the reductions is contained in the reduction of the join
and their lengths agree. For a local inclusion the test is
$J_v(V,R_v(f))=\tau f$ as in \cite[lines 37200--37203]{OA}.
Both tests have nonnegative defects. At a fixed place one may
group all places over it with their original positive weights.
Vanishing of an averaged defect gives vanishing of the
corresponding local object. For a fixed finite field of colours
keep its individual sectors. No lower bound for the weights of
individual sheets in a growing extension is used.

\subsection{Simultaneous realization of the restrictions}\label{geo:assembly}

A state specifies the arity in each type, the rational matrix
widths and the scalar width. A finite request lists states,
arrows and compositions, colours, places, tests, intervals and
an accuracy. Include the empty boxes, age meshes, levels and
partial joins needed in each comparison.

\begin{proposition}\label{geo:finite}
For finitely many marked types the top models of
Section~\ref{geo:main} give full restriction families on one
arithmetic system with a common scalar tape, local intervals
and evaluations. The multiplier on a state is $\prod\det B$
over its blocks. The prime and wall quotients carry the
specified strict levels to the corresponding tests at the
remaining widths whenever the box is usable at both widths
and the depths lie in the indicated range. At smaller scalar
widths we use transport on slots as in the proof below. The ranks, pair laws, inclusions, auxiliary
projections and cost bounds of Sections~\ref{geo:transfer}--%
\ref{geo:micro} hold on these families. Local inclusions and
independence, also modulo a common part, hold for the tables
satisfying the indicated model tests at those widths.
\end{proposition}

\begin{proof}
We first identify the quotients in the model. Multiplying sections
of the remaining line by the product of the removed equations
is an injection. In the coordinates of Section~\ref{geo:bases}
the logarithmic size in width units tends to zero as in
Section~\ref{geo:transfer}. Its dual gives a saturated projection.
Here we use the argument of \cite[lines 38282--38294]{OA}.
An aggregate slot filling the target is available at the source
as well. The coefficient map on that slot is onto in the dual
direction. Any missing width $o(1)$ can be supplied by increasing
the source width by this amount. The kernel introduced by
the identity projection back has rank $o(1)$ and local length
$o(1)$ on each fixed duration. For a composition add the finitely
many such increases from the target backwards.

The exact projection identifies the interval above its kernel
with the target, generically and locally. Joining representatives
with the kernel can only decrease cost by neutrality and
submodularity. Conversely, representatives on the target lift
to the interval with the same cost. The relaxed costs thus agree
in the limit, and saturation on the quotient means saturation
for the \emph{remaining} line. For each finite detecting grid
the order estimate of Section~\ref{geo:packets} gives a rank
error tending to zero for each projected level. The distance
between two finite joins is bounded by the sum of the individual
distances. Its contribution on duration $D$ is at most $D$
times this sum. This proves the identification for a whole
list. In particular a test of a unit minor is made in the actual
residual coefficient space. We give this calculation for the
divisor lists in Section~\ref{co:replacement}.

Fix now all the finitely many translates used below. Include
their decrement kernels and the entire detecting lists on the
same top diagram. The cut $C=\mathcal P_0(0)$ in the search is
fixed by the initial labels and centres. The later moves in a
comparison and the observation trees for different first flags
prove estimates for this same cut. In particular the first
minimizers used for different sectors are all admissible in
(6.102) of \cite{OA}, as shown after \eqref{geo:reverse}.
The specified tests have agreeing laws. The resulting
correspondence on strict levels preserves ranks, order, finite
joins and heights, and therefore pair laws. For a particular
decrement kernel $B$ use \eqref{geo:quotcharge}. This argument
takes place in the common pair of limiting lattices and applies
to each of the kernels without changing $C$.

For a finite precision version of the local comparison, choose
the dilations in \eqref{geo:defect} at the prescribed durations,
then approximate each limiting support and flag finely enough
at those dilations. For each finite approximant choose the
multipliers $T$ in \eqref{geo:quotcharge}. All the resulting
strict tests can be included together. Their number is finite
at each fixed outer index. For example, if only an earlier
divisor join is changed by a rank error $\eta$ and the model
list is independent, the error in the overlap is at most
\[
       D\,|[0<f\le D/n]|+(D+n\|f\|_\infty)\eta .
\]
Thus the required precision imposes no interchange of a grid
limit with an unbounded dilation. For costs, apply
\eqref{geo:cost} only to the stated packets. In its level
integral one averages over all translates first, then chooses
one threshold for the translates of that packet. Distinct
packets may choose different thresholds. The cost of an
arbitrary growing join of detectors does not enter the bound.

We detail the averaging in \cite[lines 37362--37438]{OA}.
Use the direct sum of the groups of labelled decrements in the
different blocks, and one scalar group. Choose a signed list
$S(X)$ of total width $X$ for each state, possible since the
coordinate and pair squares span each symmetric matrix space.
For an arrow $a:X\to X'$ labelled by a decrement $e_a$, put
$\delta_a=e_a+S(X')-S(X)$. The group generated by these finitely
many zero-width elements is free abelian of finite rank. In a
large integral cube $B$ in this group each $\delta_a$ misses
at most an $\epsilon$ fraction of the cube under translation.
Take an index $\xi_0$ dominating all $S(X)-b$, $b\in B$, with
large scalar matrix widths. To get such widths use columns
$e_i\pm e_j$ to cancel off-diagonal entries and then complete
the diagonals. Increase the scalar width using one prime.

Use the sum at indices $\xi_0-S(X)+b$ tensored with a common
neutral coefficient of length $1/\#B$. The arrow from $b$ goes
to $b+\delta_a$ by the prescribed projection and is zero across
a missing boundary. This uses the same $\xi_0$ and the same
scalar choice in every block. Discrepancies add under composition.
For a path of length $r$, the missing part has rank at most
$r\epsilon |T_X|$ and local length at most $Dr\epsilon |T_X|$
on duration $D$. On matched summands the errors are averaged,
so they incur no factor $\#B$. Keep the full prescribed cuts
on boundary summands when computing costs. The resulting rank
change is bounded by the same missing fraction. Integrated
estimates use one threshold on the average as in the proof of
\eqref{geo:cost}, with no choice of a different threshold for
each arrow.

Order the requests by enlargement and decreasing error, and use
an ultrafilter containing each final segment with $\epsilon\to0$.
This is a countably incomplete filter on an index set of
cardinality at most the continuum. Use the bounded ranks of the
fixed states, the residual cost bounds and
\cite[Theorem~5.62 and Lemma~6.101]{OA}. The limiting arrows
compose, the finite lattice identities persist by continuity,
and the finite-cost cuts survive with their stated upper bounds.
At each fixed sector the same argument applies on every listed
duration. The limiting prime and wall kernels are neutral, so
the maps are saturated quotients. For the scalar construction
one uses the empty boxes and the digit comparisons on these
tapes. The chain condition and extension to all widths are
exactly the scalar steps of \cite[lines 37409--37452]{OA}.
At a specified prime transport the slot comparisons from large
width by a radix at a different prime. In passing to an interval
of ages subtract the two prefix identities, using the completing
lists of Section~\ref{geo:complement}. This proves the proposition.
\end{proof}

The excluded primes are those of the fixed models, markings
and the initial finite field of colours, together with the
fixed exclusions in \cite{OA}. Temporary labels must be
unramified only at the places used for their local comparisons.
The construction of Section~\ref{geo:complement} supplies the
extra points there. The normal closure used in the search may
ramify on other branches. Thus one cofinite set works as the
request grows.

\section{A common filtration for the elliptic actions}\label{fl:main}

We work with the restriction families of Section~\ref{geo:main}.
Each type consists of a polarized variety $X$, a field of real
multiplication and a distinguished embedding $\sigma$. Several types
may use the same $X$. Write $g=\dim X$ and $\kappa=\chi(\Theta)$
within one type. For a list $\mathbf A=(A_i)$ of rational symmetric
matrices, write
\[
  [v]=vv^t,\qquad
  \Delta(A)=
  \begin{cases}\det A&A>0,\\0&\text{otherwise},\end{cases}
  \qquad \rho(\mathbf A)=\prod_i\Delta(A_i).
\]
The empty determinant is one. An ordinary wall in a block has a
primitive integral column $v$, an integer label and a positive
rational thickness $s$. It increases the width in that block by
$s[v]$. The two labels of a pencil are distinct, with the column
held fixed. We use the wall laws of \cite[\S6.2]{OA}, including
the cover whenever the starting width is positive definite.

\begin{proposition}\label{fl:action}
For the restriction families of Proposition~\ref{geo:finite},
a single strong extension gives families
of multiplier $\rho(\mathbf A)$ on countably many axes of each
type, with unused axes at identity width. For a fixed elliptic
curve $M/\overline{\Q}$ the section ring on the division tower of
$M$ acts on the vertical axes of each type. The actions commute
with each other and the walls. A section of grade $H$ acts from
$A$ to $A+H$ in its block. Two sections without a common zero
of the same positive rank one grade $H$ cover the object at
$A+2H$ from two copies at $A+H$ if $A>0$.

In the dual direction the maps preserve the prescribed point
packets and packets of total order on fixed blocks, at widths
where the depth has strict room at both ends. This holds on
the generic slots and on the specified local intervals. The
rank and cost bounds for these packets and the upper bounds
for finite sums of their images with fixed horizontal factors
persist.
\end{proposition}

The auxiliary sections are on $M$, for example $y^2=x^3-x$.
The points and orders of vanishing are on $X$. We prove the
proposition in several steps. The issue in applying
\cite[Theorem~7.2]{OA} is its triangle hypothesis. We replace the
use of this hypothesis in the proof of Lemma~7.50 there by a
test on a whole fibre of a finite map. A second issue is that
passing to one quotient of a filtration can change the ranks of
the matrices defining this test.

\subsection{Calibrating the small packets}

Write $E_v(P,b)$ for the dual summand of Section~\ref{geo:micro}
defined by total normal order $<n'b$ on $v^tz'=P$.
Here $z'=[l]z$, $n'=n/l^2$ and all inverse images are used.
The ordinary walls use the larger multiple $lL$. In calculations
with fixed geometric data the divisible limit in $n$ precedes
$L\to\infty$, which precedes $l\to\infty$. We call these the
auxiliary packets. In particular their projections are arrows
of the restriction category. A dual arrow in what follows means
an arrow in the opposite category. No tensor dual in the category
of formula intervals below is required.

Take $A=2I$ on one or two axes, $v=e_1$ or $e_1\pm e_2$, and
$h=v^tv$. We need the relative length
\begin{equation}\label{fl:cal}
 \frac{|E_v(P,b)|}{|W(2I)|}=\frac{h^g b^g}{2g!\kappa}
\end{equation}
for small rational $b$. We give direct sum identities forcing this
formula even after conditioning on separate axes. In the coordinate
$v^tz'$ the limiting polarization has coefficients $2/h$ at
$\sigma$ and $1/h$ elsewhere. This follows by completing the square
in the other coordinates. A finite isogeny clearing denominators
contributes its degree equally to the numerator and denominator.

First, two points $P,P'$ of the same depth have a common complement
in a rank limit. Work with a strictly smaller rational polarization
whose volume is arbitrarily close to the indicated one. Complete
the conditions at $P$ to an independent list missing an arbitrarily
small fraction by Section~\ref{geo:complement}. The same additional
points can be chosen for $P'$ at a fixed large divisible level.
Indeed surjectivity of the evaluation map is open in the tuple
of additional points. Translation gives nonemptiness for the
second choice as well, since the twist in $\operatorname{Pic}^0$
can be absorbed by a further positive margin fixed before taking
the level large. Multiplication by a section of that margin
nonzero at the finite list preserves surjectivity. The two open
sets meet. To pass from level $n_0$ with orders $a_j$ to level
$Nn_0$ use orders $N(a_j-1)$. Any leading monomial of smaller
degree at one point is a product of $N$ monomials of degrees at
most $a_j-1$. Lift each factor with all the other prescribed jets
zero and eliminate in increasing order. The losses in depth tend
to zero with $1/n_0$, for the fixed list. Thus in the limit the
two projections along the common complement give inverse maps
between the two summands.

Second, for an integer $H\ge1$ we have
\begin{equation}\label{fl:split}
 E_v(P,b)\simeq E_v(P_0,b/H)^{\oplus H^g}.
\end{equation}
Keep the same outside complement. In \'etale coordinates $x_i$
at $P$ replace the jet of order $a$ at level $n_0$ by the scheme
with ideal
\[
 (x_1^H-t^H,\ldots,x_g^H-t^H)^j,\qquad Hj+gH<a .
\]
It is finite flat near the chosen point over the formal parameter
$t$, with basis $x^\alpha\prod_i(x_i^H-t^H)^{\beta_i}$,
$0\le\alpha_i<H$, $\sum\beta_i<j$. Indeed the polynomial ring is
free in the indicated residues over the polynomial ring in the
$H$th powers, and completion at the special fibre preserves
the resulting finite free quotient. At $t=0$ all surviving
monomials have degree $<a$. Surjectivity with the outside
conditions therefore persists at the general fibre by Nakayama's
lemma. This gives a nonempty open set of tuples of $H^g$ distinct
points, hence a choice over $\overline{\Q}$. Use the preceding
product argument, taking $j/n_0$ tending to $b/H$. Replacing the
new points individually by $P_0$ proves \eqref{fl:split}.

Finally choose $q$ large with $q/h$ and $H=qb$ integral. Decrease
the span along $v$ to $1/h$ by a dual wall. Its target has half
the original length and the first polarization there tends to
$\Theta/h$ at every embedding. A finite projection by
$(q/h)\Theta$ has an \'etale fibre of $g!\kappa(q/h)^g$ points.
Their packets of depth $1/q$ map in direct sum isomorphically
onto this target. To see this first decrease the depth by a
factor $1-\eta$. Monomials in the local parameters at the image
of the fibre prescribe leading terms. Fixed auxiliary sections
separate the branches, using the positive margin for their
degrees, so successive elimination is surjective. The loss
vanishes as $\eta\downarrow0$. The wall adds $O(n'/L^2)$ to the
order at any of these fibres with the other parameters fixed,
and the two packet lengths agree since the tangential width
has not changed. This proves the direct sum assertion. Comparing
the summands by change of point and then using \eqref{fl:split}
gives \eqref{fl:cal}.

These constructions have a categorical consequence. Include the
projections, the maps of the direct sums and their inverses as
matrices between the ambient objects. For instance, the two
composites of an identification of summands are the respective
idempotents. Use the same choices on adjoining any separated
block. The interpolation and complement calculations are on the
original block, and the extra block multiplies all relevant
lengths by the same factor. A fixed finite collection of these
identities is realized in one rank limit by taking all its
errors to zero together. Thus \eqref{fl:cal} follows from
identities of arrows and the ratio of two ordinary widths alone.

\subsection{Two layers of equal length}

Fix a sufficiently large even integer $m$. Choose a finite map
$X\to\mathbb P^g$ by $g+1$ sections of $(m/2)\Theta$ without
common zeros, and let $\Xi$ be a reduced \'etale fibre. A general
projection of a very ample embedding gives such a map, and
\[
              |\Xi|=g!\kappa(m/2)^g .
\]
We use disjoint pairs of coordinates, with columns $p=e_i+e_j$.
For a set $J$ of pairs put $P_J=\frac12\sum_{p\in J}[p]$.
Let $W_J(A)$ denote the subobject of sections vanishing to normal
order at least $n'/m$ on each $p^tz'\in\Xi$, $p\in J$, with
$W_\varnothing=W$. Equivalently this is the annihilator of the
sum of the corresponding auxiliary packets. For small spans
one can first impose the conditions at a larger width and take
the inverse image under ordinary walls. In fact a fixed wall
multiplier contributes at most $O(n'/L^2)$ to the normal order
at the generic point of each such fibre. Normal orders add since
the associated graded ring there is a polynomial ring over a
field. Each normal layer at order $O(n')$ has dimension
$O((n')^{gs-1})$ on $s$ axes, by counting normal monomials and
bounding the sections on the fibre by a fixed larger ample line
at scale $n'$. Thus the construction at larger width gives the
same limiting rank and the exact inverse image under every
ordinary wall. Here one uses the finite joins of prescribed
supports in Section~\ref{geo:micro}, including their joins with
the kernel of a dual wall projection.

\begin{lemma}\label{fl:neg}
The length of $W_J(A)$ is $\Delta(A-P_J)$. For $p$ disjoint from
$J$, put $B=A-P_J>0$ and $a=(p^tB^{-1}p)^{-1}$. If $a\ge1/2$,
with $A'=A-(a-1/2)[p]$, then for any label $\ell$
\begin{equation}\label{fl:critical}
 W_J(A)=W_{J\cup\{p\}}(A)\ \oplus\
                  D_{p,\ell}(a-1/2) W_J(A').
\end{equation}
If $a<1/2$ the first summand vanishes.
\end{lemma}

\begin{proof}
Suppose $A-P_J>0$. Reduce the order to
$q=n'(1-\eta)/m$, taking divisible levels. The ideal of the
$q$th thickening of a point of $\mathbb P^g$ has a resolution
with terms sums of $\mathcal O(-q-i)$ in degree $i$, $0\le i<g$.
Indeed, adding the degree $q$ monomials in the $g$ point
coordinates in decreasing lexicographic order, the colon ideal
at a monomial whose last variable is $x_j$ is
$(x_1,\ldots,x_{j-1})$. Resolve successive quotients by Koszul
complexes. Pullback is exact near the fibre by \'etaleness and
elsewhere by local splitting. Change the coordinates of each
pair to their sum and the first coordinate. The different
ideals now use separate variables, so their product is their
intersection and the resolutions tensor. After twisting by
the given line, the terms subtract
$\sum_{p\in J}((1-\eta)/2+O_m(1/n'))[p]$ from the actual polarization.
At $\sigma$ there is a strict margin by assumption. At every
other embedding the starting matrix tends to $I$ and the
orthogonal columns have squared norm two, leaving margin $\eta$.
All terms are ample for sufficiently accurate real multiplication
approximations and then sufficiently large $n'$. Vanishing of
higher cohomology on the abelian variety allows the use of the
Euler characteristic.

For $S\subset J$ let $V_S$ have columns in $S$. Restricting a
positive matrix $B_\tau$ to the common fibre gives the determinant
$\det B_\tau\det(V_S^t B_\tau^{-1}V_S)$, by the integral change
of coordinates and the complementary minor formula. Each
normal filtration contributes $|\Xi|\binom{q+g-1}{g}$ since the
normal bundle is trivial. After division by
$\kappa^s(n')^{gs}$ the factor per pair from the normal terms is
$(1-\eta)^g/2^g$. The other $g-1$ embeddings contribute
$2^{g-1}$ per pair. Inclusion and exclusion therefore give
\[
 \det A\sum_{S\subset J}\left(-\frac{(1-\eta)^g}{2}\right)^{|S|}
        \det(V_S^t A^{-1}V_S)
       =\det\big(A-(1-\eta)^gP_J\big).
\]
Restoring the omitted normal orders costs $O_A(\eta)$ by the
layer bound. For $A>0$ with $A-P_J$ outside the positive cone
increase $A$ by $tI$ just beyond the first positive threshold
for $A+tI-P_J$. Monicity of ordinary walls bounds the original
length by a determinant tending to zero. For $A$ itself outside
the cone the ambient object vanishes. Finally at $A'$ the new
vanishing condition gives zero, so the inverse image property
gives disjointness in \eqref{fl:critical}. The two lengths add
by affinity of the determinant along $[p]$.
\end{proof}

The inverse image property also gives ordinary pencil exactness
on each $W_J$ at positive starting width $A-P_J$. A relation lifts
from $W$ and the lift lies in $W_J$ by that property. The two
end lengths add to the middle length. Include \eqref{fl:critical}
and its inverse in the diagram, inductively in $|J|$.
Each $W_J$ is now a direct summand by maps natural in any
separate block, including when it is zero.

\subsection{A test using separate arrows on the two ends}

At $2I_2$ write $w=x+y$, $z=x-y$ for the two auxiliary
coordinates. Let $P$ project onto the annihilator of the
negative layer $W_{\{p\}}(2I_2)$, with $p=(1,1)^t$. Thus its
image is the sum of the packets at $w\in\Xi$ of depth $b=1/m$.
Its relative length is $1/2$. For each accuracy we construct
a finite list of operators $G_s$ which are sums of products of
one-axis arrows and satisfy
\begin{equation}\label{fl:local}
 \sum_s\operatorname{im}G_s\subseteq\operatorname{im}P,\qquad
 \frac{|\operatorname{im}P|-\big|\sum_s\operatorname{im}G_s\big|}
 {|W(2I_2)|}<\epsilon .
\end{equation}
We need this inequality after conditioning, so we give witnesses
for the lower bound.

Choose positive rational $\delta,\eta$ with $b_1=b-\delta-2\eta>0$.
On $w$ use the same fibre $\Xi$ at depth $b_1$, with projections
$E_i$ and sum $E$. On $z$ take projections $F_j$ at depth
$\delta=1/q$ with sum $F$ of relative length $>1-\epsilon_0$,
where $\epsilon_0>0$ is arbitrary. Indeed the map
$(x,y)\mapsto(w,z)$ is an isogeny of degree $2^{2g}$, with
separated polarizations tending on either axis to coefficients
$1,1/2,\ldots,1/2$ in embedding order starting at $\sigma$.
Choose a rational polarization $C_0$ strictly below this limit
with relative volume $>1-\epsilon_0$. Use a fibre of a finite
projection by $qC_0$ as above, with $q$ sufficiently divisible.
The number of points is $g!q^g\chi(C_0)$, so the asserted fraction
follows from \eqref{fl:cal}. The two decompositions commute.
In fact complete each list along its own column and compute the
intersections by the separated polarizations on the isogeny
target, using all branches. The pairwise product lengths exhaust
the space. The projections therefore commute on a common direct
sum. Only this last identity and the individual calibrations
are needed later, since they imply
\begin{equation}\label{fl:ef}
 \frac{|\operatorname{im}(EF)|}{|W(2I_2)|}
      \ge \tfrac12(1-m(\delta+2\eta))^g-\epsilon_0.
\end{equation}

Here are the witnesses relating these projections to separate
arrows on $x,y$. For $U=\operatorname{im}E_i$ and
$V=\operatorname{im}F_j$ let $Z$ be the sum of the total order
packets of depth $b_1+\delta$ on the $2^{2g}$ branches of
$(w_i,z_j)$. We have
\[
          |Z\cap U|+|Z\cap V|-|Z|=|U\cap V|.
\]
Indeed in the separated coordinates the three conditions are
$r<b_1$, $s<\delta$ and $r+s<b_1+\delta$ on normal orders
$r,s$ in units of $n'$. The third contains the intersection
of the first two and lies in their union. Only pairwise ranks
and finite joins enter the displayed identity, so the prescribed
supports transfer it. The modular law inside $Z$ now gives
$U\cap V\subseteq Z$. Choose $m$ sufficiently large at the
outset so the branches give a direct sum with a complement.
A uniform small depth suffices since these fibres are translates
of one fixed finite set, and taking powers of very ample
sections separating the points costs a bounded multiple of
the depth.

At each branch take nested projections for the two single
points in the original $x,y$ coordinates on a rational grid of
mesh $\le\eta$ containing $0,b$. Such projections can be
chosen by composing each smaller projection on the right with
the next larger one, working down the chain. Take the sum
$G_{ijr}$ of products of their successive differences for
which the two upper endpoints add to at most $b$. Here $r$
indexes the branch. Its image is the sum of the corresponding
prefix rectangles, independent of the choice of splittings.
This grid contains total order $b-2\eta$ and is contained in
total order $b$. Both assertions are comparisons of lower
sets in the two orders. For the transfer, realize a half-plane
by a score $(c-a_1 r_1-a_2 r_2)_+$, $a_i\ge0$, in the
auxiliary supports of Section~\ref{geo:micro}. The error from
truncating to a bounded age prefix tends to zero as $l$ grows.
Finite maxima and sums of these scores on the two chains give
the grid comparison by \cite[Lemma~6.96, (6.60)]{OA}. The
outer total order packet is contained in $\operatorname{im}P$
by vanishing along $w=w_i$. Splitting $E_iF_j$ into its
branch maps $g_{ijr}$ therefore gives identities
\[
  \sum_r g_{ijr}=E_iF_j,\qquad G_{ijr}g_{ijr}=g_{ijr},
                    \qquad P G_{ijr}=G_{ijr}.
\]
Include these identities with the two-axis arrows in the
diagram. The list in \eqref{fl:local} consists only of the
$G_{ijr}$. Its lower bound follows from \eqref{fl:ef} on
choosing $\epsilon_0,\delta,\eta$ small. After reversing the
arrows, simultaneous vanishing under this list approximates
the negative layer. Its size depends on the accuracy and
the fixed type alone.

\subsection{Conditioning and the stable quotients}

At each vector of arities $\mathbf s\in\N^r$ take the generators
$W(\mathbf A)\otimes U$ with neutral coefficient $U$, the
ordinary walls, coefficient arrows and reindexings within
types. Include the extra arrows just constructed on each
ordered block and their extensions by separated blocks. For
two separated blocks all these squares commute. Indeed the
decomposition projections commute by the product calculation
on the two sets of ordinary coefficients with one scalar
prefix. A wall on one block preserves each summand on the
other. Inclusions, components and inverses of the indicated
isomorphisms then intertwine as well. If a choice of complement
depends on an ordering, retain its reindexings with that order.

A formula means the projection of the kernel of a finite
matrix of linear combinations of paths. For instance, the
length of the projection of $\ker(D,E)$ to the first variables
is $|\ker(D,E)|-|\ker E|$. Use the category of intervals
between nested formulas with arrows given by graphs, as in
\cite[\S8.3]{OA}. Adjoining a generator of width $\mathbf B$
and coefficient $U'$ multiplies every matrix rank by
$\rho(\mathbf B)|U'|$. For identity widths take the normalized
sum over the product of the permutation groups and let all
arities grow with unused axes at identity width. Padding a
fixed diagram then leaves it unchanged, including the chosen
ordered arrows. For positive widths the repeated-copy
isomorphisms of \cite[Lemma~6.36]{OA} use only walls on the
new axes and intertwine the old diagram. Outside the positive
cone the new generator is zero. Neutral tensoring is exact and
scales ranks. Thus adjoining a generator extends to an exact
functor on intervals.

Take a filtration of a separate generator $S$ of identity
width by formulas. To condition on a positive step $V$,
adjoin each main generator to this filtration, keep that step
and divide lengths by $|V|$. The auxiliary identities survive
because they are natural for the spectator arrows, hence
preserve solutions and their projections. Equations
\eqref{fl:cal} and \eqref{fl:local} consequently hold on
each step. Starting with $W_\varnothing$, the decomposition
\eqref{fl:critical} gives the asserted length on every step
by subtraction. The ordinary pencils on $W_J$ remain exact.
In detail, adjoining the summand is an exact functor as a
direct summand of one. For the three functors of a pencil,
exactness on generators gives left exactness on a matrix
kernel. Their length factors add there, which gives surjectivity.
A projected kernel is a quotient of two such kernels. Taking
quotients twice proves exactness on intervals. This argument
also applies to exact sequences of coefficients.

We check that the positive layers can still be used at varying
centres. Write $Jp=J\cup\{p\}$ and set
$Q_J^p(A)=W_J(A)/W_{Jp}(A)$. Along $p$ every ordinary wall
acts injectively on this quotient. Above span $1/2$ use
\eqref{fl:critical} at both ends with that wall's label.
The two complements come from the same critical width.
Below the threshold use monicity on $W_J$ up to that width.
After increasing the width along $p$ by a fixed label, these
quotients stabilize. Their eventual length is
\[
   \tfrac12\|p\|^2\Delta\big((A-P_J)|_{p^\perp}\big)
      =\Delta\big((A-P_J)|_{p^\perp}\big).
\]
If the tangential restriction fails positivity, both terms
vanish. Otherwise the difference of determinants gives the
formula at all sufficiently high widths. Ordinary pencils on
the stable quotient follow by taking the termwise cokernel of
the inclusion of the two exact pencil sequences high enough
on the ray. For a nonzero projected column the one-ray
argument of \cite[Lemma~7.41]{OA} gives monicity, hence exact
inverse images on $Q_J^p$ as it embeds in the stable value.

For another unused pair $r$, the inclusion $W_{Jr}\to W_J$
induces a map of these stable quotients. To verify injectivity
we use the following rank observation. Any fixed matrix of
these maps and ordinary walls has rank depending only on the
common centre restricted to $p^\perp$. Indeed a positive
wall increment with nonzero projection gives injections on
all vertices. For zero projection one can choose a common
label with arbitrarily small kernels. Kernels for distinct
labels are independent since the product of the other walls
kills the other kernels and is injective on the chosen kernel
by the pencil property. Thus both image and kernel lengths
of the matrix are nondecreasing. Rank increase is bounded by
the increase in source length. Decompose positive rational
increments into positive rational multiples of integral
squares. For centres with the same restriction, a common
upper bound can be taken with tangential increment $\delta I$
and sufficiently large normal block by the Schur complement.
Let $\delta$ decrease to zero to prove the observation.

Now split off the normal to $p$ with eigenvalue one. At this
centre both new negative subobjects vanish and each old object
maps isomorphically to its stable value. Injectivity follows
there and hence at the original centre. In particular
$W_{Jr}\cap W_{Jp}=W_{Jrp}$ inside $W_J$. For iteration we
also need injectivity of the ordinary $r$-wall on the quotient
by the new $r$-negative subobject. Its rank is the rank of the
row formed by the wall and the target inclusion minus the
length of that inclusion's source. This too is unchanged by
splitting off $p$, since increasing along $r$ preserves the
split critical centre. Induction now gives objects for
disjoint sets of negative and positive pairs $J,F$ of lengths
\begin{equation}\label{fl:face}
       \Delta\big((A-P_J)|_{T_F}\big),\qquad
                       T_F=\bigcap_{p\in F}p^\perp ,
\end{equation}
with the ordinary wall and pencil laws. Fix an order for the
positive restrictions. At separated pair widths near $2I$
they are the actual quotient layers. This argument recovers
the intersection after conditioning without any distributivity
assumption on several subobject lattices.

\subsection{The common tensor category and the initial flag}

For any matrix $D$ of the enlarged diagram and any such
filtration one has
\begin{equation}\label{fl:average}
       \sum_{V}\frac{|V|}{|S|}\rank_V D\ \le\ \rank D,
\end{equation}
where only positive steps occur. The image on a graded piece
lies in the grade of the original image. Moreover conditioning
a second time amounts to adjoining the second spectator and
refining the original step, since a formula on an interval lifts
by imposing the upper endpoint and adding the lower one.

We spell out the minimization in the proof of
\cite[Proposition~8.18]{OA} for the enlarged diagram. Take the
closure of the rank data obtained by conditioning on single
positive steps. It is compact by boundedness of the matrix ranks
and realization of their ultralimits by rank ultraproducts.
Further conditioning stays in this closure. Indeed projected
kernel lengths are continuous functions of finitely many ranks,
one can take successive sums to keep filtrations nested, and
normalization is continuous at a step of positive length.
The identities and calibrations above hold throughout the
closure. Well-order the matrices and minimize their ranks
successively, intersecting nested compact sets at limit stages.
At a minimum any conditioning preserves all ranks. Otherwise
take the first matrix changing on any positive step of the
chosen filtration. On every such step the preceding ranks are
unchanged, so its rank can only increase. This contradicts
\eqref{fl:average}.

At this minimum adjoining any formula interval scales ranks by
its length. Indeed one can embed the ambient generators in a
finite sum at identity width by the repeated-copy isomorphisms,
combine the coefficients by direct sum, and use the interval
as a filtration step. The external product therefore extends
exactly in the first variable. An arrow of the second variable
gives a natural transformation, and exactness in the second
variable follows by the same argument with kernels and length
factors as for the ordinary pencil. The coherence identities
extend from generators by applying this construction one
variable at a time. The finite-support direct sum of these
categories over $\mathbf s$ is a tensor rank category graded
by addition of the arity vectors. The neutral coefficients
map into arity zero and supply the separating flags of
\cite[Theorem~7.2]{OA}. Write $Y_i(A_i)$ for the one-type
systems at this minimum. Here the generator at $\mathbf A$
with unit coefficient is the tensor product of the $Y_i(A_i)$.
We use this identification only at the minimum.

Fix a type $i$. We justify using the proof of
\cite[Theorem~7.2]{OA} with first system $Y_i$ and second
system supplied by $M$ in Lemma~7.83 there. In the first
system use centre $2I$ and the two layers of
Lemma~\ref{fl:neg}. Each has relative length $1/2$. At this
centre the arrows in \eqref{fl:local} are sums of tensors of
arrows on the two ends, since adjoining the other end is now
tensoring. The same list works in every position. Thus the
local approximation required in \cite[Proposition~7.17]{OA}
holds. It replaces the application of the triangle condition
in line~41470 of the fixed source. The second system keeps
its original centre $4I$ and its ordinary two layers.

Here are details about varying the centre in that argument.
A record chooses one of the two layers on each matched pair,
with the sign recorded at both ends. For an initial segment of
records take the sum of their prefix subobjects in the
corresponding sectors. In a neighbourhood among split scalar
centres these have the tensor descriptions above. For the
prefix $P_-$ preceding a record let $m$ denote the sum of the
negative inclusions for that record and $q$ the restrictions
to its positive layers. A coefficient cut $U$ induces the term
\[
                         q\big(m^{-1}(U+P_-)\big).
\]
It gives the grade at split scalar centres and remains nested
in $U$ under arbitrary variation. At the two endpoints we take
zero and the full object at every centre, as in
\cite[line 41480]{OA}. All arrows in this presentation
commute with ordinary walls. The generators have precisely
the tangential determinant lengths \eqref{fl:face}, including
their fixed negative offsets. The ordinary faces of
\cite[Lemma~7.41]{OA} can be added on them by taking the same
high stabilizations on a finite diagram. For a split extension
by new axes this agrees with tensoring, by exactness.

For clarity, the variation argument of \cite[Lemma~7.43]{OA}
uses the following properties of these terms. The small-kernel
label comparison above applies to both images and kernels.
The monomials of a pencil along a ray with nonzero projection
compare the fractions occupied by a term at consecutive
integral multiples of a common span. On appending axes with
positive tangential block $D$ and mixed block $C$, decompose
the increment over the Schur complement into positive multiples
of squares whose new projections form a basis. Each nonzero
generator has the same span on each such ray. Thus the
repeated-copy comparison scales the entire matrix rank with
each multiple. Shrinking all multiples by a common factor and
comparing with an arbitrarily small positive increment on
the old block removes their old coordinates, by the Schur
complement inequality. This gives the factor $\det D$ times
the Gram determinant of the new face. Finally in the proof
of (7.40) there, the cokernel for an ordinary wall with
nonzero projection embeds in the corresponding additional
ordinary face on each source summand. For zero projection the
cokernel is as small as the chosen kernel. This supplies the
mixed difference bound and hence the one-sided variation in
that lemma. All these comparisons use ordinary faces on the
generators \eqref{fl:face}. They require no division of the
special fibre $\Xi$ into thinner special fibres. Real centres
can be obtained by the rational linear approximations fixing
$1$ in \cite[Lemma~7.83]{OA}, keeping the half increments fixed.

For $R$ pairs and a permutation $\pi$, put $p_j=e_j+e'_{\pi(j)}$
and write $\varepsilon_j=-1$ for the negative layer and $+1$
for the positive layer. At $2I$ the inverse on the effective
space, extended by zero on the removed directions, is
\[
        I/2-\tfrac14\sum_j\varepsilon_j[p_j].
\]
Indeed the negative pair has width $2I-[p_j]/2$ while the
positive pair retains $p_j^\perp$. Use the border
\[
   C=\sqrt{2}\,R^{-1/4}\diag((\varepsilon_j)_j,I_R),
                  \qquad D=C^tC/2 .
\]
The Schur complement on the probe variables is
\[
 R^{-1/2}\sum_j x_j y_{\pi(j)}
   +\frac{1}{2\sqrt R}\sum_j\varepsilon_j
                        (x_j^2+y_{\pi(j)}^2).
\]
The original border of the second system gives the same
formula with its own signs. A scalar probe shift gives within
each system a scalar centre shift and multiplier independent
of the record. The sum of the graded masses of any level
therefore equals the original mass under that shift. Its
derivative is zero since the ungraded Schur complement
vanishes in both systems. To remove the two diagonal terms,
their combined trace is a sum of two normalized sign sums,
of conditional mean zero and variance two in every sector.
It is determined by the record. Proposition~7.17 of \cite{OA}
approximates the conditional mean score given the record by the
conditional expectation of a sector function with root mean
square error $o(\sqrt n)$ in the separating flag parameter $n$.
The sector function pairs to zero with this trace. Cauchy--Schwarz
bounds the loss by $o(\sqrt n)$.

This verifies both conclusions of \cite[Lemma~7.50]{OA}.
The remaining proof of Theorem~7.2 there uses these initial
terms in Propositions~7.53, 7.57, 7.60 and 7.73 and the
volume calculation through Proposition~7.82. The added axes
and their restrictions use ordinary walls, and the action on
the second system comes from $M$. Consequently the same proof
gives the three ordered blocks with the section action on
the first and the compatible splittings of the trailing blocks.

\begin{lemma}\label{fl:single}
In the tensor category and with the separating flags of
\cite[Theorem~7.2]{OA}, let $Y$ be a rational tensor wall
system. The following data suffice in place of the triangle
condition on $Y$. On each matched pair $p=e_j+e_k$ suppose
there is a monomorphism
\[
                 S_p:Y(A)\longrightarrow Y(A+[p])
\]
at all widths, natural for reindexing and adjoining separated
blocks, commuting with ordinary walls and with the special maps
for disjoint pairs. Require the images of $S_p$ and of any
ordinary wall of thickness $t$ along $p$ to cover the target
at $A+(1+t)[p]$ whenever $A>0$. At $4I_2$ require the image
of $S_p$ to be given by a fixed formula of bounded size on
separate axes in the sense of \cite{OA}, lines 40013--40017.
Then the conclusion of Theorem~7.2 there holds, including the
splittings on the trailing blocks.
\end{lemma}

\begin{proof}
Work directly in the given tensor category. Put
$P_J=\sum_{p\in J}[p]$ and use the product of the $S_p$
to identify $Y(A-P_J)$ with a subobject of $Y(A)$.
For a single $S_p$ and an ordinary wall $D$ on $p$,
the Koszul row is exact in the middle at positive starting
width by commutation, monicity, the assumed cover and
affinity of length on the ray. If the starting width is
outside the positive cone and a middle term is nonzero,
increase the starting width along the ray to just inside
the cone by another ordinary wall. The middle terms inject
and the length of the raised relation space tends to zero
as the raised starting width approaches the threshold.
This proves the middle assertion at all widths. In
particular $D$ is monic on the quotient by $S_p$, which
is precisely the property used to start the stable quotient
construction above.

The same proof of \eqref{fl:face} now gives
$2^{|F|}\Delta((A-P_J)|_{T_F})$. The extra factor per pair
is the thickness times $\|p\|^2$. The split normal used to
compare ranks has eigenvalue two, so its span is one, and
the inclusion and quotient calculations still apply. At
$4I_2$ both layers have length eight. The local formula
is exact by hypothesis. The effective inverse and border
are now $I/4-\frac18\sum_j\varepsilon_j[p_j]$ and
$C=2R^{-1/4}\diag((\varepsilon_j)_j,I_R)$, $D=C^tC/4$.
These are the original data in lines 41482--41493 of
\cite{OA}. The variation and record argument just proved
applies verbatim. Only the negative inclusion and the
positive stable quotient use $S_p$. All subdivisions of
thickness in the subsequent argument take place on ordinary
walls. This proves the assertion with $S_p$ available at
the one stated thickness.
\end{proof}

\subsection{Returning all types through one filtration}

For each type use blocks $D_i,L_i,R_i$ of equal finite size.
The first diagonal transfer of \cite[\S8.3]{OA}, from $D_i$
to $L_i$, gives an action on $S_i\otimes Y_i(A_i)$ in a
rescaled rank limit, where $A_i$ uses $L_i,R_i$ and the
auxiliary object $S_i$ has normalized length one. At a split
width the graph can be represented before adjoining $R_i$.

Flatten each limit and divide by the positive lengths of the
representatives $S_{i,\alpha_i}$. Take the product of the
finitely many ultrafilters and use
\[
   S_{\boldsymbol\alpha}=\bigotimes_i S_{i,\alpha_i},
                     \qquad |S_{\boldsymbol\alpha}|^{-1}
                     \quad\text{as length factor}.
\]
A normalized rank error on one factor is multiplied by the
product of the other normalized lengths, which stay bounded.
Thus all the actions commute on a single diagram and the
split representatives omit the entire block of $R_i$'s.
For a fixed finite request measure the defects by the kernel
and cokernel lengths of the first graph projection, rank
distances in the equations, and the codimensions in the pencil
covers. These defects add on direct sums. Group the components
of the auxiliary tensor product by their \emph{total} arity
vector first. Adjoining the main axes adds a fixed vector and
distinguishes the resulting components. The normalized error
is their length-weighted average, so some nonzero component
meets the prescribed strict tolerance. Represent it by a
formula interval in a spectator generator.

The existence of such a step is open in the rank data,
including a positive lower bound for its relative length in a
neighbourhood. Applying minimization to the conditioning
closure of each starting datum and lifting the successful
formula gives such a step at each datum. Compactness gives a
uniform positive lower bound $\eta$ for the given request.
Refine the unsuccessful steps only, adjoining their extra
spectators to the full diagram. Existing successful formulas
retain their ranks. After $j$ rounds the remaining fraction
is at most $(1-\eta)^j$. Take the sum of all successive
quotients, using zero relations on this remainder. After
normalization by the spectator length the total error tends
to zero as the tolerances decrease and the rounds increase.
All the split representatives lift without the $R_i$'s
because formula substitution commutes with adjoining a block.
This proves the simultaneous version of the construction in
\cite[Proposition~8.18]{OA}.

\subsection{Grading the geometric packets}

We return to the original restriction category, using the
whole filtration just constructed. In the dual convention the
grade of a packet $Y$ on $U_0\subseteq U_1$ is
\[
      ((Y\cap U_1)+U_0)/U_0 .
\]
Summing over all steps preserves length. Under reversal of
the filtration the annihilator of this grade is the grade of
the annihilator, by the modular law.

For a main packet with its independent complement the
projections of the decomposition preserve the filtration.
Here is the extra check for the auxiliary arrows. On a full
tape let $D$ be an auxiliary summand on separate axes, $H$
an age prefix and $B$ a sloping support on the main block.
With $c_D$ the relative length of $D$, the lengths of
intersections of $D$ with $H,B,H+B$ are $c_D$ times their
respective lengths. This follows by forming the joins of
the indicated supports before transfer on the separated
coefficients, with the same scalar age. Hence
\[
 |D\cap H\cap B|\ \ge\
 |D\cap H|+|D\cap B|-|D\cap(H+B)|=c_D|H\cap B|.
\]
Sum over the decomposition to obtain equality for every
summand. Thus these projections preserve the truncated
conditions, and then the packets by taking the slope limit.
The same holds on each prescribed colour. Ordinary spectator
walls preserve the summands, as do reindexings and coefficient
maps. Components and inverses of the decompositions therefore
intertwine the main projectors. Solutions of the spectator
equations and their coordinate projections inherit the
intertwining. For a complement of arbitrarily small defect,
take the rank limit in the complement first for each fixed
finite system of equations. This requires no bound on sizes
of equations in a subsequent limit.

Fix a place where the labels and the complement satisfy the
local independence condition. For a filtration endpoint $U$,
the saturated specialization of each $U\cap Y$ lies in the
intersection of the specializations. Their lengths add to the
length of the specialized $U$, since the projections preserve
$U$ generically. Independence on the interval forces equality
for every summand there. Taking the difference at the two
endpoints gives compatibility of grading with specialization.
For complements tending to full length the same calculation
takes place in the limit with $U,Y$ fixed. In particular it
suffices to choose the complement separately at each required
place. For several disjoint blocks one has
\[
    \operatorname{gr}\Big(\bigcap_j Y_j\Big)
            \ \subseteq\ \bigcap_j\operatorname{gr}Y_j .
\]
Complete each block separately. Over all choices of one
summand per block the right sides are independent and the
left sides already have total length equal to the ambient
length in the limit. This proves equality, also locally.
It retains the inclusion of a rectangle of jets in the
packet of their combined total order.

For a rational cut $Y$ and a filtration endpoint $U$ the
degree inequality
\[
        d(Y)\le d(Y\cap U)+d(Y+U)-d(U)
\]
bounds the sum of the costs $-d$ on the grades by the original
cost. Tensoring with a fixed horizontal coefficient is exact.
The image on a graded piece lies in the grade of the original
image, so a sum of such images has at most the original rank.
For dependent lists only this inequality is used here.
At split widths the section graphs on $L_i$ were represented
before adjoining the $R_i$'s. The same argument with $R_i$
as main block therefore proves preservation of its packet
decompositions by the graphs in the limit.

We record also the local check for contraction by a coordinate
wall. With the geometric data and $l$ fixed, take the last
multiple $L$ prime to the finitely many specified residue
characteristics, absorbing fixed denominators beforehand.
After a fixed scalar normalization, the reduced wall section
has order $e\le C n/L^2$ at each point. Indeed the fixed
nonzero section has bounded multiplicity and the last
pullback by $[L]$ is \'etale. The normalization changes the
logarithmic cost divided by $n$ by $O(L^{-2})$. On the
quotient by the $a$th power of the maximal ideal at a smooth
point the rank of multiplication by this section is
$\binom{(a-e)_++g-1}{g}$ by the polynomial associated graded.
The loss for $a=O(n)$ is $O(e(a+1)^{g-1})$. After division by
$n^g$ it tends to zero in the successive limits. On a fixed
grid of ages take the shallower endpoint on each piece. Unit
minors on the model give this lower bound for every fixed
duration by \cite[(6.68)]{OA}. Refine the grid and use the
local independence test of \cite{OA}, lines 37205--37207,
for the packet and the kernel of the dual wall. Restricting
the sloping support to the given age prefix, changing scalar
width by a radix at another prime and taking the slope limit
preserve this zero intersection. The packet lengths agree,
so contraction on the packet is an isomorphism. To retain
it on each grade lift a completing list from the target to
the same list in the source and add the wall kernel. This
is again a decomposition in the limit, and every summand
intertwines the spectator equations.

\subsection{Moving the sections to the main axes}

We finish the proof of Proposition~\ref{fl:action}. Transfer
from $L_i$ to $R_i$ along the differences of corresponding
coordinates as in \cite[\S8.3]{OA}. We justify the preservation
of the primal annihilator $N(B)$ of a packet. The argument is
needed since the rank of a packet in dimension $g$ involves a
power of the depth. Suppress separate factors and divide out
the slot mass. For a matrix $V$ of $r$ integral rows with
an integral right inverse, supported on the main axes, a
normal jet along $Vz=P$ of small depth $b$ has annihilator
length
\begin{equation}\label{fl:phi}
 \Phi(B)=\det B
 -\frac{\det(VV^t)^{g-1}b^{gr}}{(gr)!\kappa^r}
                    \det B\det(VB^{-1}V^t).
\end{equation}
Indeed one completes the rows to integral coordinates and
counts the normal monomials on the fibre, as in
Lemma~\ref{fl:neg}. We work with a strict positive margin
$B-cbV^tV>0$, and $I-cbV^tV>0$ in the other embeddings,
where $c$ is large enough for jet interpolation. Only a
single row or coordinate rows of a fixed block are needed.

In the coordinates $u=x_L-x_R$ for one difference and $z$
for the remaining axes write
\[
 B(T)=\begin{pmatrix}T&h^t\\h&C\end{pmatrix}.
\]
All the prescribed conditions use $z$ alone. Let $\Phi_0$
be the corresponding length after deleting $x_L$. Then
\[
   \Phi(B(T))=T\Phi_0(C-hh^t/T),\qquad
   \Phi(B(T))-\Phi(B(T-\epsilon))=\epsilon\Phi_0(C)
\]
at sufficiently large $T$. The first identity follows from
block inversion. In the other embeddings the identity matrix
in the original coordinates has first entry one and Schur
complement $I$ after this substitution. For the second identity
the complementary minor in \eqref{fl:phi} is affine along
a square direction.

Restrict by an ordinary wall of thickness $\epsilon$ along
$u$ and stabilize its cokernel by an alternate label. Its
length is $\epsilon\det C$. The image of $N(B(T))$ in this
stable cokernel has length at most $\epsilon\Phi_0(C)$
because the wall injects $N(B(T-\epsilon))$ into the kernel.
The images are nested under stabilization. For the reverse
inequality start at $\epsilon u^2+C-\delta I$ with no cross
terms. Subtracting the wall leaves the zero object, so
restriction is monic there. The annihilator contributes
$\epsilon\Phi_0(C-\delta I)$. For $T$ sufficiently large
the increment to $B(T)$ is positive definite. Decompose it
into rational multiples of squares with nonzero tangential
projections. Indeed if $p$ has zero projection and $q$ has
nonzero projection replace two summands by
\[
 \lambda[p]+\mu[q]
   =\tfrac{\lambda}{2}\big([p+tq]+[p-tq]\big)
                         +(\mu-\lambda t^2)[q]
\]
for small positive rational $t$. All the resulting walls are
monic on the stable cokernel. They preserve the annihilators,
so $\delta\downarrow0$ proves that their limiting image has
length $\epsilon\Phi_0(C)$. This argument iterates on remaining
differences, multiplying lengths by $\epsilon$ at each step.

Set the initial width to $\epsilon I_L\oplus A$ across all
types, and divide by $\epsilon^{\dim L}$, where $\dim L$
counts the axes. At each elimination subtraction of the
difference square with coefficient $\epsilon$ leaves a zero
diagonal entry on the eliminated axis. The restriction is
therefore monic, with normalized deficit
$\rho(\mathbf A+\epsilon\mathbf I)-\rho(\mathbf A)$ after
all eliminations. The deficit for the annihilator tends to
zero as well by the preceding image calculation. For a
section of grade $H$ act on the split object first and
then restrict. This carries the annihilator into the stable
image because the original square commutes before normalization.
The intermediate unrestricted object at the larger width need
not have bounded normalized length.

To replace $H_L$ by $H_R$ expand in a fixed basis of rational
squares. For each column $v$ use
\[
 [v_R]-[v_L]=\tfrac14\big([a+b']-[a-b']\big),\qquad
 a=\epsilon(v_R+v_L),\qquad b'=\epsilon^{-1}(v_R-v_L).
\]
The two squares restrict to $4\epsilon^2[v_R]$. Each correcting
wall is monic and has normalized cokernel tending to zero,
both on the ambient object and on the limiting image of the
annihilator, by continuity of their length formulas. Its
inverse in the limit therefore preserves the latter too.
The corrections add and commute with the other actions.
The same correction for both members of a pencil preserves
the cover at positive starting width. This gives
$sN(A)\subseteq N(A+H)$ for each section $s$ at all the
allowed widths. Dualizing and specializing gives the stated
packet assertion.

Finally take the normalized sum over permutations within each
type and let the number of axes of each type tend to infinity.
The normalized filtrations and the diagonal limits can be
realized by tensoring with neutral objects of the required
lengths. On every fixed diagram the packet costs are bounded
independently of unused axes, so degree relaxation and passage
to a trimmed ultrapower apply as in
\cite[proof of Proposition~8.40]{OA}, lines 44030--44056.
For simultaneous changes of scale, list the inverse images
for each prescribed $d_i\in2^{\Z}$ on the original variables
at a common $k=2^j$ with $kd_i$ integral, before taking the
outer limit in $k$. A point label then uses $[kd_i]x_i$.
On the elliptic division tower substitute $y_i\mapsto d_i y_i$.
For $D=\diag(d_i)$ this makes a width $A$ act at old width
$DAD$. The other real components in the new coordinates are
$D^{-2}$ and the multiplier is $\det A/\det(D^{-2})$.
The old width $I$ thus represents new width $D^{-2}$.
These substitutions use the same transferred arrows for
every finite list of scales.

For the cost after this change put $v=d_i^{-2}$, $a=v a_0$
and $b=v b_0$. Apply \eqref{geo:cost} at level $n'=nv$
with marked width $a_0$ and background one. The height and
order terms per unit rank, in the old units, are now
\[
 v\{\widehat h_{L(a_0)}(P)+
 C b_0(\widehat h_\Theta(P)+\log(e/b_0))\}.
\]
Indeed the coefficient budget is divided by $n$ in the old
units. The scalar width and the age and discriminant terms have
the original normalization. For the whole inverse image the
field in this estimate is that of the initial label. This
gives uniform constants for $a_0$ in a fixed compact positive
set, even when $v$ varies. This completes the proof.
\hfill$\square$

\section{Sections, real embeddings and quaternionic tests}\label{eu:main}

We explain the passage from Sections~\ref{geo:main} and~\ref{fl:main}
to the constructions of \cite[Chapters 8 and 9]{OA}. A type consists
of a polarized abelian variety $(A,\Theta)$ over $k=\overline{\Q}$, a
totally real field $F$ of degree $g=\dim A$ acting by self-adjoint
endomorphisms up to isogeny, and a real embedding $\sigma$ of $F$.
Use symmetric rigidified lines, with widths in $\operatorname{Sym}_a(F)$
on $a$ marks and $x^2=x^t x$ for a row. Different choices of $\sigma$
on the same variety occupy separate blocks. We also use the elliptic
type $M:y^2=x^3-x$ with Hermitian widths over $\Q(i)$ and $x^2=x^*x$.
A strictly positive increment is positive definite at every embedding.

\subsection{Extending the action of sections}

Use the tower of products with transition maps multiplication by
integers. Finite diagrams of bundles and maps are considered up to
further pullback. Let $D$ be a nonempty domain of widths stable under
nonnegative rational diagonal increments. On each axis choose a very
ample power of the polarization and $g+1$ sections with no common zero.
A section functor acts $k$-linearly on the lines $\mathcal L_W$,
$W\in D$, and all their morphisms, taking the Koszul complex starting
at any such line for each chosen list to an exact complex. We use
arrows towards larger widths, dualizing back first when necessary.
Work in an abelian target, using the ambient coherent category for
arithmetic bundles.

\begin{lemma}\label{eu:extension}
Let $\mathcal P_D$ be the full category generated by the $D$-lines
under finite sums, summands, extensions and cokernels of subbundle
inclusions between its objects. A section functor extends uniquely up
to canonical isomorphism to an exact functor on $\mathcal P_D$.
Natural transformations extend uniquely, and pointwise short exact
sequences can be checked on $D$-lines. The construction respects
external products for separately exact tensor actions. Adjoining
$W+H$ for $W\in D$ and strictly positive $H$ leaves $\mathcal P_D$
unchanged. Inclusion into all bundles induces an isomorphism on $K_0$.
\end{lemma}

\begin{proof}
We give the changes to \cite[Theorem~8.7]{OA}. First take values in
the ind-category of a small abelian target. For a nonempty subset of
the chosen sections on each axis let $f$ be their product, of width
$D_f$. On the product of the corresponding principal opens use
\[
       \varinjlim_n \mathcal F(\mathcal L_{W+nD_f}),
       \qquad\text{with transition map multiplication by }f .
\]
Clearing powers of $f$ gives the action of all restricted morphisms.
These opens are affine at every level. A single restricted line
generates all bundles there under finite sums and summands by the
projective module description. Thus the local functor extends and is
exact since the bundle sequences split on each affine. Restriction to
smaller intersections is induced by localization.

Take the total complex of the separate \v Cech covers. On a $D$-line
the augmentation is a quasi-isomorphism. Indeed replace the chosen
sections by their $n$th powers. Replacing one amounts to composing
maps between the Koszul complexes of the remaining sections at
successive twists. Each map is a quasi-isomorphism by the cone
criterion, so the powered complex is exact. Totalize on the axes and
take the exact filtered colimit. Having cohomology only in degree
zero with value in the original category is preserved by each defining
operation of $\mathcal P_D$, by the long exact sequence and extension
closure of the target in its ind-category. Conversely, for every
positive bundle the intermediate images of its augmented Koszul
sequences are positive by taking subbundle cokernels from the left.
Thus localization reconstructs any extension, including its maps and
natural transformations. Pointwise exactness propagates by the short
exact sequence diagrams for extensions and cokernels and by passage
to summands. The product assertion follows on split lines by
K\"unneth for morphisms, then by uniqueness in each variable.
Degree zero gives a left exact functor $\mathcal F^0$ on all bundles.
Every bundle embeds into a sum of high diagonal lines with bundle
quotient, which itself admits such an embedding. Hence $\mathcal F^0$
is computed by a kernel between two such sums in the original target.

Write $r$ for the dimension of the product. A bundle $V$ which is a
derived retract of a bounded complex of positive bundles in nonpositive
degrees is positive. Embed the leftmost term $W$ in degree $-j<0$
into a sum $T$ of high common diagonal twists of $W$, using generating
sections of the twist. Serre vanishing gives
$\operatorname{Ext}^j(V,T)=0$, so the inclusion of the retract lifts
to the fibre of the map of the complex to $T[j]$. The first arrow of
this fibre is a subbundle inclusion $W\to T\oplus W'$ with positive
cokernel. Replacing it by the cokernel shortens the complex and proves
the claim by induction. A partial resolution by positive
$P_0,\ldots,P_r$ therefore suffices, since for the last kernel $K$
the obstruction to a retraction lies in
$\operatorname{Ext}^{r+1}(V,K)=0$. Resolving by downward twists of
a fixed $D$-line and twisting the finite resolution up proves eventual
positivity of every bundle.

For a strictly positive increment let $L$ be its line and $H$ a fixed
external very ample diagonal line in the level coordinates. After
sufficiently divisible pullback $L(-(r+1)^2H)$ is regular with respect
to $H$. Indeed subtracting even $((r+1)^2+r)H$ leaves an ample line
since the original class scales quadratically, and ample lines on
abelian varieties have vanishing higher cohomology. For regular $V$
the kernel of evaluation becomes regular after twisting by $(r+1)H$,
by the cohomology sequence, the regularity multiplication theorem and
the same vanishing for positive powers of $H$. Iteration gives a partial
resolution of $L$ with terms sums of $H^{(r+1)^2-j(r+1)}$ for
$0\le j\le r$. Tensor with the initial $D$-line and use the retract
criterion. Finally a common ample diagonal twist has $r+1$ generating
sections after taking a power. Its Koszul sequence kills the
$(r+1)$st forward difference of classes, also inside $\mathcal P_D$
for positive bundles. Extrapolation from high twists to zero by this
integral recurrence respects exact sequences and inverts inclusion
on $K_0$.
\end{proof}

\begin{lemma}\label{eu:affine}
Every real additive invariant has polynomial continuation on widths,
affine along a square in each real component separately. Suppose
the real polynomial giving a nonnegative length on a large
diagonal tail factors through projection onto the chosen real
components, with the other real coordinates free to vary. The same holds on mixed widths, and for any nonnegative
length dominated there by this one.
\end{lemma}

\begin{proof}
Use the $K_0$ isomorphism and the rational Chern character on a
common level for a basis of widths. Line classes correspond to
$\exp(c_1(\mathcal L_W))$. The algebra generated by symmetric divisor
classes injects into numerical classes by O'Sullivan
\cite[Theorem~6.2.5 and Corollary~6.2.6]{OS}. Indeed the distinguished lift of a
divisor is symmetric by functoriality under $[-1]$, and the difference
from a symmetric representative lies in $\operatorname{Pic}^0_{\Q}$,
on which $[-1]^*$ acts by $-1$. The injection persists over $\R$.
Each real factor of $F$ acts on a plane in $H_1(A,\R)$. The alternating
form of a square supported there is pulled back from the plane by the
row. Its exterior square vanishes, hence its divisor square vanishes
in the Chow ring. The Hermitian elliptic case uses the same real plane.
The exponential changes by a factor $1+t c_1$ in this direction.
Further denominator clearing commutes with pullback.

On a translate of the positive cone nonnegativity extends to real
entries by density of $F$ in $F\otimes_{\Q}\R$. Affinity on each
forward square ray implies monotonicity in the semidefinite order.
Dominate the chosen components by fixed scalar diagonals, the other
components by arbitrarily large scalar diagonals. The diagonal formula
gives an upper bound independent of the latter. A polynomial bounded
above and below on a translate of an open cone is constant there,
by restriction to rays. Polynomial continuation gives the claim.
In particular the length is affine along a rational square acting
at all embeddings at once.
\end{proof}

\subsection{Two moving sections}\label{eu:moving}

\begin{lemma}
In an abelian category with faithful finite additive length let
$s_i:V_m\to V_{m+1}$, $i\ge1$, $m\ge0$, commute at successive
levels. Suppose any $d$ distinct indices have zero joint kernel
at every level. Then $|\ker(s_i|_{V_m})|\to0$ for every fixed $m$.
\end{lemma}

\begin{proof}
Induct on $d$, starting with $d=1$. On the kernels of one fixed
$s_j$ all other maps satisfy the assertion with $d-1$. If infinitely
many kernels at level $m$ have length at least $\epsilon>0$, choose
$b>2|V_m|/\epsilon$ of them successively. Require intersections with
each earlier kernel at levels $m,\ldots,m+b$ to have length below
$\epsilon/(2b)$, possible by induction. The product of the earlier
maps kills the sum of their kernels. On the new kernel its loss at
each step is at most $\epsilon/(2b)$ since the image stays inside
the new kernel at the next level. Each choice therefore increases
the sum by at least $\epsilon/2$, a contradiction.
\end{proof}

Take a globally generated increment $H$ on some level and write
$V_m=\mathcal F(W+mH)$ where every displayed line belongs to
$\mathcal P_D$. Choose a basis of a
generating system and infinitely many Vandermonde combinations,
any $d$ of which span it, with $d$ its dimension. Their Koszul
complex is exact by Lemma~\ref{eu:extension}, since all intermediate
images are positive. The lemma gives an injection $s$ at every level
in a rank ultraproduct over the indices. This works for all fixed
diagrams at once. If $|V_m|=a+bm$, put $Q_m=V_{m+1}/sV_m$.
The Koszul complexes of the constant generating systems on $Q_m$
are exact, being quotients under termwise injections of exact
complexes. A second rank ultraproduct gives $t:Q_m\to Q_{m+1}$
injective, hence invertible since both lengths are $b$. Its cone on
the two-term complexes for $s$ gives
\begin{equation}\label{eu:pencil}
 0\longrightarrow V_m\xrightarrow{(s,t)}V_{m+1}^{\oplus2}
   \xrightarrow{(-t,s)}V_{m+2}\longrightarrow0 .
\end{equation}
At each index the same geometric multipliers act throughout. Thus
the construction commutes with old arrows and can be iterated for
finitely many increments. The pair need not generate the geometric
line on $A$.

For this next step suppose the Euler length is affine in the direction
$H$ at every positive starting width, including all high twists used
in presentations. For rational squares this follows from
Lemma~\ref{eu:affine} once the diagonal dependence there is known.
For $\mathcal F^0(W)$ at arbitrary widths take the kernel presentation
in Lemma~\ref{eu:extension}, with all forward twists of its two high
terms in the positive domain. Taking vertical kernels in
\eqref{eu:pencil} gives exactness at the first two positions. Hence
for $L(W)=|\mathcal F^0(W)|$,
\[
  2L(W+H)\le L(W)+L(W+2H),\qquad L(W)\le 2L(W+H).
\]
For rational square steps and their positive rational multiples
these imply convexity and monotonicity. A negative slope would force
unbounded growth backwards, contrary to the second bound applied in
one step. On any forward diagonal domain where lengths are affine
in each coordinate the moving pairs thus give short exact sequences.
There the full fixed Koszul complexes are exact too. Resolve each
term by the product of the unaugmented two-section complexes on the
axes, taking large equal powers of the sections. The augmentations
are quasi-isomorphisms by the cone argument above. Every term of the
product now has a large positive twist on every axis, so the fixed
Koszul complex is exact there. Computing the finite double complex
in the other order proves exactness at the original widths. This
descends for the constant diagram by faithfulness of length.

\subsection{The pairs used for the common tests}\label{eu:pairs}

\begin{lemma}\label{eu:special}
The neutral wall systems below satisfy Lemma~\ref{fl:single}, with
a single special section of thickness one on each initially matched
pair. In particular they admit the three ordered blocks and trailing
splittings of \cite[Theorem~7.2]{OA}.
\end{lemma}

\begin{proof}
Write $c=\chi(\Theta)$ and choose $\lambda_m\in F$ with
$0<\sigma\lambda_m<1/m$ and $m<\tau\lambda_m<m+1$ at every other
embedding. For $d$ axes take the space of sections of width
$W+\lambda_m I$ at level $D$, with length divisor
\[
       \left(D^{2g} c\prod_{\tau\ne\sigma}\tau\lambda_m\right)^d .
\]
Take $D$ sufficiently divisible first, then $m\to\infty$. By
\eqref{geo:rr} the resulting length is $\Delta(\sigma W)$, using
vanishing for a negative direction and an upward perturbation by
$\epsilon I$ at the boundary. Here the finite-dimensional spaces act
by scalar matrices on neutral factors of the required lengths, as in
\cite[Proposition~8.35]{OA}. Split products use K\"unneth.

For $g>1$ take $\Theta=H^2$ with $H$ sufficiently ample. Choose
ordinary divisors of $H$ through zero with distinct irreducible
components, pairing opposite labels by negation. General hyperplanes
through zero work by Bertini after a high embedding. Double each
divisor, and for label zero add a fresh divisor to its negative.
The ordinary multipliers are the powers $D^2t$ of these sections
on the original primitive row, for thickness $t$. Marked multipliers
instead pull fixed sections back from the tower. Two multipliers on
the same row whose divisors share no component give exactness of the
first two Koszul terms on sections. Indeed the quotient obtained by
dividing a relation is regular in codimension one, hence regular.
At positive starting width the determinant length is affine on that
row, so the last cokernel has limiting length zero. This gives the
ordinary covers and the covers for the first two members of a general
generating list on a marked axis. The remaining members can be added
by taking cones.

Choose $S_0$ of width one nonzero at zero, $S'_0$ sharing no
component with it, and $U_0\ne0$ of the same width. Put
\[
 S=S_0([D](x+y)),\quad S'=S'_0([D](x+y)),\qquad
 U=U_0([D](x-y)).
\]
The special section $S$ shares no component with any ordinary wall
on its column since every component of the latter downstairs passes
through zero. Its image at $4I_2$ is given exactly by
\[
                s\in\operatorname{im}S
       \quad\Longleftrightarrow\quad
       \exists t\text{ at }4I_2,\quad (US')s=(US)t .
\]
Cancel $U$ and use regularity of $s/S$ as above.
The source of $S$ has positive width $4I_2-(x+y)^2$.
Both products are pullbacks of fixed sections of width $2I_2$,
each a sum of at most $h^0(A,\Theta^2)$ separated products.
The equation has target of relative length $36/16$.
The use of a fixed pullback here keeps the number of terms bounded.
For $g=1$ take $\Theta=\OO(c[0])$ with $c$ sufficiently large.
On the primitive row use ordinary divisors $cD^2t[t_j]$,
where the $t_j$ are distinct torsion points, $t_0=0$ and
$t_{-j}=-t_j$. For the finite list take $D$ sufficiently
divisible that the integers $cD^2t$ and $D$ both kill the relevant
points. These divisors have the required line class. Moreover $S$
does not vanish on any of them since $S_0(0)\ne0$.
The same formulas for $S',U$ and the image of $S$ apply.

Multiplication by $S$ is injective on all spaces of sections, also
when the source is zero. It commutes with all ordinary multipliers
and the special multipliers on disjoint pairs, and is natural under
permutations and external products. Exact rank limits preserve these
properties and the projected kernel description at the center.
Thus all hypotheses of Lemma~\ref{fl:single} hold.
\end{proof}

Apply Lemma~\ref{eu:special} to three blocks $z,x,y$ of size $n$ and the elliptic
curve $M$. Transfer the action from $z$ to $x$ by the diagonal
construction in \cite[\S8.3]{OA}. Namely give $z$ width $\epsilon I$,
rescale by $\epsilon^{-n}$ and restrict at thickness $\epsilon$ on
$z_j-x_j$. The difference of lengths is
$\Delta(C+\epsilon I_x)-\Delta(C)\to0$. The signed squares in the
change of grading of loc.\ cit.\ have effective width
$4\epsilon^2[v_x]$, so the correcting arrows become isomorphisms.
By trailing block splitting the remaining system is a length-one
factor tensored with the original system on $x,y$. Put
\[
 C=P(x)+Q(y)+T\sum_{j=1}^n(x_j-y_j)^2 .
\]
For rational $P,Q$ and $C>0$, the transferred action and the marked
$A$-action commute after multiplying by ordinary walls of total width
$T\sum_j(x_j+y_j)^2$. Indeed this separates the blocks and both
actions commute with these injective multipliers. Cancel them.
For $P,Q$ positive we can now extend the $y$-block to all $F$-widths
positive at all embeddings, by Lemma~\ref{eu:extension} at fixed $P,T$.
The underlying functor there is the original geometric one, which
has the same restriction and exact generating complexes by ample
vanishing. Naturality extends commutation. Divide lengths by $T^n$
and let $T\to\infty$. Substitution $x=y+u/\sqrt T$ gives the length
\begin{equation}\label{eu:pair}
                       \det(P+\sigma Q).
\end{equation}
Reading $y$ first and $x$ second constructs an arbitrary finite
number of pairs $X_i:A_i\to M$ for each type on the separate
positive blocks.

\subsection{A common family of quaternionic tests}\label{eu:tests}

Let $u(x)$ denote differentiation along $x^2$ and put
$e(x,y)=u(x-y)-u(x)-u(y)$ for rows of one type. In what follows
the real multiplication blocks use their chosen components.
Polarization of $u(x)^2=0$ gives
\begin{equation}\label{eu:three}
 e(x,y)e(z,t)+e(x,z)e(y,t)+e(x,t)e(y,z)=0 .
\end{equation}

\begin{proposition}\label{eu:cycle}
Work in the system of Proposition~\ref{geo:finite} with the
actions of Proposition~\ref{fl:action}.
In a common strong extension there are neutral tests of each unit
quaternion $q$ between any two types, with marks $a,b$ and length
$A+B$ at rational diagonal widths $Aa^2+Bb^2$, $A+B>0$.
For a cyclic list of matching types the joint length polynomial satisfies
\begin{equation}\label{eu:loop}
 \left(\prod_{\nu=1}^h e(b_\nu,a_{\nu+1})P\right)(0)
             =-2\operatorname{Re}(q_h\cdots q_1),\qquad a_{h+1}=a_1 .
\end{equation}
Reversal of an individual arrow conjugates its label.
\end{proposition}

\begin{proof}
Adjoin the edges $B:M\to M$ of \cite[Proposition~8.35]{OA}.
Here we use the construction for $M$ in the system already
carrying the $X_i$ edges. In \cite[lines 43546--43707]{OA}
this part uses the neutral coefficient objects, the ordinary
matrix coordinates, the separating flags and the good primes
inert in $\Q(i)$. These are available by
Proposition~\ref{geo:finite} and Lemma~\ref{fl:single}. There
are infinitely many such primes after the fixed exclusions.
The two injections on model matrices can be tensored with the
identity on any other factor, including in the presence of its
arrows, as in line 43656 there. Thus both mixed derivative
calculations hold in this system. Pass with all the $X_i$ and
$B$ to the existentially closed full trimmed strong extension
of \cite[lines 43232, 43713--43719]{OA}, choosing the cardinal
bound large enough for the diagrams and their limits and
retaining the designated places. This supplies the setting
of the splitting theorem used below.
Average over permutations of the \emph{pairs} within each kind
$X_i,B$, take their external product and freeze unused positions at
$I/2$. Take a common rank limit as the number of positions grows.
All limits and positive rescalings here use the exact tensor
construction of \cite[\S8.7]{OA}. Merge coordinates of the same
type by Lemma~\ref{eu:extension}. The diagonal polynomial is
$\prod_d(A_d+B_d)$ by \eqref{eu:pair}. Lemma~\ref{eu:affine}
therefore applies also after taking products and summands.
At the default width $e(a,a')e(b,b')P=-2$ on two distinct positions
of the same kind, by the two-row minor in \eqref{eu:pair} or
\cite[(8.13)]{OA}. On two $B$ positions we also have
$e(ia,a')e(ib,b')P=0$ by \cite[(8.14)]{OA}.

We justify the use of the joint polynomial argument of
\cite[lines 43750--43818]{OA} in higher dimension. A test for a positive
line $V$ is a filtration of copies of the default line $U$ with $V$
as a specified grade and all grades positive bundles. For $V<U$
generate $U-V$ at a high level, so that $V$ is the bottom grade.
In general go up to a common strict upper bound and descend. In a
short upward step from $W$ to $W+R$ arrange $W-rR>0$, where $r$
is the dimension of the product. For $r+1$ generators of $R$ the
surjection from $r+1$ copies of $W$ to $W+R$ has positive kernel
by the preceding Koszul terms, sums of $W-jR$, $1\le j\le r$.
Duplicate and refine the filtration at each step.

Products of these filtrations on disjoint positions give subbundles
for downward closed sets of cells. Their intersections and sums
represent intersection and union, as one sees by local splitting.
Every interval is positive by its graded pieces, so the identities
survive the functor. If $m$ copies were used, multiply the frequency
of the specified grade in repeated tests by $m$. The limiting variables
$F(w)$ have moments
\[
       \E\prod_\nu F(w_\nu)=P\left(\bigoplus_\nu w_\nu\right).
\]
Indeed coincident choices in the moment expansion have vanishing
proportion, and summing out omitted tests freezes their positions.
The variables are bounded for each fixed test, hence these moments
determine the law. Interpolate in a basis of square directions and
test every linear identity against another disjoint copy to obtain
zero variance. This gives almost surely a polynomial depending only
on the chosen components, multiplicative on disjoint patterns and
nonnegative on the closed cone. It suffices to interpolate on rational
symmetric widths for the real types and Gaussian rational Hermitian
widths on $M$, and then test the resulting identities at the
countably many field widths. Scaling both rows of one edge by $t$
multiplies this polynomial by $t^2$, since a diagonal upper bound
gives $0\le F\le C t^2$ for every $t>0$ after the scaling.

For clarity, the projectors in this argument require actual
filtrations. Small rational positive widths, including Hermitian widths on $M$, below $I/2$ are bottom
tests. Their upper level sets are downward closed in the repeated
grid. Complements are approximated using
$F(W+R)=2F(W)-F(W-R)$ along successive small square steps from a
scalar diagonal, with every reflected width small. Thus the argument
of \cite[lines 43784--43818]{OA} applies.
Two measurements on disjoint repetitions have normalized rank
distance equal to their disagreement probability. Grading in the
second copy index can only decrease the sum of distances, by first
intersecting the two subobjects. Some grade therefore approximates
the first measurement by repetitions of a single cut. Completeness
and comparison with a third disjoint measurement give limiting cuts.
Complementary cuts split, and testing away from any given filtration
shows that the projections preserve its prefixes. Inserting the graph
of a morphism between two specified grades in their direct sum proves
naturality, since both graph and quotient are positive. This verifies
the splitting and sublist compatibilities used below.

For each realization define $t(U)$ as minus the cyclic derivative
on fresh positions of the loop $U$, with $t(1)=2$. Include a formal
step $I$ from $z$ to $iz$ on $M$, using a fresh first mark of a $B$
edge. By \eqref{eu:three},
$e(y,z)e(iz,x)=u(z)e(iy,x)$, so this inserts multiplication by $i$.
We have $t(I)=0$ since $e(iz,z)=0$. Cyclic permutation and
reversal of a loop preserve its trace by the definition using
the closing brackets.
In the nonnegative leading coefficient on
$\sum_\nu(y_\nu\pm x_{\nu+1})^2$, scaling at each edge leaves only
all input squares, all output squares or all brackets. Thus
$2\pm t(U)\ge0$. Applying \eqref{eu:three} to the closing brackets
of two loops gives
$t(U)t(V)=t(UV)+t(UV^{-1})$ by disjoint multiplicativity.
A backtrack has expectation two by the real mixed derivative above,
hence trace two almost surely, and the identity cancels it in any word.
The commutator $B^{-1}IBI^{-1}$ has mean trace zero by the imaginary
mixed derivative. Its trace is strictly below two on a positive event.

Base the loops at $M$. In the real group algebra modulo the radical
of $t(xy)$, reversal satisfies $x+x^*=t(x)1$ by the trace identity.
For $\langle x,y\rangle=t(xy^*)/2$ we have
$xx^*=\langle x,x\rangle1$. Orthogonal traceless elements anticommute.
The component of $B$ perpendicular to $1,I$ has squared length
$(2-t(B^{-1}IBI^{-1}))/4>0$ on this event. Normalize it to $j$,
with $I=i$. These elements generate $\HH$. Its orthogonal complement
anticommutes with $i,j,ij$, hence commutes and anticommutes with the
invertible $ij$, so is zero. Fix all the $X_i$ of one copy to be $1$
and complete other arrows to loops using these edges. This gives
the ordered trace rule for all types.

Let $A_*$ be the default summand on the event
$t(B^{-1}IBI^{-1})<2$. For any finite number of copies the
projector imposing this event on each one is the tensor product
of the individual projectors by compatibility with sublists.
Its length is positive. We work on these tensor powers of $A_*$.
The changes between normalizations at two copies lie in
\[
 \left(U(1)\times\prod_i\operatorname{Sp}(1)\right)/
           \{(1,\ldots,1),(-1,\ldots,-1)\}.
\]
Indeed fix the distinguished $B$ in $\C+\R_{>0}j$ by complex
conjugation by a unit and then fix the $X_i$. The only ambiguity is
simultaneous sign. The changes are Borel in the traces by the Gram
coordinates just constructed, depend only on the two copies and
satisfy the cocycle identity. Apply \cite[lines 43364--43384]{OA} to write
them as $s_i s_j^{-1}$ on copies indexed by $i,j$. The projectors
of $s$ preserve the filtrations above by the argument of
\cite[\S8.8]{OA}: on tensoring with a second nonzero copy use
$s_1=(s_1s_2^{-1})s_2$, whose two labels have commuting event
projectors, then descend by faithfulness. Such an equivariant
summand splits the defining filtrations, hence commutes with
the joint event projectors. Its length polynomial divided by
its default length is the conditional mean of $F$ on that
summand. For small bottom tests this follows by integrating
the empirical tail probabilities over their bounded range.
Finite interpolation gives it at every width
\cite[lines 43816--43818, 43891--43905]{OA}. Restrict each copy to
shrinking neighborhoods of the same support point $(s_0,\beta)$
of $(s,B)$ with $\beta\notin\C$, and renormalize. Coordinate changes
tend uniformly to the identity there. The limiting expectations
therefore obey the trace rule with every $X_i=1$ and $B=\beta$,
including products of disjoint loops.

Write $q=z+z'\beta$, $z,z'\in\C$. Use the step from $a$ to
$za+z'b$ on a $B$ edge, preceded and followed as necessary by
$X_i$ and a reversed $X_j$. More generally put
$h(za+z'b)=z+z'\beta$. A step from $x$ to $y$ has label
$h(y)\overline{h(x)}$. By real bilinearity check the two
axes and their multiples by $i$. Distinct axes give the two
orientations. On a repeated axis use
$e(v,a)e(a,w)=u(a)e(v,w)$ and the corresponding formula for
$b$. A multiple by $i$ inserts $I$ after an output or $I^{-1}$
before an input. In particular the square of the new output
contributes $|z+z'\beta|^2=1$. Approximate the complex
coefficients by Gaussian rationals.
Join successive steps $(x_\nu,y_\nu)$ by adding
$n\sum_{\nu<\ell}(y_\nu-x_{\nu+1})^2+I/n$ and divide lengths by
$n^{\ell-1}$. By separate affinity the limit extracts one derivative
in each transition square. On an open path the input derivative
forces all subsequent input squares by edge scaling, giving one.
The output gives one likewise. On a closed path the endpoint brackets
force every internal bracket, giving \eqref{eu:loop} in the order
shown. This proves the assertion on the positive quadrant.

To reach positive sums, let $L(A,B)$ denote the left exact length
on diagonal widths and $J(X,Y)$ its two-copy analogue, with $X,Y$
the symmetric blocks on the first and second marks respectively.
On split copies $J$ is the product of the two $L$'s by the kernel
description and exactness of tensoring. On positive blocks
$J(X,Y)=\det(X+Y)$. In fact edge scaling leaves only a quadratic
in $X_{12},Y_{12}$ to determine beyond the diagonal product. Rank-one
affinity forces the square coefficients $-1$, and the two-cycle
with the second arrow reversed gives mixed coefficient $-2$.

Put $X_0=\diag(r,-r)$, $Y_0=-X_0$, $r>0$ rational. Split each
increment $tI$ into the two squares $(t/2)vv^t$ with
$v=(1,\pm1)^t$. By convexity and monotonicity from
Section~\ref{eu:moving}, each secant slope is bounded by
\[
 \lim_{N\to\infty}N^{-1}J(X_0+tI+Nvv^t,Y_0+tI+Nvv^t)=8t .
\]
Indeed one can increase the other block as well and drop the
nonnegative subtracted value. Both blocks are eventually positive
since their determinants are $t^2-r^2+2Nt$. Thus the increase in
the product is at most $16t^2$. If $L(r,-r)>0$, this factor
increases by at least $tL(r,-r)/r$ since $L(0,-r)=0$ by monotonicity.
If it vanishes, extrapolation from positive second coordinate gives
$L(r+t,-r+t)\ge2t$. The same alternatives hold for the other
factor. A positive initial factor would force at least linear growth
of the product. Hence both vanish. Monotonicity at the origin and
convexity between the boundary and the positive quadrant, followed
by extrapolation from that quadrant, give $L(A,B)=\max(A+B,0)$.
The final argument of Section~\ref{eu:moving} gives the full Koszul
sequences on the positive sum domain. The external polynomials are
unchanged by uniqueness.
\end{proof}

\subsection{Ordinary horizontal marks}\label{eu:ordinary}

On $a$ axes fix positive definite background matrices $C_\tau$
for $\tau\ne\sigma$. By weak approximation choose $f_m\in F$
and symmetric matrices $\Lambda_m$ over $F$, positive definite
at every real place, with
\[
 f_m\longrightarrow e_\sigma,\qquad
 \sigma\Lambda_m\longrightarrow 0,\qquad
 \tau\Lambda_m\longrightarrow C_\tau\quad(\tau\ne\sigma),
\]
where $e_\sigma$ is the coordinate idempotent in $F\otimes_{\Q}\R$.
For a product of axes with separate backgrounds make these choices
block by block and take their direct sum.
For fixed $m$ let $D$ become sufficiently divisible and set $K=D^2$.
The mark on the original variable $z$ is $[D]f_m z$. Take sections
of width $K(\Lambda_m+f_m^2 A)$ in the original coordinates and
divide the dimension by $\kappa^a K^{ga}\prod_{\tau\ne\sigma}\det C_\tau$,
where $\kappa=\chi(\Theta)$. For fixed $\sigma A>0$
every actual component after division by $K$ lies eventually in a
compact subset of the positive cone. By \eqref{geo:rr} the length is
\[
   \frac{\prod_\tau\det\bigl(\tau\Lambda_m+
                    (\tau f_m)^2\tau A\bigr)}
        {\prod_{\tau\ne\sigma}\det C_\tau}
           \longrightarrow \det(\sigma A).
\]
Keep the background fixed in these limits, under multiplication by
a marked section and when differentiating in the marked widths.
At fixed $m$ Section~\ref{geo:bases} gives neutral coordinates and
zero limiting cost for each fixed tower multiplier. Pullback preserves
a generating system and ample vanishing gives its exact complex.
Thus \cite[\S5.8]{OA} gives the neutral action, first at fixed $m$
and then by an outer rank limit. For local comparisons retain the
model matrices at each fixed duration through the outer
limit. Their ranks at a final
evaluation are treated in Proposition~\ref{cr:graph}, after
the common realization of Proposition~\ref{geo:finite}.
Under a change
$z=Tz'$ the background becomes $T^t\Lambda_m T$. On one axis,
the jets on $z$ of order $<\lfloor hK\rfloor$ have limiting length
$h^g/(g!\kappa\prod_{\tau\ne\sigma}C_\tau)$ in the range of
surjective interpolation, by counting the Taylor monomials.

\subsection{Coupling to auxiliary marks}\label{eu:mixed}

Use the dual convention for arithmetic bundles. Write $V(A)$ for
the dual of the preceding ordinary section object. Suppose the
auxiliary bundle functor $U(C)$ is defined at \emph{all} symmetric
$F$-widths on $r$ marks with exact generating complexes. Put
$\rho=|U(0)|$.

\begin{proposition}\label{eu:schur}
The split values $V(A)\otimes U(C)$ extend to
\[
 Q=\begin{pmatrix} A&B\\B^t&C\end{pmatrix},
 \qquad \sigma A>0,\qquad B,C\text{ arbitrary},
 \qquad |\mathcal L[Q]|=\rho\det(\sigma A).
\]
All matrix image lengths for ordinary multipliers are unchanged
when the common $B,C$ at the vertices vary. This includes projections
of solution spaces, and holds at a fixed local interval where the
budgets are trivial. Suppose $\rho>0$, each $U(C)$ is semistable and
its cost per unit rank is $g_0(\sigma C)=\Tr(G\,\sigma C)$ with
$G\ge0$. Then $\mathcal L[Q]$ is semistable of cost per unit rank
\begin{equation}\label{eu:cost}
             g_0\bigl(\sigma C-(\sigma B)^t
                          (\sigma A)^{-1}(\sigma B)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
In the original direction apply Lemma~\ref{eu:extension} to split
lines in the ambient arithmetic category. For any positive bundle
$E$, generate $E^\vee$ after a high split twist and dualize the
evaluation. This embeds $E$ into a sum of high split lines with
bundle cokernel, positive by definition. The functor sends this to a
monomorphism, so the value is a bundle by subobject closure, and
we may dualize back by \cite[lines 31217--31262, 32212--32216]{OA}.
The difference from $(A-\epsilon I)\oplus(C-MI)$ is strictly
positive for small $\epsilon>0$ and $M>\max_\tau\|\tau B\|^2/\epsilon$.
This proves the domain assertion. Multiplication maps including
budget twists extend by naturality. Auxiliary rank is constant since
its polynomial is nonnegative and affine on each whole real square
line by Lemma~\ref{eu:affine}.

Under a common strictly positive increment, use the first moving
section of Section~\ref{eu:moving} at every vertex in the original
direction. This needs no affinity. Both image and kernel lengths
are nondecreasing, hence for a matrix of source length $s$ and image
length $R$ the new values satisfy
\[
                         0\le R'-R\le s'-s .
\]
For a local length one may first quotient by the objects of zero
length. Squeezing between the split widths
$(A\pm\epsilon I)\oplus(C\pm MI)$ now gives the asserted rank.
For two choices of common auxiliary blocks use the same split upper
vertices $(A_i+\epsilon I)\oplus MI$, with $M$ large enough for both
diagrams. Source differences tend to zero by the rank formula.
This proves the matrix assertion, also after duality. A projected
kernel length is the kernel length minus the length after imposing
zero on the retained coordinates.

Choose $A'$ with $\sigma A'$ close to $\epsilon I$ and $A-A'$
positive at every embedding, by density. Set
$C'=C-B^t(A-A')^{-1}B-\eta I$, $\eta>0$ rational. The difference
$Q-(A'\oplus C')$ is strictly positive. Subdivide it so finely that
the starting width admits $g(a+r)+1$ backward steps in the stated
domain. Choose this many generators of one step at a high level.
The last two terms of each exact Koszul sequence give surjections
from copies of the preceding value in the original direction. Dualizing
embeds the final value into copies of the split initial bundle. Thus
every subbundle has slope at most $-g_0(\sigma C')$. Taking the
approximation limit and then $\eta,\epsilon\downarrow0$ gives the
negative of \eqref{eu:cost} as upper bound.

Multiply the bound by the rank and subtract the actual degree.
The resulting polynomial is nonnegative, zero on split widths and
affine along every square in each embedding separately, since
\[
 \det(A)(C-B^tA^{-1}B)_{ij}
       =\det\begin{pmatrix}A&B_j\\B_i^t&C_{ij}\end{pmatrix}
\]
and actual degree satisfies Lemma~\ref{eu:affine}. Take a basis of
such square directions and a small box in those coordinates centered
at a split interior point. The average at its vertices equals zero.
All vertices therefore have value zero, and varying the side lengths
gives an open set of zeros. This proves equality and semistability.
\end{proof}

For an auxiliary increment $H$ semidefinite everywhere with
$g_0(\sigma H)=0$ one can implement the change by a common multiplier.
Diagonalize over $F$ using totally positive nonzero pivots to obtain
a generating set at a high level. Use Vandermonde combinations over
the uncountable field of zero-cost scalars in \cite[lines 44676--44680]{OA}.
The kernel lemma excludes at most countably many parameters for
each source, and there are countably many field widths. One remaining
choice is generically invertible by equal rank, and is an integral
isomorphism by equality of degrees.

\subsection{Quaternionic positivity and changes of image length}
\label{eu:links}

Let $P$ be an Euler polynomial with compatible extensions by all
finite lists of tests. This means separate affinity on the chosen
components, permutation compatibility, and multiplication by the test
length polynomial on splitting off any sublist. For length one uses
Lemma~\ref{eu:affine} and exact tensor products. For degree the product
rule uses neutrality of the tests. The assertion about degree requires
separate verification of dependence on the chosen components, as in
\eqref{eu:cost}. We use positive semidefinite increments below on the
divided marks.

Adjoin a fresh test of label $q$ from the type of $x$ to that of $y$,
apply $e(x,a)e(b,y)$, and set its two rows and columns to zero.
Call this operator $w_q(x,y)$ for $q$ in the basis
$\mathcal Q=\{1,i,j,ij\}$ and extend linearly in $q$.
By \eqref{eu:three} and \eqref{eu:loop} the calculation of
\cite[lines 42992--43053]{OA} gives
\begin{align*}
 e(x,x')e(y,y')&=-\tfrac12\sum_{q\in\mathcal Q}
                      w_q(x,y)w_q(x',y'),\\
 w_q(x,y)&=w_{\bar q}(y,x),\qquad w_1(x,x')=e(x,x').
\end{align*}
Indeed the five-row determinant of the pairing on the left vanishes.
Represent perfect matchings on the ten inputs of each type by products
of alternating two-dimensional determinants signed by crossing parity.
The three-term relation resolves crossings, and the noncrossing
products have distinct leading monomials recording the left endpoints.
In the two lists the signs cancel, leaving a pairing of rank at most
four on a tensor product of planes. Insert four fresh basis tests in
the first four rows and four more in the first four columns. Their
pairing after evaluation is $-2I$ by the two-cycle rule. Expanding
gives the first identity. Closing a path of two tests by each basis
test now gives $w_{q_2q_1}$ by the three-cycle rule. A repeated
endpoint gives $e(x,a)e(a,x')=u(a)e(x,x')$, yielding $w_1$.
Thus
\[
      -2\operatorname{Re}\big(q H_{P,D}(x,y)\big)
                   =(w_q(x,y)P)(D)
\]
defines a Hermitian form on the free left quaternion space on the
marks. It is left linear in $x$, with diagonal $u(x)P(D)$ on real
rows of a type. Real multiplication acts by the chosen embedding,
since the derivatives factor through that component. The elliptic
complex embedding can be fixed by changing coordinates by a unit
at that type, which conjugates the loop product.

Symmetrize a new test by averaging over simultaneous negation of its
two marks. Apply $u(x-a)$ and erase $a$, retaining $b$. At old widths
padded by zeros the new polynomial has value $P$ and the new form is
obtained by sending $b$ to $qx$. Indeed in
$u(x-a)=u(x)+u(a)+e(x,a)$ only $u(a)$ contributes to the value.
After $u(b)$ only $u(x)$ contributes, and after $w_p(b,z)$ only
$e(x,a)$ contributes, by parity. The latter gives the path with
label $pq$. Iteration gives all mixed entries of any finite set of
new marks. If $P$ and its extensions are nonnegative on $D$ plus the
semidefinite cone, this remains true after linking, since derivatives
of nonnegative affine functions on forward rays are nonnegative.
For length this hypothesis holds by giving test endpoints small
positive diagonal widths, adding a strictly positive increment and
then passing to the limit. Every quaternionic row is now represented
by a real row of a single type by adjoining its basis multiples.
Its diagonal derivative is nonnegative. Thus $H_{P,D}$ is positive
semidefinite.

The actual widths for several links require a separate check.
Let $D$ belong to an open diagonal tail and let $N_j>0$ be rational.
Use tests $(a_j,b_j)$ and old rows $x_j$. For
\[
          D_N=D+\sum_j N_j(x_j-a_j)^2
\]
the $b_j$ have zero width. Start at $D-\delta I$ in the old domain
and at $(2\epsilon,-\epsilon)$ for each test. The difference is
strictly positive for sufficiently small $\epsilon>0$, since the
$b_j$ entries are $\epsilon$, the $a_j$ entries are
$N_j-2\epsilon$, and their elimination leaves
\[
          \delta I-\sum_j
           \frac{2N_j\epsilon}{N_j-2\epsilon}x_j^t x_j>0
\]
at every embedding. This proves membership in the positive completion
with room for small perturbations. It uses only positive sums on tests.
At $D_N$ each symmetrized length is its old length times $\prod_j N_j$,
since the polynomial is affine in each link, has zero constant term
in each by splitting off the unused test, and has leading coefficient
given by the preceding linking calculation.

\begin{proposition}\label{eu:variation}
Let $S,T,M_1,\ldots,M_l$ be section functors with values in an
abelian category with faithful finite additive length. Suppose
a natural transformation $S\to T$ factors naturally through each
$M_j$, with $S\to M_j$ pointwise surjective on a rectangular
open diagonal tail. Assume tensoring with the tests is exact
and multiplies lengths, and that the functors and their external
products with tests have the length polynomials just specified.
Write $R(D)$ for image
length. For a coordinate $x$, a decomposition $x=\sum_j v_j$ into
quaternionic rows and rational $L>0$ one has
\[
 0\le R(D+Lx^2)-R(D)
      \le l\int_0^L\sum_j H_{|M_j|,D+tx^2}(v_j,v_j)\,\dd t .
\]
\end{proposition}

\begin{proof}
The pointwise kernel of each surjection satisfies the generating
complexes by the exact sequence of complexes. Thus the surjections
extend by Lemma~\ref{eu:extension}. The first moving section gives
monotonicity of image and kernel, bounding the increase of image
length by the increase of any intermediate length. This gives
continuity by comparison with a common nearby upper width. These
comparisons work also after adjoining tests.

Image length at $D_N$ scales by the same $\prod_j N_j$ as object
length. To see this, vary one parameter and write $r(N)$ for the
resulting image length. Use the common moving pair
\eqref{eu:pencil} on $S$ and $T$ at the three parameters
$\delta,(2N+\delta)/2,2N$, $0<\delta<2N$. The two middle images
surject onto the last by exactness on $S$. Their kernel has length
at most the target length at $\delta$ by exactness on $T$. This
tends to zero, so $r(2N)=2r(N)$. Halve all parameters repeatedly.
For rational $0<\eta<1$ take $C_\eta=1+\eta^{-1}$ and
sandwich each square between
$(1-\eta)a_j^2-C_\eta x_j^2$ and $(1+\eta)a_j^2+C_\eta x_j^2$
by completing squares. For coordinate rows $x_j$ the two bounding
widths are eventually split in the original tail and the old
perturbations tend to zero. For general rational rows one may enlarge
the error to a scalar diagonal. The unchanged ratio is therefore
between $R(D)\prod_j(1-\eta)$ and $R(D)\prod_j(1+\eta)$.
Let $\eta$ tend to zero.

For each coordinate and basis multiple except $x$ itself with
coefficient $1$, introduce a link with output of the type of $x$.
Replace the corresponding basis multiples in $v_j$ by the outputs
to obtain real rows $w_j$ with $\sum_j w_j=x$. First take rational
coefficients and all parameters equal to $N$. Divide by the product
of the parameters. As $N\to\infty$ these normalized polynomials in
further increments converge coefficientwise to the linked polynomials.
Since $x^2\le l\sum_j w_j^2$, bound the increase over a step $\xi x^2$
by successive steps $l\xi w_j^2$, using the change in the length of
$M_j$ on step $j$. The normalized image change on the left is exactly
the original one by scaling. Passing to the limit on the right gives
$l\xi\sum_j H_{|M_j|,D}(v_j,v_j)+O(\xi^2)$ uniformly on the segment
by polynomiality. Subdivision and rational approximation preserving
the sum give the asserted integral.
\end{proof}

\section{Ranks and degrees of the matching conditions}\label{co:main}

We give the details of the comparison with ordinary jets. The two
limits which occur here have different purposes. At a small auxiliary
depth one can afford an error of higher order in the depth. The
resulting comparison of ranks will then be used at a \emph{fixed}
positive depth, where we need equality.

\subsection{Conventions and inputs}

Use the restriction, marking and section constructions of
Sections~\ref{geo:main}, \ref{fl:main} and \ref{eu:main}.
Proposition~\ref{geo:finite} transfers finite joins of strict
levels, their pairings with age and point flags, and the
local independence tests on the same tables of rows. We give
the model calculation for the divisor tables in
Section~\ref{co:replacement}.
All cuts in this section are in the dual convention. Write $|U|$
for length, $|U:V|=|U|-|U\cap V|$, and $f=-\deg$ for cost. A join
is the sum of subobjects, completed in rank distance for an infinite
family. The arithmetic inequality we need is
\begin{equation}\label{co:loss}
 \sum_v n_v\bigl(|U_v\cap V_v|-D_v|U\cap V|\bigr)
 \le f(U)+f(V)-f(U+V)-f(U\cap V).
\end{equation}
Here $U,V$ are rational cuts, $D_v$ are durations, $n_v$ are
normalized local degrees and the subscripts denote saturated
specialization. This is \cite[(6.34)--(6.35)]{OA}, applied to the
kernel of addition. In particular specialization divided by duration
is a contraction for rank distance. We use the inequality before
passing to the associated graded for the auxiliary axes. Upper
bounds for sums pass to that graded by
$\sum\operatorname{gr} U_i\subseteq\operatorname{gr}(\sum U_i)$.
We specify below how to transport the lower bounds.

Fix a colour. On a $g$-dimensional abelian variety $X$ with a
self-adjoint action of a totally real field of degree $g$, use
vertical and horizontal polarizations $L,H$. Put
\[
 \nu=e^t,\qquad A=\nu L,\qquad F_g(x)=x_+^g/g!,\qquad
 \chi(L)=L^g/g!=\kappa\prod_\tau L_\tau.
\]
Here $\kappa$ is the Euler characteristic of the reference
polarization. For powers of $X$ the product uses determinants.
We use additive notation for line bundles. Write $Y(P,y)$ for the
vertical packet of total order less than $ny$ at $P$, and $Z(P,z)$
for its ordinary horizontal counterpart of order less than $Kz$.
The inner scales $n,K$ are those of the respective constructions.
The vertical label includes the full inverse image under the
multiplication used in the restriction. On a finer colour $\rho$,
a horizontal label $P$ uses vertical label $\rho^{-1}P$. Thus at a
given place the two labels use the same local point. For a constant
translation of the matching, translate the horizontal line and
coordinates throughout. This adds a line in $\operatorname{Pic}^0$
and does not change the intersection numbers.

Let $\Delta(T)$ be the join of the matching rectangles
\begin{equation}\label{co:rect}
  Y(P,y)_{\le u}\otimes Z(P,z),\qquad
  \nu y+z+\lambda(t)u\le T(t),\qquad \lambda(t)\ge\nu,
\end{equation}
on subbands on which the inequality holds throughout. The subscript
means restriction to the age prefix ending at $u$. Thresholds and
prices are continuous. We work first with lengths divided by the
mass of the box and the multipliers of unused axes. The two axes
then have lengths $\chi(L),\chi(H)$. On a cell shrinking to a fixed
frequency $\nu$ we also use physical units, multiplying lengths
involving the vertical slot by $\nu^g$ and writing $Y_x$ for
$Y(P,x/\nu)$. Now the vertical length is $\chi(A)$ and the two
single point lengths are $F_g(x)$ and $F_g(z)$.

The single point, age and disjoint axis flags are used with their
product lengths. We need in addition the following consequence for
\emph{sums} on one vertical axis. Before forming auxiliary grades,
the length of a finite sum on any age interval is its ordinary
Taylor row rank at the remaining polarization, with the indicated
normalizations. To see the issue with intersecting the sum with an
age prefix, write $a=(h-u)_+$ for the age flag, $b=(t_0-u-\beta y)_+$
for one point flag, and $V$ for a join of other strict supports.
The joint rank data imply
\[
 \langle a+b,1_V\rangle
     =\langle a,1_V\rangle+\langle b,1_V\rangle .
\]
Indeed $a+b$ on the one point chart is the maximum of zero,
the two affine entries and their sum. The midpoint rule of
\cite[Chapter~6, (6.60)]{OA} identifies its transfer. In the
ordinary rows one calculates the equality age by age, where $a$
is scalar and the flag $b$ and the space $V$ admit an adapted
basis. Upper and lower age meshes differ for each flag by at most
the mesh times the whole coefficient rank. Each pairing uses only
two transferred flags. Superadditivity applied to the join and
meet of $a,b$, and supermodularity of $U\mapsto|V\cap U|$ on
each common level, now give equality almost everywhere on levels,
hence on the strict supports by right continuity. The defect of
distributivity of three subobjects is symmetric, by the dimension
formula. Thus the age prefix distributes over the join of the point
support with $V$. Iterate and let $\beta\to\infty$ with
$t_0/\beta$ fixed, then subtract two prefixes. This proves the
assertion for flat packets.

The same calculation tests vanishing to order $nd$ along a smooth
subvariety by taking the join over its points. Indeed, if the
first normal term is earlier by $\epsilon n$, one of its nonzero
coefficients vanishes to order $\epsilon n$ at all the test points.
On any of finitely many fixed charts these coefficients, after
clearing poles, have degree $O(n)$ in a fixed ample embedding
(the normal symmetric power has degree index $O(n)$). A finite
projection, the norm to projective space and a sufficiently large
fixed rectangular grid exclude this by univariate interpolation
with multiplicities in succession. Take $\epsilon$ down to zero.
In particular, for divisors without common components the
annihilator is obtained by dividing out the product of their
equations to the prescribed powers.

\subsection{An upper bound obtained by moving one coordinate at a time}

\begin{lemma}\label{co:upper}
Within the available depths,
\begin{equation}\label{co:cap}
 |\Delta(T)|\le
 \E_{t,u}\bigl[\nu^{-g}\chi(\nu L+H)F_g(T(t)-\lambda(t)u)\bigr].
\end{equation}
On a cell with age interval $[a,a+\ell]$ first quotient by
the prefix through $a$. For the auxiliary comparisons on this
cell measure age from its left endpoint. Thus a local budget
$h$ means $\nu y+z+\lambda(u-a)\le h$, or threshold
$\lambda a+h$ in the original coordinate. Let $J_h$ be the
join of these generators before taking the shrinking cell
limit, in physical units. The original tests \eqref{co:rect}
retain their original thresholds.
Suppose that $D_l$ are smooth divisors with no common
components, $b_l>4h$ and $A-\sum b_l D_l$ is ample. Quotient the
vertical axis by the join of the packets of physical depth $b_l$
along $D_l$. The image of $J_h$ has length at most
\begin{equation}\label{co:div}
 F_g(h)\,\chi\left(A+H-\sum_l(b_l-2h)D_l\right).
\end{equation}
Here the divisor classes belong to the same real multiplication
space. The first assertion applies also to two matrix polarizations
on a power of $X$.
\end{lemma}

\begin{proof}
Choose $g$ general pencils of very ample classes $B_i$, with
\[
 d=B_1\cdots B_g,\quad C_i=\prod_{j\ne i}B_j,\quad
 a_i=L\cdot C_i/d,\quad c_i=H\cdot C_i/d .
\]
On a suitable open set of the parameter space their map to
$(\mathbb P^1)^g$ has $d$ distinct branches. Holding all but the
$i$th coordinate fixed gives a smooth integral curve of class
$C_i$ with a degree $d$ map to the remaining line. These conditions
follow by Bertini and connectedness of ample complete intersections.
The last pencil has no base point on this curve. For a finite
target list choose the pencils general also at the targets, then
choose the new coordinate values successively in the open sets
for the finitely many mixed corners. Equivalently one can first
translate the charts by a torsion point to put all the targets
in the good open set.

Temporarily replace both polarizations by $BL,BH$, where $B=k^2$
and $k$ is the common power of two. Do not divide lengths by $B^g$
yet. Put $b=\inf\nu$, $c=\sup\nu$ on the current band. We record
the estimate used for a moving point $P'$ above a parameter of
height $R\to\infty$ on the $i$th curve. For a prefix packet
tensored with an ordinary rectangular jet in the pencil coordinates,
denote the resulting cut by $M$ and its slope measure of mass $|M|$
by $\mu_M$. For bounded depths,
\begin{equation}\label{co:slope}
 \limsup_R\int(-x/R-B(ca_i+c_i))_+\,d\mu_M(x)
        \ll (1+B(c-b))|M|.
\end{equation}
We explain which constants survive this limit. Heights for $L,H$
at any branch are respectively $a_iR+o(R),c_iR+o(R)$ by the
height comparison on a curve, obtained by bounding a degree zero
class between arbitrary positive and negative rational multiples
of an ample class. For vertical depth $r$ apply the jet cost bound
of Section~\ref{geo:main} at degree $nB$ and depth $r/B$. The
mean cost per rank divided by $R$ is at most $cBa_i+O(1)$.
Indeed the terms apart from the leading height are bounded before
division by a constant times
\[
 r\bigl(\widehat h_\Theta(P')+\log(eB/r)\bigr)
       +h_0 R_{F(P')}+O_{B,F}(1),
 \qquad R_E=[E:\Q]^{-1}\log|\Delta_E|,
\]
where $h_0$ is the age bound and $F$ contains all fixed data.
Only the field of the point is charged. In the different calculation
of \cite[(6.70)--(6.72)]{OA}, group the embeddings agreeing on
$F(P')$. At a fixed place adjoining the maximal unramified subfield
of the normal closure to this completion gives the entire relative
unramified part, by the residue fields. The remaining different is
computed by the derivative of a uniformizer polynomial. Transitivity
therefore subtracts the relative different from the charge for the
normal closure. The relative degree of the point is at most $d$.
A small integral linear combination of fixed projective coordinates
separates its conjugates and has height $O(R)+O_F(1)$. The
discriminant of its power basis gives $R_{F(P')}\le R_F+O_d(R+1)$
with constants in the coefficient of $R$ controlled by the chart
degrees. Locally one may first move the conjugates into an integral
affine chart by a projective unit matrix over an unramified extension,
then sum the pairwise logarithmic contacts by the product formula.

For the opposite inequality on every subcut $U$ of the vertical
packet choose a section of a fixed very ample $mL$ with simple zeros
on the curve away from the excluded fibres. At those zeros take the
join of the packets of depth $(B-D)/m$, where $D$ is fixed large
enough to interpolate the moving jet with $DL$. This join misses
the moving packet generically by multiplication by the indicated
power of the section. The same independence holds on age prefixes.
The total weighted contact of $P'$ with the zeros is
$ma_iR+o(R)$ by the divisor height on the curve. At contact depth
$l$ the packet lies in the join after reduction for duration at
least $b((B-D)/m-r-h_0)_+l$ by triangular contact. Consequently
\eqref{co:loss} gives $f(U)/R\ge (bBa_i-O(1))|U|-o(1)$
uniformly in $U$, since the comparison join is fixed and costs in
a fixed ambient bundle are bounded below. The slope polygon formula
and the preceding mean bound give the vertical part of
\eqref{co:slope}. For the horizontal rectangle remove the value
line at $P'$. Taylor coefficients of bounded normalized order cost
$O(R+1)$ per rank beyond that line. In local étale coordinates
the inverse Jacobian enters $O(j+1)$ times in order $j$, as follows
by expanding the formal inverse with trees having $j$ leaves and
at most $j-1$ nonlinear vertices. Pole degrees are thus $O(j+1)$,
with constants controlled by the chart degrees. This gives the
horizontal lower slope bound $-Bc_iR-O(R)-o(R)$, by mapping the
coefficient rows onto the packet. Tensor convolution proves
\eqref{co:slope}. All height limits here are taken with the chart
and finite data fixed. For real polarizations bracket by rational
classes with difference of size $\eta$ in the ample cone. This
adds $O(B\eta)$ to the bound and allows the constant term to
depend on $\eta$.

Here is the choice of high parameters used for these contacts.
In a normal field containing the fixed data, good centres $a$ and
bad values $D'$, take $t'=N+\beta$ with $N$ integral. For each
nonidentity automorphism $\sigma$ require
$a-\beta+\sigma\beta\notin\sigma D'$ for all centres. This excludes
only finitely many proper affine subspaces. Outside finitely many
rational primes, congruence to a centre now puts every conjugate
cover in its étale locus above that prime. Thus even the normal
closure of all branches is unramified there. At excluded finite
places impose congruences on $N$ to bound all contacts, and let
$N\to+\infty$. Each finite centre has total allowed contact
$R+o(R)$, on disjoint place sets for distinct centres. The zeros
used above can be chosen over good finite parameters, so the same
choice keeps all their omitted local heights bounded.

Fix a mesh $s>0$, a constant threshold $T$ and price $b$. Put
$D_i^*=ca_i+c_i$ and take
\[
 N_i=\left\lceil B(D_i^*+s)/s\right\rceil,\qquad
 e_i=\frac{s^2}{4(D_i^*+s)}.
\]
Then $N_i(s-e_i)\ge B(D_i^*+3s/4)$. At fixed mesh and on
a compact frequency interval, $e_i$ is bounded away from zero
independently of $B$ and the number of targets.
Use $N_i$ centres on coordinate $i$. Form \emph{one} final cut $J$
at all branches over all centre tuples, using vertical triangles
$u+y\le (T+10gs)/b$ and horizontal boxes of side $s$. Rational
outer approximations with arbitrarily small slack suffice.
Write $q(U)=|U:J|$. At stage $i$ the first $i$ parameters have
been replaced by centres and the others are from an original
target. Let $E_i$ be the supremum of $q(U)$ on rectangles with
prefix $u$, vertical depth $y$, horizontal sides $z_j$, subject to
\[
 b(u+y)+\sum_j z_j\le T+10is,\qquad z_j\le s\quad(j\le i).
\]
Then $E_g=0$. We claim that
\begin{equation}\label{co:recur}
 E_i\ll_s E_{i+1}+B^{-1}+c-b .
\end{equation}

Move coordinate $j=i+1$, writing $z=z_j$. At a high parameter
take all branches, on each replacing $z$ by $e_j$ and using
vertical threshold $u+y+(z+2s)/b$. Cover this triangle from
outside by $O_s(1)$ prefix rectangles of mesh $s/b$. At contact
$l$ with a centre, each resulting $M$ lies locally for duration
$(s-e_j)l$ in the corresponding centre packet with side $s$ and
vertical threshold raised by $2s/b$. This uses triangular contact
and the binomial expansion in just the moving ordinary variable.
An outer mesh again gives a cut $U'$ with $q(U')\ll_s E_{i+1}$
by the slack $10s$. At duration $D_v$ its local image modulo $J_v$
has length at most $D_vq(U')$ by inclusion of the specialization
of $U'\cap J$. Hence the excess intersection of $M$ with $J$ is
at least $D_v(q(M)-O_s(E_{i+1}))$. Apply \eqref{co:loss}, divide
by $R$ and use \eqref{co:slope} on the cost difference for
$M,M\cap J$. This gives, up to $o(1)$,
\[
 N_j(s-e_j)(q(M)-O_s(E_{i+1}))
 \le B(ca_j+c_j)q(M)+O_s(1+B(c-b)).
\]
The gap of at least $Bs/2$ pays for the error. The factor $N_j$
has disappeared after division, so repeating the estimate does
not multiply the preceding error by the number of centres.

To return to the target choose $d_0=z+s$ and $m_0 e_j>d_0$ with
$m_0$ minimal. At a fixed sufficiently large completely split
prime choose $m_0$ high parameters at mutual contact $l_0$ and the
same contact with the target. Choose distinct nonzero next digits
and keep $l_0$ fixed while the heights grow. Each extension of the
place sees a branch near the target for every parameter. On duration
$d_0l_0$ the vertical inclusion holds. In the horizontal variable
divide the parameter difference by an element of valuation $l_0$
in logarithmic units. The resulting centres have unit differences.
Hermite interpolation at depth $Ke_j$ has an integral left inverse
on polynomials of degree below $Kd_0$ by the Chinese remainder
theorem. Higher terms acquire valuation at least $Kd_0l_0$.
Recovering the original coefficients below $Kz$ loses at most
$Kzl_0$, so the prefix of duration $(d_0-z)l_0$ suffices.
The local image of the target modulo $J$ there is bounded by
$d_0l_0$ times the sum of the preceding bounds over $m_0d$ branches.
Apply \eqref{co:loss} to the fixed target and $J$, then let
$l_0\to\infty$. The weight of the chosen place is unchanged on
summing over its extensions. Since $m_0$ and $d_0/(d_0-z)$ are
bounded in terms of the mesh and fixed geometry, this proves
\eqref{co:recur}.

Cover a horizontal simplex with a mesh adding at most $s$ to
the threshold. For $M_0$ original rectangles use the $B^g$ lifts
of each label, pairing each lift with itself. The transpose of
horizontal pullback under $[k]$ maps the jet at every lift onto
the desired jet, since $[k]$ is étale in characteristic zero.
Divide by $B^g$ just once, on the vertical side. Counting the
$d\prod_i N_i$ branches in $J$ gives the bound
\[
 \frac{d\prod_i(ca_i+c_i+s+s/B)}{b^g}
 \E_u F_g(T+(10g+1)s-bu)+O_s(M_0(B^{-1}+c-b)).
\]
For varying prices partition ages as well. For prefix endpoints
in $[u_0,u_1]$ use $\sup T-(\inf\lambda-b)u_0$ and truncate all
triangles at $u_1$. Use the same centres for all age intervals.
The union at age $u$ costs at most the budget
$\sup T-\inf\lambda\,u+(\inf\lambda-b)(u_1-u_0)+(10g+1)s$,
by the joint age and depth flags. First let $B\to\infty$, then
refine frequency, rational approximations and age, then let
$s\downarrow0$. The bound for each fixed original list has factor
$d\prod_i(\nu a_i+c_i)$ in the numerator. Take $B_i/m_i$
tending to the $i$th coordinate ray. Polarizing $\chi$ gives
$d/\prod_i m_i\to\kappa$ and
$m_i(\nu a_i+c_i)\to(\nu L+H)_i$. For two matrix forms use
simultaneous diagonalization by congruence at each real place
and approximate the resulting rays by ample rational classes.
Taking the supremum over finite lists proves \eqref{co:cap}.

For \eqref{co:div} take an age interval $[a,a+\ell]$ with
$\ell>0$. Include in $J$ the entire prefix through $a$. Use auxiliary pencils
general relative to the pulled back divisors $[k]^*D_l$.
Their intersections with the moving curves are simple, disjoint
and over étale parameters. This follows by choosing general
hyperplanes successively, also through the finitely prescribed
targets when checking nonemptiness of the separate open conditions.
Targets lying on a removed divisor already vanish in the quotient.
For the finitely many curves in the recursion add to $J$ just
the vertical packets at these intersection points, through
$a+\ell$, tensored with the full horizontal axis. Choose the
free centre parameters away from the intersection parameters.
After excluding finitely many primes, contacts for free centres
and for the added columns are disjoint on each curve. In this
way \eqref{co:loss} is applied to a fixed rational cut throughout
the height limit. The full divisor quotient is taken afterwards.
At contact $l'$ with one of its intersection points the entire
moving rectangle maps into the removed column for duration at
least $(b_l-2h)l'$ in sufficiently small cells with sufficiently
small mesh. Indeed the available vertical depth is $b_l$ in
physical units, the test uses at most $h$ plus the mesh errors,
and only the length of the current age interval is spent, by
quotienting the earlier prefix. The sum of contacts for that
divisor is $B(D_l\cdot C_i/d)R+o(R)$ by its height on the curve.
Thus one can subtract
$\sum_l(b_l-2h)D_l\cdot C_i/d$ from $D_i^*$ in the centre count.
The result stays positive by ampleness of $A-\sum_l b_lD_l$.
The same $e_i$ works since shortening the count in this way
only increases the admissible upper bound on $e_i$.
The extra intersection columns belong to the prescribed quotient
kernel. For each fixed $k$ the divisor cut is the join on the
whole inverse image by the finite detection argument above and
étale pullback. The same finite tests on the original variety
approximate its rank after division by $B^g$, since pushforward
under $[k]$ has rank $B^g$ and a fixed change of generic frame
costs only bounded order at each point at fixed $k$. Take this
comparison after projecting the horizontal factor back.
Normalizing an error on the whole prefix by the mass of the
age interval costs a factor of at most $(a+\ell)/\ell$.
Keep $\ell$ fixed while sending $B$ to infinity and refining
the frequency subdivision inside the cell. The error in
\eqref{co:recur} then disappears before $\ell$ tends to zero.
The preceding count and polarization give \eqref{co:div}.
\end{proof}

\subsection{The part of a single point lying in the matching cut}

Write $P_Q(S)$ for the cut \eqref{co:rect} at one fixed label
$Q$, and write $F=F_g$. We will need the following inequality on
the \emph{whole} prefix, before taking age grades.
\begin{lemma}\label{co:tangent}
For $S\ge T$, within the single point interpolation margins,
\[
 |P_Q(S)\cap\Delta(T)|\ \ge\
 \E_{t,u}\left[\nu^{-g}
 \int_0^{(T-\lambda u)_+} F'(r)F(S-\lambda u-r)\,dr\right].
\]
In physical units on a shrinking cell the lower bound at
local budgets $d$ and $h<d$ is $F(h)(F(d)+O_d(h))$.
Here $S=\lambda a+d$ and $T=\lambda a+h$ on the age interval
$[a,a+\ell]$. We take the cell limit at fixed $d,h$ before
letting $h$ decrease.
\end{lemma}
\begin{proof}
First suppose $S-T$ constant. Put $s=(S-\lambda u)_+$,
$C(a)=\E[\nu^{-g}F(s-a)]$, and write $\Delta_a=\Delta(S-a)$.
Temporarily take the ordinary line to be $H'=RD$, where
$D=mD_0$ for a fixed very ample $D_0$ and $R>2\sup S_+$ is fixed.
For any ordinary subspace $K_0$ of sections write $r_W(K_0)$ for
the rank of the projection of $W$ onto the vertical factor tensored
with $K_0^\vee$. Dimensions of ordinary spaces are divided by $K^g$.
Then
\[
 C(a)\dim K_0\le r_{\Delta_a}(K_0),\qquad
 |\Delta_a|\le C(a)\chi(H')+O(m^{g-1}).
\]
The second bound is Lemma~\ref{co:upper}. For the first, span the
ordinary dual by jets of depth $\epsilon$ at finitely many points.
One may use all branches of a general projection defined by a
sufficiently high multiple of $H'$. In fact for a projection defined
by $D$ with fibre $\Sigma$ over $[1:0:\cdots:0]$ and defining
sections $f_0,\ldots,f_g$, choose sections $u_i$ of $eD$ giving
a basis of values on the fibre. The rows dual to
\begin{equation}\label{co:basis}
 u_i f_0^{KR-e-|\alpha|}\prod_{j=1}^g f_j^{\alpha_j},
 \qquad |\alpha|\le KR-e ,
\end{equation}
read arbitrary jets of normalized depth $<R$ on all branches,
by successive total degrees in $f_j/f_0$. These sections are
independent by invertibility of the branch matrix over the formal
neighbourhood. Their normalized number tends to
$\#\Sigma\,F(R)=\chi(H')$. This proves the spanning claim up to
arbitrarily small rank. For each point added, quotient out the
entire vertical column over the earlier projected ordinary packets.
The gain in rank is at least $C(a+\epsilon)$ times the increment
of horizontal rank. Let $\epsilon\downarrow0$.

Put $N=\#\Sigma=g!\chi(D)$. For any subset $I\subset\Sigma$ write
$B_I(b)=\bigoplus_{Q\in I} Z(Q,b)$, $K_I(b)=B_I(b)^\perp$,
$P_I=\bigoplus_{Q\in I}P_Q(S)$. Uniformly for subsets $I$, at
fixed $0\le a,b\le\sup S_+$ we have
\begin{align}
 r_{\Delta_a}(K_I(b))&= C(a)\dim K_I(b)+o(N),\label{co:subtable}\\
 r_{\Delta_a+P_I}(K_I(a))&= C(a)\dim K_I(a)+o(N).\nonumber
\end{align}
To prove the upper bounds, start with a multiplication subspace
in $K_I(b)$ defined by a section of width $a'D$ vanishing to depth
$b$ on $I$. Its transpose sends the large cone into the smaller
one of the same threshold, and for $b=a$ also sends the added
single point cuts there. Thus the excess over $C(a)$ times
dimension is $O(m^{g-1})$ for $R-a'$ bounded away from zero.
The excess is subadditive on sums, since $r_W$ is submodular by
compatibility of restrictions on intersections, and the lower
bound holds on every intersection.

For $I=\Sigma$, round $b$ up to a multiple $b'$ of a small rational
mesh $\epsilon$. Use the monomials in $f_1,\ldots,f_g$ with
exponents $K\alpha_i$, $\alpha_i\in\epsilon\Z_{\ge0}$ and
$\sum\alpha_i=b'$. Their spaces contain all terms in
\eqref{co:basis} of normalized degree at least $b'+g\epsilon$.
The remaining codimension inside $K_\Sigma(b)$ is at most
$N(F(b'+g\epsilon)-F(b))$ in the length limit. For general $I$
one more multiplier suffices. Choose $b<a'<R-b$ and at a fixed
divisible level use \eqref{co:basis} to vanish to depth $b$ on
$I$ and be a unit at the other points. Take powers of this section.
The remaining width $R-a'$ supplies arbitrary depth $b$ jets
on the complement, so the additional space together with
$K_\Sigma(b)$ spans $K_I(b)$. The total error is
$O(\epsilon N)+O_\epsilon(m^{g-1})$. This proves
\eqref{co:subtable}.

Let $d_a(b)=|\Delta_a\cap(V\otimes B_I(b))|$, where $V$ is the
vertical axis, and let $l(a)=|P_I\cap\Delta_a|$. We have
$d_a(b)=\#I\, C(a)F(b)+o(N)$ and
$|P_I:\Delta_b+V\otimes B_I(b)|=o(N)$. For $a<b$ the modular
law in the quotient by $\Delta_b$ gives
\[
 l(a)-l(b)\le d_a(b)-d_b(b)+o(N).
\]
Sum over a fixed partition, then refine. The total change from
zero to $\sup S_+$ is
$\#I\,\E[\nu^{-g}F_{2g}(s)]$, precisely
$\#I\int F(b)(-dC(b))$. Thus the upper sums on either side
of any fixed partition point are sharp up to $o(N)$. At
$a=S-T$ this gives $l(a)$ equal to $\#I$ times the claimed
integral plus $o(N)$.

Return to the original horizontal width. For each $Q\in I$
multiply by a section of the difference of the lines which is
a unit at $Q$ and vanishes to depth $\sup S_+$ at the other
points, using \eqref{co:basis} within part of $RD$. The transpose
reads just the $Q$ summand, preserving its flags, and sends
$\Delta_a$ into the required cone. The direct sum of these
projections is injective on $P_I$. Take $I$ to consist of the
points with a deficit in the claimed inequality. The sum of
positive deficits on the full fibre is consequently $o(N)$,
uniformly in the fibre.

Finally fix the required $Q$ and a projection defined by $D_0$
of degree $d$ étale over its image. Decrease both thresholds by
$\xi>0$. Take $m$ so large that the mean deficit is less than
$\epsilon/d$. Fix rational inner approximations to the original
cone and the single point cut within rank $\epsilon$, the latter
containing a finite outer mesh for the cut with threshold reduced
by $\xi/3$. At a good split place perturb each affine coordinate
of the image of $Q$ to $m$ distinct values at contact at least
$L_0$. Their grid is a fibre for $mD_0$, by taking products of
the $m$ linear factors separately in each coordinate and the
$m$th power of the homogenizing variable. At every extension of
the place at least $N/d$ branches lie near $Q$, so one has deficit
at most $\epsilon$ there. The choice can depend on the extension.
Its single point cut with the smaller threshold specializes into
the fixed outer mesh for duration $c_0\xi L_0$ with $c_0>0$.
Indeed one can spend $\xi/4$ on each of the horizontal and
vertical contacts. For the latter write the budget as a union of
triangles on prefixes ending at $u_0$, using
$\nu(u+y)\le S-\xi-z-(\lambda-\nu)u_0$ for $u\le u_0$.
This is why $\lambda\ge\nu$ suffices. Absorb the mesh errors
in the unused slack. The age and point flags at one label specialize
with their prescribed lengths. The two fixed rational cuts
therefore have the required reduced intersection up to
$O(\epsilon)$ times duration. Apply \eqref{co:loss} to those
fixed cuts and let $L_0\to\infty$, then $\epsilon,\xi\downarrow0$.
For variable differences use the supremum of $S-T$ on each
subband and refine. On an age interval $[a,a+\ell]$ take the
quotient by the full earlier prefix, with the generators of this
interval. The same argument applies at fixed $\ell>0$, taking
the approximation errors to zero before shrinking the interval.
\end{proof}

\subsection{Comparison with two ordinary axes}\label{co:replacement}

\begin{proposition}\label{co:ordinary}
In the shrinking cell limit, any fixed finite expression in small
point packets on a vertical axis and cuts or matrices on additional
ordinary factors has the same relative rank after replacing the
vertical axis by the ordinary axis of polarization $A$, with
depths multiplied by $\nu$. Here expressions use sums, intersections,
images and inverse images on the ordinary factors. It suffices that
the single point depths be strictly available on a neighbourhood
of $A/3$. At a retained odd good prime the assertion holds for the
specialized packets with unramified labels, on each fixed duration.
In this assertion ordinary matrices must act integrally on the
intervals in question. Tensoring uses exact maps on all interval
cuts, as in \cite[lines 31488--31490, 32341--32347]{OA}.
\end{proposition}

\begin{proof}
Use physical units and an auxiliary ordinary axis of the same
polarization $A=(A_i)$. Write $J_h$ for the small matching cut
of Lemma~\ref{co:upper}. We construct a subcut killed by three
different quotients.

\smallskip\noindent
\emph{Coordinate flags.}
Fix $0<\eta<1/4$. For each $i$ split $\beta_i=(1-\eta)A_i$
into an even number of equal pieces $b_{il}<\min_j A_j/4$,
half red and half blue. Choose very ample $B_{i,M}$ with
$B_{i,M}/M$ tending to the $i$th ray. Choose general pencils
with distinct smooth members $D_i(p)$ avoiding all prescribed
points. Every finite grid used below has étale corners, with
$D_M=\prod_i B_{i,M}$ branches at each corner and
$D_M/M^g\to\kappa$. One can use a countable list of parameters
by imposing the first $M$ finite conditions at stage $M$.

In the limit $M\to\infty$ put $W_i(p,x)$ equal to the vertical
divisor cut of depth $x/M$ on $D_i(p)$. A list of distinct
parameters on axis $i$ with depths adding to $A_i$ decomposes
the space, with proportions $x/A_i$. Indeed below the endpoint
the dimension follows by subtracting the divisors, since
$\chi(A-xB_{i,M}/M)$ tends to an affine function of $x$.
At the endpoint use continuity. For lists on several axes with
sums $X_i\le A_i$ the join has length at most
\[
 \chi(A)\left(1-\prod_i(1-X_i/A_i)\right).
\]
Thus for two decompositions each pairwise intersection has at
least the product proportion. Summing forces equality, so the
projections commute. Apply the same inequality to the complementary
lists to see that every joint cell has product proportion.
Nested depths can use a common second parameter with complementary
depth for the projection kernel.

We justify this calculation also after grading the other axes.
An independent table of point or subvariety conditions can be
completed up to arbitrary relative error by independent small
point packets. Indeed, if the remaining space has normalized
dimension $\ge\delta$, choose $a>0$ with
$\chi(A)-\chi((1-a)A)<\delta/2$. At some divisible level a
nonzero section of $(1-a)A$ in that level satisfies the old
vanishing conditions, by multiplying first into the original
line by a section which is a unit at the tested generic points.
Choose a new point where this section of the smaller line is
nonzero. Its powers times sections of $aA$ interpolate a fixed
positive small depth there. Repeat, using the same new points
for finitely many alternative tables of equal length by avoiding
the union of the zero loci. Work on a slightly smaller rational
polarization first. With the desired precision fixed, the rank
increment is bounded below, so this process terminates. The
resulting decomposition in a rank limit commutes with the
other axis arrows, hence with solutions of their equations
and their projections. It preserves independence upon grading,
also modulo a shared subcut by first splitting that subcut.

For members of one pencil the shared base locus requires care.
Write $D=B_{i,M}$, $Z$ for its smooth base locus and
$q=nd$ for the total prescribed order, $d=X_i/M$.
Add the cut for $\mathcal I_Z^q$ to every member. The finite
detection argument above applies also to this cut. Indeed
$\mathcal I_Z^k/\mathcal I_Z^{k+1}\simeq
\mathcal O_Z(-kD)^{\oplus(k+1)}$ since the two pencil sections
form a regular sequence along $Z$. A nonzero component of
the first surviving normal term belongs to
$\mathcal O_Z(nA-kD)$, so for $k\le q$ the same degree bound
and detecting grid work for every component. After removing
the equations with total multiplicity $r$ for a sublist, the
annihilator is the product of those equations times
$H^0((nA-rD)\otimes\mathcal I_Z^{q-r})$. The two generator
resolution of the ideal power gives its dimension as
\[
 (q-r+1)h^0(nA-qD)-(q-r)h^0(nA-(q+1)D).
\]
Indeed the relations are the adjacent syzygies of the monomials
and the two twists have vanishing higher cohomology for large $n$.
The formula is affine in $r$, so the enlarged cuts are independent
modulo the common base cut. The latter has length
$\chi(A)-\chi(A-dD)-d\,\partial_D\chi(A-dD)=o_M(1)$.
For dimension one it is zero. Thus taking the grades of the
whole divisor cuts gives the asserted decompositions. The upper
bound on several axes uses only inclusion into the grade of
the sum.

At a corner $\mathbf p$, the sum of the vertical packets of depth
$s/M$ over all branches has length tending to $\kappa F(s)$ for
$s<\min_i A_i$. Indeed the residual line after removing
$(s/M)\sum_i B_{i,M}$ is ample. Monomials in the pencil sections
with complementary powers of unit sections and freely specified
branch values give the simultaneous jets by leading terms.
Independence survives grading by the preceding completion.
When $\sum x_i\ge s$ this sum is contained in
$\sum_i W_i(p_i,x_i)$ by multiplication of the divisor equations.
The same inclusion after grading follows since the latter sum
has reached its upper bound. Intersect over these conditions in
the product grid. The resulting simplex has precisely length
$\kappa F(s)$, so it is the sum over the branches.

\smallskip\noindent
\emph{A polynomial calculation.}
On the ordinary horizontal axis use products of binary forms
of normalized degrees $C_i/M$ in the pencils, multiplied by a
residual section nonzero at the chosen corners. First take
$C_i<A_i$, then approach equality. Transpose the inclusion,
and multiply the resulting horizontal lengths by $M^g$.
A horizontal jet of depth $y/M$ at each branch maps onto the
parameter jet of depth $y$ in the rescaled box. Thus the projected
$J_{s/M}$ contains the join $G(s)$ of all
\[
 \bigcap_i W_i(p_i,x_i)\ \otimes\ \bigotimes_i Z_i(p_i,z_i),
 \qquad \sum_i(x_i+z_i)\le s,
\]
where $Z_i$ are ordinary univariate flags. We first project and
only then use the vertical rank limit, so the rescaled horizontal
space is bounded. Using arbitrary positive horizontal widths
in Lemma~\ref{co:upper} gives $|G(s)|\le\kappa F(s)\prod_i(A_i+C_i)$.

For clarity we give the calculation of a common kernel in this
box. In a space $E$ invariant under all decompositions of an
unused axis with width $A_i=a$, its flag of depth $x$ has relative
length $x/a$. Compare two labels at equal depth using one common
complement, then replace one label by two with the same total
depth to get additivity. This argument also works on invariant
quotients. For an ordinary width $c$ let $G_1(t;E)$ be the
one-coordinate join at budget $t\le\min(a,c)$. Then
\begin{equation}\label{co:univar}
 a|G_1(t;E)|/|E|\ge (a+c)t-t^2.
\end{equation}
At $c=t$ take $n$ distinct labels with depths $a/n,t-a/n$
and let $n\to\infty$. Raising $c$ by $\delta$ adds at least
$(t-\delta)\delta$ in these units. To see this, shorten by $\delta$
at a fresh label outside a finite approximation to the old join.
The old packets lift, and the kernel contains the rectangle
at the fresh label. Subdivide to see also that the excess over
$(a+c)t$ is nondecreasing in $c$. Iterating \eqref{co:univar}
on successive grades of the previous budget flag gives the
lower bound $\kappa F(s)\prod_i(A_i+C_i)-O(s^{g+1})$.
Indeed a previous cumulative length $R(t)$ contributes at least
$\int_0^s (a+c-2(s-t))R(t)\,dt/a$ by summation by parts.
The unused projections preserve every earlier generator, so
each grade lifts to the joint join.

For the full vertical space $V$ put
$d_c(t)=a|G_1(t;V)|/|V|-(a+c)t$. For $g>1$ fill every other
ordinary axis by independent packets of depth at most $\delta$.
For each resulting tuple grade by the other vertical flags and
spend the remaining budget on axis $i$. The horizontal packets
are independent, and the remaining flags give their product
proportions. Let $\delta\downarrow0$, divide the upper bound for
$G(S)$ by the product of the other horizontal widths and let
those widths tend to infinity. This gives
$\int_0^S d_c(t)(S-t)^{g-2}\,dt\le0$ for $S<\min_j A_j$, $S<c$.
For $g=1$ one has $d_c(t)\le0$ directly. Since $d_c(t)\ge-t^2$
and increases with $c$, it has a finite limit almost everywhere.

At a parameter $p$ intersect the one-coordinate join at $t$ with
the triangle at $p$ of budget $b_0$, where $t<b_0<\min(a,c,\min_j A_j)$.
Its length in units $|V|/a$ is at least
$b_0t-t^2/2-\epsilon$ outside finitely many parameters.
Indeed choose a partition from $t$ to $b_0$ at points of finite
limit, first approximating the endpoints from below. At large
ordinary width $c'$ shorten by $b_0-j$ at $p$ for a pair of
successive partition points $j<l$. Exclude the labels needed
to approximate the shorter join at $l$. The image of the quotient
of the two joins has length at least the difference of the
shorter lengths up to arbitrary error. The kernel has length at
most $(l-j)(b_0-j)+o(1)$ by cancellation of the limits of $d_c$.
It contains the increment of the intersection in question.
Summing and subtracting from $b_0^2/2$ proves the bound.
Shortening at a different parameter back to $c$ is injective
on this triangle. A mesh of size $s^2$ gives error $O(s^2)$
simultaneously on $0\le t\le s$.

Now take $C_i=A_i$, selecting such parameters for each $b_{il}$.
Shorten each selected parameter on either its vertical or its
horizontal side by $b_{il}$. The triangle just obtained is
killed either way. Extend its flag with the remaining coordinates
at the remaining budget, avoiding the selected labels. Add
these contributions in order of $i$, first shortening all earlier
horizontal coordinates to kill their contributions. The increment
is at least
\[
 \kappa F(s)\,\beta_i\prod_{j<i}(2A_j-\beta_j)
                         \prod_{j>i}2A_j-O_\eta(s^{g+1})
\]
by the integration proving \eqref{co:univar} and the direct sum
of the selected vertical packets. The main terms telescope.
Under each allocation the image has length at least
$\kappa F(s)\prod_i(2A_i-\beta_i)-O_\eta(s^{g+1})$ by the same
lower bound in the remaining widths. Unused labels still obey
the flag rules by completing each decomposition with the removed
packets.

\smallskip\noindent
\emph{Lifting the kernel.}
Use only the three allocations assigning everything to the
vertical axis, everything to the horizontal axis, or red to
vertical and blue to horizontal. Write $q_\alpha$ for the
corresponding quotients on the actual axes by divisors with
weights $b_{il}/M$. For $h=s/M$, \eqref{co:div} gives
\[
 |q_\alpha J_h|/F(h)\le \chi((1+\eta)A)+O_\eta(s)+o_M(1).
\]
For a horizontal quotient use the transpose of multiplication
by the divisor equations first. The shortened box projection
factors through the actual quotient because the horizontal polynomials
are divisible by the specified factors, and one may quotient by
the actual vertical cut in the compressed space before taking
the limit. Its limiting length there is the one computed from
the flags. The box image lower bound therefore shows that the
kernel of the composite on $J_h$ exceeds $\ker(q_\alpha|_{J_h})$
by at most $(O_\eta(s)+o_M(1))F(h)$. Pull back the common box
kernel, then intersect with the three actual kernels. Each
intersection costs at most this excess. Thus the actual common
kernel $K_0$ satisfies
\begin{equation}\label{co:kernel}
 |K_0|/F(h)\ge\chi(2A)-\chi((1+\eta)A)-O_\eta(s)-o_M(1).
\end{equation}
All selections in the rank limit involve only finitely many
labels for each precision and can be realized at sufficiently
large finite $M$.

\smallskip\noindent
\emph{Two projections.}
Fix $\theta,\epsilon>0$ small and $w=(1-\theta)h$.
Choose a finite list away from the divisors whose packets of
depth at most $\theta h$ fill either axis up to $\epsilon$.
After the full shortening on one side, the remaining polarization
tends to $\eta A$, hence supports depth $w$ at each of these
points. The simultaneous completion argument above gives one
further quotient on this side of length between $F(w)$ and
$F(w)+\epsilon F(h)$, injective separately on each such packet
of depth $w$. Do this on both sides and call the quotients
$V_*,H_*$. We have projections
\[
 V\otimes H_*\ \xleftarrow{p_1}\ J_h\
                   \xrightarrow{p_2}\ V_*\otimes H_{\mathrm{ord}}.
\]
Both images have length at least $(\chi(A)-\epsilon)F(w)$ by
using the small packets on the free side and the corresponding
$w$ packets on the shortened side. For a dependent list quotient
by the entire column over previous packets first, so that only
rank increments are counted. By \eqref{co:kernel} and the upper
bound for $J_h$, each kernel contains $K_0$ with excess divided
by $F(h)$ at most
\[
 \chi((1+\eta)A)-\chi(A)(1-\theta)^g+
 O(\epsilon)+O_\eta(s)+o_M(1).
\]

At a prescribed point $P$ of physical depth $d_0$, the equal
division leaves at least $A/3$ on each side. Hence the rectangle
$Y_{d_0}\otimes Z(P,d_0)$ maps injectively under that quotient,
since the removed equations are units at $P$. By
Lemma~\ref{co:tangent} the intersection of $J_h$ with the
single point triangle of depth $d_0$ consequently misses $K_0$
and has length at least $F(h)(F(d_0)+O_{d_0}(h))$.
Both inverse images of the point conditions in the two targets
contain this intersection and $K_0$. Their lengths exceed the
respective kernel lengths by at most
$F(d_0)(F(w)+\epsilon F(h))$. Divide by $F(h)$, take
$\eta,\theta,\epsilon$ small, then $s$ small and finally $M$
large. In the resulting bounded rank limit the two projections
are surjective with the same kernel and the two inverse images
agree. Exact external tensor product with a fixed ordinary factor
preserves all these comparisons. Each extra quotient factor has
length tending to one after normalization, proving the assertion
for finite expressions.

Here are the details concerning changes of category. In a grading
use the grade of $J_h$ and of the single point intersection.
The latter is still contained in the two graded packets, and
the graded $J_h$ contains the graded matching rectangles.
Upper bounds modulo columns persist by the inclusion for sums
at the beginning of the section. In the ordinary factor all
operations commute with this grading. For a specified prime
choose the auxiliary divisors, fibres and independent completions
also on the geometric special fibre, then lift in an unramified
extension. This is possible by the same finite open conditions
and the point selection at each step of completion. We spell out the local argument since distinct labels can
coalesce at the place in question.

\smallskip\noindent
\emph{Saturation of a whole divisor condition.}
Write $U$ for the join of the divisor conditions with orders
$b_l$ and $L'=L-\sum b_l D_l$. Require the members to have
no common component on either fibre and to avoid also the
reductions of the tested points. Work with strict ample
margins and rational data first. The annihilator of $U$ is
multiplication by the product of the prescribed powers of
the equations, on the sections of the remaining line.
These sections commute with base change, and the multiplication
has the same rank on both fibres. At each additional point the multiplier is a unit. More
explicitly, write $M$ for this multiplication matrix on the
remaining sections and $J$ for the entire Taylor matrix at the
additional points. Constancy of rank for $M$ and surjectivity
of $JM$ on the special fibre give a left inverse $L_0$ of $M$
and a right inverse of $JM$ over the local ring, by their unit
minors. Both identities survive arbitrary reduction. In
particular $\ker M^\vee=\operatorname{im}(1-ML_0)^\vee$, and
$J^\vee$ is injective with image disjoint from that kernel:
apply $M^\vee$ to a row in the intersection. This calculation
works over each thickening with the same inverses. For several alternative
tables of equal total length use a common supplementary list:
at each step of Section~\ref{geo:complement} choose one section
for each table on each fibre, take a common multiple of the
levels, and avoid the union of the zero sets. This uses only
finitely many conditions. For the common base locus of a pencil
the two-generator resolution above computes the ranks on both
fibres. Split its cut $K$ first, then in the quotient split
the sum of the enlarged cuts. This gives the direct sum modulo
$K$ used in the grading argument.

Here are details of the passage through the arithmetic restriction.
Give all the orders the factor $(1-u/H)_+$ with a common large
intercept $H$. At the endpoints of a fixed age mesh the preceding
model argument applies again: decreasing the divisor orders
and the point orders preserves the surjections, by multiplication
by the omitted powers at the points. The columns for the
annihilators are products of fixed equations with ordinary
section bases. Select columns of a unit minor spanning the
saturated model module, of logarithmic size $O(n)$ at fixed
data. In the resolution for a pencil do this after taking the
sum of the monomial images. There is no need for a bound on
the number of columns before this selection. One may use
separate unit minors at each of finitely many places and
combine them by the Chinese remainder theorem. On each nested
chain of free saturated modules over a discrete valuation ring
choose bases adapted to that chain. Here the computation
is first made at scalar width large enough to pay the fixed
matrix shifts and make both boxes active. On each coefficient
component in (6.68) of \cite{OA} the unit minor gives a
splitting at every thickness. Reduction of the generic kernel
is contained in the local kernel, and the two have equal
length. The adapted bases are used only to compute this local
kernel. No global height bound for their inverses is needed.
For each fixed intercept one returns to the requested slot by
a radix at a different prime \cite[lines 37445--37457]{OA}.
In a comparison of two
chains the graded intersection embeds in the intersection of the
grades. The latter lengths add to the length of the reduction
of the generic intersection, by the saturated sum just checked.
Thus the lower bound given by this reduction is exact. This
argument needs no simultaneous splitting of different chains.

For the transfer use finite detecting lists on the divisor as
in Section~\ref{geo:transfer}, shrinking the orders by an
arbitrarily small amount. At every fixed duration $D$ the
rank error $\epsilon$ costs at most $D\epsilon$ in length
under saturated specialization. Use the entire finite join as
one strict support in \cite[lines 37201--37207]{OA}. More
explicitly, for a support $U_1$ of a nonnegative flag $f_1$,
an earlier join $V$ and a common cut $K\subset U_1\cap V$,
the assertion modulo $K$ is tested by
\[
 J_v(V,R_v(N f_1))=J_v(K,R_v(N f_1)),\qquad N>0.
\]
Here $R_v$ is specialization of a flag and $J_v$ its intersection
length with a reduced cut, as in (6.46) of \cite{OA}.
The equality follows from the model calculation on the first
side. Both charges transfer on the finite joins. Pass to the
detecting limit at fixed $N$, then let $N\to\infty$ on any
fixed duration prefix: the strict level at $D/N$ exhausts
$U_1$. For independence take $K=0$. The mesh error tends to
zero by nesting. This proves the assertion for the sloped
supports, using the saturation of the full join throughout.

Finally restrict to the desired finite age prefix and let
$H\to\infty$. The specialized generic intersections lie in
the corresponding local intersections. For $K$ and a completing
list the lower bounds add to the full prefix length in the
limit, so every intersection with that prefix has exactly its
prescribed length. The same squeeze works modulo $K$ and
then on differences of two prefixes. At fixed $M,s,h$ take the
errors smaller than any prescribed multiple of $F(h)$ before
taking the next limit. This verifies the local use of the
tables by Lemma~\ref{geo:compare} and Proposition~\ref{geo:finite}.

Specialize the \emph{generic} common kernel and single point
intersection. The former still maps to zero in all three
quotients because the sum of the two column kernels specializes
exactly, by the external tensor product of their saturated
sequences. The latter is still disjoint from it by the separate
single point independence in the split quotient. The two
image lower bounds follow from the locally independent
completions. Repeating the comparison with lengths divided
by duration proves the local assertion. This argument needs
no independence of the reductions of arbitrary original labels
and no local rank assertion for the compression matrix.
\end{proof}

\subsection{A joint law at fixed depth}

\begin{proposition}\label{co:law}
On disjoint pairs indexed by $i$, use one matching per pair.
For each pair choose $r_i>0$ strictly within the range of
Proposition~\ref{co:ordinary}, small enough that
\[
 A_i\boxtimes H_i-(r_i+\epsilon_i)\mu_i^*B_i
 \quad\text{is ample},\qquad
 \mu_i(x,y)=y-\phi_i(x)
\]
with $B_i$ very ample, $\epsilon_i>0$ and
$\phi_i(x)=x+\tau_i$ after identifying the two factors and
reflecting the horizontal variable if necessary.
Here $A_i=\nu L_i$ denotes the whole physical polarization of
pair $i$. Let $0\le T_i^+<r_i$. Conditional on $(t,u)$, use
independent variables $n_i$ with
\begin{equation}\label{co:cdf}
 \Pr(n_i\le x\mid t,u)
   =\frac{\chi(A_i+H_i)}{\chi(A_i)\chi(H_i)}F_{g_i}(x)
 \qquad(0\le x\le r_i),
\end{equation}
and the remaining mass at infinity. Relative lengths of finite
joins and meets of the cuts \eqref{co:rect}, subbands and age
prefixes are probabilities with the cone tests replaced by
$n_i+\lambda_i u\le T_i$. Each such expression is generated
by simultaneous rectangles in the union of its conjunctive
clauses. These assertions hold also on age grades and after
specialization at a retained odd good prime, with lengths divided by
duration.
\end{proposition}

\begin{proof}
Shrink a cell to $(t,u)$ and consider one pair. Take $B'$ rational
strictly below $A+H$, with $\chi(B')$ arbitrarily close to
$\chi(A+H)$. On an étale fibre of a projection by $mB'$ take
all $N=g!m^g\chi(B')$ points. Put $s=1/m$.
The ordinary rectangles with depths $s,r-s$ at the matched
pairs are independent. Indeed the sections map onto the jets
normal to the graph up to order $nr$ at common ordinary level
$n$. Pull back $g$ local parameters at zero given by sections
of $B$ divided by a unit section. Use their monomials, padding to
degree $nr$ by the unit section, and multiply by sections of the
remaining ample line. That line restricts surjectively to the
graph by Serre vanishing. This prescribes the leading terms in
successive normal degrees, since the conormal bundle is trivial.
In each degree the coefficients on the graph admit arbitrary
simultaneous $ns$ jets at the fibre by \eqref{co:basis} and
the ample surplus. In coordinates $(x,y-\phi(x))$ the resulting
joint jets map onto the desired rectangles, since the $nr$th
power of the graph ideal is contained at each point in the sum
of the two coordinate ideals to powers $ns,n(r-s)$.
All margins may first be taken rational and strict.

The rectangles have total length $\chi(B')F_g(r-s)$, approaching
$\chi(A+H)F_g(r)$, the length imposed by the entire thick graph.
To complete the table, impose vanishing along the whole thick
graph and add small total order packets at points off the graph
by the completion argument in Proposition~\ref{co:ordinary}.
Powers preserve these total order conditions and vanishing along
the graph. This yields an independent table up to arbitrarily
small missing mass. Approximate each added total order packet by
a finite lower set of rectangles. Transfer these fixed lists
by Proposition~\ref{co:ordinary}, with vertical depths divided
by $\nu$. The corresponding lists remain independent in the
shrinking cell limit. For a local comparison use a fibre and
completion good on the special fibre as well, using ordinary
Taylor coefficients there.

Take the tuples of cells of these tables for the different
pairs. They are independent by grouping successively by each
coordinate. Their proportions multiply since each entry uses
just one label on each axis with its depth flag. In each
matched rectangle use the full vertical depth $s$ and vary the
horizontal prefix $z$. The resulting measure of $x=s+z$ summed
over the fibre is
\[
 \frac{\chi(B')}{\chi(A)\chi(H)}
       \one_{s<x<r}F_g'(x-s)\,dx.
\]
Give the additional cells value infinity. This tends to
\eqref{co:cdf}. In each conjunctive clause use the same label and
depths for a repeated pair, and take all cells of unrestricted
pairs. Taking upper endpoints for ages and costs and lower ones
for thresholds lifts each accepted rectangle to an actual
generator with the age prefix through the cell. A strictly
interior approximation suffices, as finite depth thresholds
have null boundary. The rank measures of each fixed expression
on frequency and age cells are dominated by the ambient measure.
At a common Lebesgue point use a fixed finite table first, shrink
the cell, then improve the table. This proves the probability
lower bound for the join of all simultaneous generators.

For a single test the upper bound is \eqref{co:cap}. For two
expressions already having the asserted lengths the sum of the
lengths of their join and meet equals the sum of the two
probabilities. Both terms have the separate lower bounds just
proved, so both are exact and generated as claimed. Induction
finishes the argument. The same density bound gives equality on
each age grade. Specialization contains every local generator
with a good label. Their lower bound already exhausts the
specialized length, so these give the same cuts and the same
induction locally. This proof only needs one single-pair upper
bound at a time, independently of the number of pairs.

We record how to use Lemma~\ref{co:tangent} after grading.
The cone generated after grading lies in the grade of the original
cone. The lower bound just proved for the former and
\eqref{co:cap} for the latter coincide. For the single point
triangle equality follows from the product lengths of the
one-label flags. The grade of their original intersection lies
in the new intersection and has the original length. Hence the
lower bound in Lemma~\ref{co:tangent} still holds. This argument
applies also to either cut approximated by finite joins in rank
distance, since taking all grades contracts that distance.
\end{proof}

\subsection{Adding the section tests}

\begin{lemma}\label{co:events}
The finite laws of Proposition~\ref{co:law} extend to the summand
labels and the two section tests on each pair. Increasing
expressions in the cone and section outcomes are represented
isometrically for symmetric difference and normalized rank
distance, with the same interpretation on the specified local
intervals and in the residue category.
\end{lemma}
\begin{proof}
We first verify the exactness needed for the extension of
Section~\ref{eu:main}. For a fixed generating list of $D$
sections of one positive step $H_0$, take linear combinations
$s_j$ with every $D$ coefficient vectors a basis. Vandermonde
vectors suffice, choosing distinct residues at each prescribed
place in an enlarged residue field. By Section~\ref{eu:moving},
for commuting maps $s_j:V_n\to V_{n+1}$ such that any $D$ have
zero common kernel at every level, $|\ker s_j|$ tends to zero
at each fixed level.

On a fixed rectangle involving this axis the dual maps
$s_j^\vee$ are asymptotically surjective. Indeed ordinary wall
shortening onto the same depth packet is surjective and commutes
with these maps, so the cokernel lengths cannot decrease upon
shifting both widths forward. The wall assertion after grading
follows by completing a small-end independent table, then taking
the corresponding large-end packets together with the wall
kernel. These are independent by the individual packet
isomorphisms, and the completion projections commute with the
other axes. Locally the extra order of a wall at the chosen
points is $o(n)$ with the last multiplication prime to the
specified primes, so the same proof uses a unit minor after
discarding $o(1)$ in rank. On shifting to infinity the rectangle
length is constant. Take the rank limit with levels in reverse
order. Every $D$ dual maps have zero common kernel by the
ambient Koszul surjection at large widths. The observation just
proved and equality of successive rectangle lengths give the
asserted surjectivity in the limit, hence vanishing cokernel
lengths at the original levels.

In a rank limit the first moving section $s$ is injective on
the original ambient spaces by the same observation in the
forward direction. On the quotients $V_{n+1}/sV_n$ the original
generating Koszul complexes are exact, by taking a termwise
quotient. Choose a second moving section on these quotients.
Its injection is an isomorphism by the affine length rule.
Thus the two-section complex is exact on the ambient space.
In the dual complex restricted to any cone expression, the
initial injection is inherited. The final surjection follows
on each generating rectangle from the preceding paragraph if
the axis is constrained, and otherwise by the commuting
decomposition on the other axes. Finite approximation and
Proposition~\ref{co:law} give the surjection on the entire
expression. For middle exactness observe that the contribution
when the pair is required contains $\chi(\nu L+H)$, and when
free it contains $\chi(L)\chi(H)$, both separately affine in
the distinguished diagonal entry. The alternating sum of lengths
therefore vanishes. Adjoin the two moving sections
to the original $D$ and compute the Koszul complex first in
these two directions. Elementary operations zero the added
sections, since they were linear combinations. The original
complex is a direct summand and is exact. It was a constant
diagram, so exactness descends. Nested differences follow by
exact sequences.

Let $q=1,i,j,k_{\mathbb H}$ range over the quaternion basis and
$\epsilon_1,\epsilon_2$ over the two signs independently. For
each triple use $D^2$ copies of the test $W_q$ at widths one,
giving total auxiliary length $32D^2$. On markers $y,z$ of
widths $a,c$ and test markers $r_1,r_2$ use the steps
\[
 H_y=\delta(\sqrt a\,y+\epsilon_1 r_1)^2,\qquad
 H_z=\delta(\sqrt c\,z+\epsilon_2 r_2)^2 .
\]
Take $a,c$ rational squares and $\delta$ a small rational square
with $2(D-1)\delta<1/4$. Pull back fixed generating sections on
the division tower. The positive outcome on each step is the
dual cut of the quotient of $D$ copies onto the positive twist.
The kernel has a Koszul resolution with twists down through
$-(D-1)H_y$ or $-(D-1)H_z$. Each step is bounded by $2\delta$
times the initial diagonal on its own coordinates. Hence all
these objects are in the positive completion if the margins
were imposed also at half widths.

The two filtrations, by cone events and by section outcomes,
are exact separately. For the latter, local splittings give
the subbundles for lower sets, independently of the splittings
by triangularity. On the dual side add atoms of an upper set
in the product in an admissible order. The two prior strips of
each principal rectangle have already been included. Its gain
is therefore at most the length of the first grade evaluated
on the second grade. These bounds sum to the whole length, so
every gain is exact. The dimension formula gives the assertion
for intersections.

To compare lengths at a completed twist, present its line as a
kernel between sums of large separated lines. If the resulting
matrix is $M:S\to T$ and the kernels of the original quotient
are $K_S,K_T$, its completed length is
$|M^{-1}K_T|-|K_S|$. Specialization of the first cut lies in
the local preimage, and the second specializes exactly. Thus
the local polynomial divided by duration dominates the generic
one. They agree at an interior diagonal. Averaging over the
vertices of a sufficiently small parallelepiped about that point
with edges in square directions forces equality at every vertex
by separate affinity, hence everywhere by interpolation. The
Koszul resolutions and successive differences now give equality
on every grade. Inclusion under specialization becomes equality
at every join and meet. The same calculation holds with residue
length. The auxiliary factors of unused trials are normalized
to length one by neutral coefficients, and removing any finite
list restores the corresponding free axes, as in
\cite[Lemma~9.25 and lines 44974--44982]{OA}. Indeed, at a
permanent trial of vertical scale $v=4^k$, choose
$d_i=v^{-1/2}$ in the last paragraph of Section~\ref{fl:main}.
Then $a=v$ with all background components $v$ is exactly the
original identity width. Removing the auxiliary factors
therefore frees the original axis. These identifications
commute for disjoint trials. Thus the laws agree on deletion and extend
to countably many disjoint trials. The rank distance formula
gives the stated isometry and its extension to the completion.
\end{proof}

\subsection{Mixed derivatives and conditioning}

\begin{lemma}\label{co:mixed}
For two disjoint trials of the same type and the same positive
matching convention, write $P$ for the length polynomial of the
intersection of their two cones. For either sign $\epsilon$,
\[
 \partial_{(y_1+\epsilon y_2)^2}
 \partial_{(z_1+\epsilon z_2)^2}P=0 .
\]
This holds for different fixed trial scales, on each age grade
and for the local lengths.
\end{lemma}
\begin{proof}
Put $v=(1,\epsilon)^t$, $Q_n=nvv^t+b e_1e_1^t$ with $b>0$
large and $n\ge b$. At the distinguished embedding give both
blocks this width, leaving the other embeddings at fixed
positive diagonal matrices $V,W_\tau$. The eigenvalues of
$Q_n$ are at least $b/3$ by the determinant and trace.
At this pair of widths present the cone intersection as an
image through the indicated width between sums of smaller
and larger separated widths. Indeed break the two positive
differences into small rational square steps. The Koszul
complexes of the generating sections give a surjection from
several copies of the smaller width and an injection into
copies at the larger one. Choose steps small enough that the
backward twists for each surjection stay in the available domain.

In the dual direction each simultaneous rectangle on the larger
separated widths lies on $X^2$ in the packet of total vertical
depth $y'_1+y'_2$ and total horizontal depth $z'_1+z'_2$,
where primes denote the original depths. This follows from
$(\mathfrak m_1+\mathfrak m_2)^{a_1+a_2}
 \subseteq\mathfrak m_1^{a_1}+\mathfrak m_2^{a_2}$.
Multiplication transposed into the intermediate width preserves
these packets on the whole block. Thus every input copy maps
into the \emph{same} cone with threshold $T_1+T_2$ and price
$\min(\lambda_1,\lambda_2)$.

For readings by $[kd_i]$ with $d_i$ dyadic powers, put
$d_*=\min_i d_i$ and $R=m\diag(d_i/d_*)$ for a sufficiently
large fixed power of two $m$. Use the common inner multiplication
$[kd_*/m]$, integral on the tail. The old labels are obtained
by $R$, so pull both polarizations back by $R$ and project the
ordinary one back by the transpose of pullback. Each vertical
packet is the sum over all the lifts, and the horizontal packet
at any one lift maps onto the original one. The vertical
decomposition also holds on rectangles by independence of the
lifts and the product lengths. The choice of $m$ ensures room for
the sum of the depths in both blocks independently of $n$. In
\eqref{co:cap} the numerator becomes
\[
 (\det R)^{2g}\kappa^2(1+\nu)^2bn
                 \prod_{\tau\ne\sigma}\det(\nu V+W_\tau).
\]
The factor $(\det R)^{2g}$ is removed once by the vertical
normalization. The resulting $O(n)$ bound applies to the
intersection at the intermediate width, independently of the
number of columns. At any interior starting width choose $b,n$
so these widths dominate it. Length is nondecreasing along
positive squares, by affinity and nonnegativity on the forward
ray. Simultaneously adding the two indicated squares with
coefficient $t$ therefore gives a polynomial bounded by $O(1+t)$
via $Q_{n+t}$. Its quadratic coefficient vanishes. Age grades
are bounded by the entire prefix and local lengths agree by
Lemma~\ref{co:events}.
\end{proof}

\begin{lemma}\label{co:conditional}
Let a phase event and its complement be represented by complementary
cuts obtained as rank limits of increasing trial expressions,
using axes disjoint from any specified finite list. Such
projections commute and preserve the unused point packets and
age flags. On their joint summands the law of
Proposition~\ref{co:law} on the unused pairs holds against
the actual frequency and age measure of the summand.
\end{lemma}
\begin{proof}
Complete an unused independent point table to arbitrarily small
missing rank as above. Its projections in the rank limit commute
with those of other axes since the intersections have product
lengths exhausting the ambient length. They respect the cone
generators, and act naturally on the separated section diagrams
because both the term and the complement are preserved.
Naturality extends to the positive twists. A fixed projection
preserving a converging sequence of cuts preserves its limit
by contraction in rank distance. Thus applying this to both
approximations shows that the phase projection commutes with
the table projection. This works with any finite number of
tables separately. Likewise prefix inclusions intertwine the
tests on the two boxes, using the shorter prefixes as generators
in the larger box. To compare two phase projections, keep one
finite approximation fixed while choosing the other on unused
axes, then pass to the limit on both the event and its complement.
The same proof works locally with the local completions.

Write $W$ for a resulting summand on any frequency and age cell.
In $W$ the intersection length of a vertical packet depends only
on its depth. Compare two equal-depth packets by completing them
separately with the same further points to within $\epsilon$
of full rank. Subtract the ranks after projection and let
$\epsilon\downarrow0$. For depths $x\downarrow0$ choose very
ample $D_x$ with $xD_x<L$ and $xD_x\to L$. A fibre of a
projection by $D_x$ supplies $g!\chi(D_x)$ independent packets
of depth $x$. Their equal lengths give
\[
 |W\cap Y(P,x)|\le(1+o(1))|W| F_g(x)/\chi(L).
\]
Complete a fixed packet with arbitrarily small packets and apply
this upper bound to the added ones. This gives the reverse
inequality without error at the fixed depth. Apply the same
argument to the complementary summand to obtain equality.
Repeat on the other axes using products of their commuting
projections. Nested flags on one label may be split by composing
each smaller projection with the preceding larger one.

Consequently every entry of the completed table in the proof of
Proposition~\ref{co:law} has the same proportion in $W$.
A dependence error in the ambient table bounds the absolute
error on restriction since the kernel of addition can only
shrink. Repeat the lower bound at common Lebesgue points of
the two rank measures, dividing by the ambient cell mass.
This gives the asserted integral as a lower bound, and the
two complementary lower bounds add to the known length.
This also shows that the intersections are generated by the
projected rectangles. No lower bound for the relative mass
of $W$ was used.
\end{proof}

\subsection{Average cost of a single test}

\begin{proposition}\label{co:cost}
Let the band have fixed short length $\ell$, $N=\inf\nu$,
$\sup\nu\le2N$, age bound $h$ and width $\ell h$. Take
$L=v\Theta$, $H=c\Theta$, $v\asymp M_0 h$, $c\asymp Nv$,
$D_1\asymp T\asymp M_0Nh$, $0<D_1\le T$, with $M_0$ fixed.
Assume $T/(Nv)$ and $T/c$ sufficiently small and $\lambda\ge\sup\nu$
constant. With $R$ the whole ambient rank,
\[
 \frac1{D_1}\int_{T-D_1}^T f(\Delta(e))\,de\ll RNh .
\]
The constant may depend on the fixed ratios, variety, $\ell$ and
$M_0$, uniformly in band position, thickness and unused axes.
\end{proposition}

\begin{proof}
Choose a fixed projection by $m\Theta$ and compose with coordinate
$r$th powers on $\mathbb P^g$ for an integer $r>1+\sup c/(Nv)$.
A general étale fibre is the disjoint union of $r^g$ fibres of
the first projection. Take its inverse image $\Sigma_k$ by $[k]$
for a dyadic integer $k$, put $b_k=v/(mk^2)$ and
$R_k=(\sup\nu)b_k$. Within each of the $r^g$ lists the packets
of depth $b_k$ decompose the entire vertical space. Interpolate
at slightly smaller depth by \eqref{co:basis}, then use equality
of the sum of the lengths with $\chi(L)$. Let $J_k(e)$ use
these labels and the fixed vertical depth $b_k$, with only
$\lambda u+z\le e$ charged. For $R_k\le D_1/4$, $e+R_k\le T$,
\begin{equation}\label{co:approx}
 \Delta(e-R_k)\subseteq J_k(e)\subseteq\Delta(e+R_k).
\end{equation}

Only the first inclusion requires proof. On a subband
$\nu_0\le\nu\le\nu_1$ first enlarge the ordinary polarization to
$H'=(r-1)\nu_0 L$. Write $b'=b_k\nu_0/\nu_1$, $t'=e-R_k$.
At each $P\in\Sigma_k$ intersect $\Delta(t')$ with
$P_P(t'+\nu b')$ and the whole column over $Y(P,b')$.
By Lemma~\ref{co:tangent}, subtracting the single point triangle
outside the column gives a lower bound $\E[F(b')F(q)]$,
$q=(t'-\lambda u)_+$. Indeed for $t'\ge\lambda u$ it is the
expectation of
\[
 \nu^{-g}\left(\int_0^q-\int_{\nu b'}^{q+\nu b'}\right)
          F'(x)F(q+\nu b'-x)\,dx = F(b')F(q)
\]
by integration by parts. For $t'<\lambda u$ both contributions
are zero. The intersections lie in the allowed prefixes for
$J_k(e)$. They are independent by the ordinary comparison and
the thick graph interpolation, since
$\nu L+H'\succeq r\nu_0 L\succeq\nu b'(rmk^2\Theta)$.
One may first decrease $b'$ slightly. Independence on small
cells gives independence on the whole subband by adding the
lower bounds for the graded sum. The sum of the lower bounds
is $\chi(rL)(\nu_0/\nu_1)^g\E F(q)$, approaching the full length
$\E[\nu^{-g}\chi(\nu L+H')F(q)]$ on refinement. Project back
by the transpose of multiplication by a residual section which
is a unit at a fixed finite list of target labels. This maps
onto their jets and cannot increase the absolute defect. The
pieces of $J_k(e)$ extend across the band since $\lambda,e$ are
constant. Refining and then taking the supremum over target
lists proves \eqref{co:approx}.

Use the neutral space $B$ of Taylor coefficient indices of total
order below $KT$, and $B(z)$ its prefix of depth $z$, zero for
$z\le0$. Its normalized dimension is $F(T)$. For the vertical
slot $V$ use the fixed source and flag
\[
 \mathcal S=(V\otimes B)^{\oplus r^g},\qquad
 C_e=\left(\bigvee_{0<u\le h} V_{\le u}\otimes
                              B(e-\lambda u)\right)^{\oplus r^g}.
\]
The rank ratio $|\mathcal S|/R=r^gF(T)/\chi(H)$ is bounded.
On each coefficient grade only one age prefix is used, so
the prefix estimate of \cite[(6.2), lines 44503--44508]{OA}
gives $0\le f(C_e)\ll Nh|\mathcal S|$ by lower semicontinuity.
In each copy decompose $V$ by its list, then on the component
at $P$ send the coefficient indices to the corresponding
Taylor functionals at $P$. Summing gives a meromorphic arrow
$g_k$ with $g_k C_e=J_k(e)$.

For completeness, $[k]P$ belongs to a fixed finite list so
$\widehat h_\Theta(P)\ll k^{-2}$. The field of all lifts and
conjugates has degree polynomial in $k$ by the action on
$X[k]$ and a choice of one lift per original point. It is
unramified outside a fixed set by good reduction and the choice
of powers of two. The local different bound $e_v-1+v(e_v)$
therefore gives logarithmic root discriminant $O(\log(2k))$.
In the coefficient calculation for \eqref{geo:cost} use
level $nv$ and relative order $b_k/v=1/(mk^2)$, first at
divisible levels. The row cost is multiplied by $v$ on
returning to level $n$. The age and field terms are paid on
the original slot. Thus one uses the estimate at the fixed
polarization $\Theta$, including for the arbitrarily small or
large powers of four in Section~\ref{mom:main}. This gives
\[
 \frac{f(Y(P,b_k))}{|Y(P,b_k)|}
 \ll N\bigl(h\log(2k)+v\widehat h_\Theta(P)
   +b_k(\widehat h_\Theta(P)+\log(ev/b_k))\bigr)
 \ll Nh\log(2k).
\]
Here $e$ inside the logarithm denotes Euler's number.
Taylor expansion in fixed smooth charts at level $Kc$ and
bounded relative order $T/c$ gives graph cost $O(c F(T))$
for the ordinary coefficient map, by the same row estimate.
Submodularity on the sum of the branch graphs and the tensor
degree formula thus give total pole
\[
 p(g_k)=f(\operatorname{graph}g_k)-f(\mathcal S)
                  \ll |\mathcal S|Nh\log(2k).
\]
This sums the costs separately on each branch. The cost bound
passes to the sum of the auxiliary grades by submodularity on
the filtration. Choose the least admissible power of two $k_j$
with $R_{k_j}\le 2^{-j}D_1/4$, so $\log(2k_j)\ll 1+j$.
The summation argument following \cite[(9.15)]{OA} applied to
the fixed $C_e$ and \eqref{co:approx} bounds the mean by
\[
 O\left(\sup_e f(C_e)+\sum_{j\ge0}2^{-j}p(g_{k_j})\right)
       \ll RNh .
\]
This proves the assertion.
\end{proof}

\section{Recovering the phase and the threshold estimate}\label{mom:main}

We now pass from the ranks of Section~\ref{co:main} to the
real coordinates in Definition~\ref{def:family}. The power of the
depth in the measured density is the dimension of the variety.
Consequently two measurements at different thresholds no longer
suffice to eliminate the age variable by taking a difference.

\subsection{The measured quantities}
For each coarse colour, type, vertical scale $v\in4^{\Z}$ and
positive rational square $c$ reserve infinitely many distinct
trial axes. This requires only countably many axes. Adjoin the
ordinary horizontal factors and the quaternionic tests to the
whole family, then read the outcomes on the indicated colour.
The threshold enters only in the choice of the cone. Thus a
finite comparison can always use fresh axes and the same list
of trials at several thresholds.

Fix one colour, a vertical type and its horizontal conjugate.
Let $g$ be the dimension and $\sigma$ the selected
embedding. Denote the marked widths by $a,c$ and the positive
widths at the other embeddings by $v_\tau,C_\tau$.
Write $\nu=e^t$ and use the joint frequency and age coordinates
$(t,u)$. For a cone of threshold $e$ and price $\lambda\ge\nu$
put
\begin{equation}\label{mom:density}
 B(\nu)=\frac{1}{\kappa\nu^g}
        \prod_{\tau\ne\sigma}\frac{\nu v_\tau+C_\tau}{v_\tau C_\tau},
 \qquad D_0=B(\nu)\frac{(e-\lambda u)_+^g}{g!},
 \qquad f=D_0(c+\nu a).
\end{equation}
By \eqref{co:cdf}, $f$ is the length density in units of the
ambient length at $a=c=1$. The conditional probability is $f/(ac)$.
While differentiating only $a,c$ vary. In particular $D_0$ is
constant in these differentiations.

Use the $D$ sections, the increment $\delta$ and the $32D^2$
units of auxiliary length of Lemma~\ref{co:events}. A success
requires membership in the cone and both positive section
outcomes. For $q$ in the basis $1,i,j,k_{\HH}$ of $\HH$ let
$I_q^\pm$ indicate success with $\epsilon_1\epsilon_2 q=\pm q$
on the summands for that $q$, taking zero on all others. Define
\begin{equation}\label{mom:stats}
 J_q=(I_q^++I_q^-)/2,\quad
 -2b\,\Re(qV)=(I_q^+-I_q^-)/2,\qquad
       b=\frac{\delta^2}{16D^2\sqrt{ac}}.
\end{equation}
The four linear equations define $V\in\HH$.

\begin{lemma}\label{mom:two}
Conditionally on $(t,u)$, for two different trials of this type
on disjoint axes, with primes indicating the second trial,
\begin{align}
 \E J_q &=A=\frac{(2+4\delta+\delta^2)f}{16D^2 ac},
       &\E[J_qJ'_{q'}]&=AA',\label{mom:first}\\
 \E[V\cdot V']&=\nu D_0 D'_0 .\label{mom:second}
\end{align}
Here the dot is the real Euclidean product.
\end{lemma}
\begin{proof}
A fixed signed label occurs on two summands. Their average
length polynomial must be divided by $16D^2 ac$. Each twist
adds its square derivative by Lemma~\ref{eu:affine}. At test
widths $s_1,s_2$ the initial density is $f(s_1+s_2)$. In the
half sum, averaging independently in both signs leaves the
directions $\delta(ay^2+r_1^2)$ and $\delta(cz^2+r_2^2)$.
At $s_1=s_2=1$ the initial term is $2f$, the two first
derivatives give $4\delta f$, and the two ways of hitting
opposite factors in the second derivative give $\delta^2 f$.
The product density for disjoint pairs gives the second
assertion of \eqref{mom:first}.

In the half difference the only surviving term is
$b\,e(y,r_1)e(z,r_2)$, where $e(x,y)$ denotes the mixed
operator of \eqref{eu:three}. After applying both operators the
test widths can be set to zero, since a square and a mixed
operator sharing an end have zero product by polarization.
Denote this contraction against the $q$ test by $w_q(y,z)$.
The cycle rule \eqref{eu:loop} gives, on a joint polynomial,
\[
 \frac14\sum_q w_q(y,z)w_q(y',z')
                   =-\frac12e(y,y')e(z,z').
\]
This is the contraction of \cite[Proposition 8.13]{OA}:
expanding in the four orthonormal real coordinates uses
$\sum_q\Re(qx)\Re(qx')=x\cdot x'$ and the closed edge
contributes $-2$. Average the two zero derivatives of
Lemma~\ref{co:mixed}. The single mixed terms cancel.
The pure part is
$(\partial_a+\partial_{a'})(\partial_c+\partial_{c'})(ff')
=2\nu D_0D'_0$. Thus the double mixed derivative is its negative.
The calculation applies on every frequency and age cell, giving
\eqref{mom:second}.
\end{proof}

\subsection{Common limit and the norm}
Fix a box. Take infinitely many repetitions with $D_0$ bounded
away from zero, by choosing $e>\lambda\sup u$ and both physical
widths large enough to have the reserve of
Proposition~\ref{co:law}. One can take $a=v_\tau=v$ a power of
four and $c=C_\tau$ a rational square comparable to $v\inf\nu$.
For $X_i=V_i/(\sqrt\nu D_{0,i})$ the $X_i$ are uniformly bounded
for the fixed choice of parameters. Whenever $\sum c_i=0$,
\[
 \E\left(\left|\sum c_i X_i\right|^2\mid t,u\right)
   =\sum c_i^2\big(\E(|X_i|^2\mid t,u)-1\big).
\]
The empirical means are Cauchy in $L^2$. Call the limit $\gamma$.
Comparing two disjoint lists by the same calculation, then using
a third list to avoid overlaps, proves independence of the parameters.
For any extra trial, including when its density vanishes in part,
\begin{equation}\label{mom:pairing}
 \E(|\gamma|^2\mid t,u)=1,\qquad
 \E(V\cdot\gamma\mid t,u)=\sqrt\nu D_0 .
\end{equation}
On repeated trials the centred $J_q-A$ are orthogonal, as are
$V_i-\sqrt\nu D_0\gamma$ in the real vector inner product.
Consequently the two empirical success frequencies tend in $L^2$ to
\begin{equation}\label{mom:freq}
                    A\mp 2b\sqrt\nu D_0\,\Re(q\gamma).
\end{equation}

We explain why the coordinates give actual complementary cuts.
Keep the box and $\lambda\ge\sup\nu$ fixed. Take $a=v_\tau=v$
and $C_\tau=c$ for $\tau\ne\sigma$, with the backgrounds fixed
within each trial. Let $v\to\infty$ with $c/v$ and $e/v$ tending
to fixed positive constants, the latter sufficiently small. Then
\[
 \frac{D_0}{v}=
 \frac{(e/v-\lambda u/v)_+^g}{g!\kappa\nu^g}
        \prod_{\tau\ne\sigma}\frac{\nu+C_\tau/v}{C_\tau/v}
\]
has a positive continuous limit independent of $u$. The intercept
and the absolute slope in \eqref{mom:freq} thus have continuous
limits with positive slope magnitude. Use subbands to approximate
these limits by constants. The two signs give both open half spaces
at every non-atomic level by increasing expressions in the trial
indicators. The rank distance identity of Lemma~\ref{co:events}
passes these expressions to cuts. For finitely many comparisons
avoid the atoms of the sum of the corresponding finite measures.
Regularity on a box and completion in rank distance then give all
Borel sets and their complements. Complementary cuts add directly
to the whole, so give a projection. The two summands also specialize
with their graphs, by the local assertion of that lemma.
A reserve of unused axes allows one to omit any given finite diagram
in constructing these projections. Lemma~\ref{co:conditional} therefore
applies to each further test, including on a joint cell of different
types. These constructions commute with subbands, prefixes and
changes of width: the defining measurements on a smaller band
are restrictions of those on the larger one, and the normalization
in \eqref{mom:pairing} permits changing parameters. For a finite
set of boxes use a single common larger range of ages, and
compare through one unused list. At a fixed prime an auxiliary
change of scalar width may be made with a different prime.

The normalized measure of a joint phase cell $E$ is independent
of the active diagonal widths. Indeed, approximate its projection
and its complement using only trials outside the active list.
Both projections commute with the sections on the active axes.
Their images are summands of the section functor throughout
the positive diagonal domain. By Lemma~\ref{eu:affine} their
lengths are separately affine there, between zero and a constant
times the product of the active widths. Letting each width in
turn tend to zero kills its constant term. Thus the length is
proportional to the product, also on subbands and on differences
of age prefixes. This is the argument of \cite[line 45110]{OA}.
It allows differentiation with the normalized measure fixed.

On a joint phase cell $E$ the two diagonal entries of the form of
an extra cone are $\int_E \nu D_0$ and $\int_E D_0$ by
Lemma~\ref{co:conditional}. The mixed entry in the order $y,z$
is $\int_E V$ by the half difference computation. Positivity
of the quaternionic form from Section~\ref{eu:links} therefore gives
\[
       |\textstyle\int_E V|^2
       \le\left(\int_E\nu D_0\right)\left(\int_E D_0\right).
\]
Subdivision in $t$ gives $|\int_E V|\le\int_E\sqrt\nu D_0$.
Thus the conditional expectation $V_0$ given frequency, age,
colour and the joint phases has norm at most $\sqrt\nu D_0$.
By \eqref{mom:pairing} the conditional second moment of
$V_0-\sqrt\nu D_0\gamma$ given $t,u$ is at most zero.
Choosing one everywhere positive density first proves
$|\gamma|\le1$, hence $|\gamma|=1$ almost everywhere. For every trial
the form on the cell is consequently
\begin{equation}\label{mom:cal}
 \mathcal H_E(\alpha y+\beta z,\alpha y+\beta z)
          =\int_E D_0|\alpha\sqrt\nu\,\gamma+\beta|^2 .
\end{equation}
The integrals use the actual joint measure. No product law for
the phases was assumed. The argument is valid on the local age
grades as well, by equality of the joint lengths.

\subsection{Removing the age polynomial}
We prove \eqref{ip:layers} in the raw coordinates. In a band of
length $\ell$ put $N=\inf\nu$, thickness $h$, $x=u/h$ and
$\lambda=2N$. Call a uniformly bounded variable admissible when
its upper levels are limits of increasing expressions and their
normalized costs integrated on bounded intervals are $O(Nh)$.
The sorting argument following \eqref{ip:affine} gives closure
under addition, multiplication by positive constants, and maximum
and minimum. A uniform bound passes to limits in probability by
subsequence extraction and Fatou. Signed Lipschitz functions of
$t$ with bounded Lipschitz constant are admissible, as are products
of admissible variables by nonnegative such functions. Indeed
subband prefixes and suffixes have the asserted cost by (6.2)
of \cite{OA} and \eqref{ip:affine}; write a bounded variation
function using its positive and negative variations. For a
nonnegative multiplier use lower step approximations by a constant
and sums of nonnegative interval indicators of total coefficient
bounded by its supremum plus variation, and the indicator estimate
of Section~\ref{sec:inter}. Age prefixes have the same bound.

Put $y=\Re(q\gamma)$. Fix a large $M$, then choose a power of
four $v\in[B_*Mh,4B_*Mh)$ and a rational square $c\in[Nv,2Nv]$.
Take $a=v=v_\tau$, $C_\tau=c$. For $0\le j\le g$ choose
\[
            e_j=MNh\beta_j,\qquad 2j+1\le\beta_j\le2j+2 .
\]
The constant $B_*$ chosen sufficiently large in terms of the
fixed geometry ensures the small depth margins even at half
widths. By Proposition~\ref{co:cost} the thresholds can be chosen
so that the empirical mean costs are bounded along a subsequence
in each list: integrate each finite average first, then take
the lower limit by Fatou. Intersecting with the summand and the
two positive section outcomes retains the bound by submodularity.
In the primal direction the kernel of the map from $D$ copies
onto a positive twist is an object of the restriction category.
Indeed the earlier Koszul terms in Lemma~\ref{co:events} are
positive, and the exact sequences of their successive images
are sequences of restriction families. Thus the kernel itself
has a neutral source evaluating generically onto its slot at
width $\ell h$. Its degree there is nonnegative. Additivity
bounds the cost of the quotient by the full cost, just as in
\cite[\S5.7]{NF}. Thus \eqref{mom:freq}
and the positive normalization by
$2b\sqrt\nu B(\nu)(MNh)^g/g!$ give the admissible variables
\[
   (\beta_j-2x/M)^g(A_1(t)\pm y),\qquad
   A_1(t)=\frac{(2+4\delta+\delta^2)(c+\nu a)}
                          {2\delta^2\sqrt{\nu ac}} .
\]
Both the reciprocal normalization and $A_1$ have uniformly
bounded size and derivative in $t$ by the chosen ratios.

Let $w_j=\prod_{i\ne j}(\beta_j-\beta_i)^{-1}$.
The leading coefficient in Lagrange interpolation gives
$\sum_j w_j(\beta_j-z)^g=1$. Use weights $|w_j|$ and choose
the signs of $y$ according to $w_j$, or reverse them all.
Subtracting the function $A_1(t)\sum_j |w_j|\beta_j^g$ leaves
\[
 \pm y+R(t,x),\qquad
 R=A_1(t)\sum_j |w_j|\big((\beta_j-2x/M)^g-\beta_j^g\big).
\]
Here $R(t,0)=0$, $-C/M\le\partial_x R\le0$ and the derivative
has Lipschitz constant $O(1/M)$ in $t$, uniformly in the
thresholds because the nodes are separated by at least one.
Put $\zeta_0=C/M$. The correction
\[
 -\zeta_0 x-R(t,x)=
 \int_0^1(\zeta_0+\partial_r R(t,r))(\one_{x\le r}-1)\,dr
\]
uses nonnegative weights on age prefixes. Its Riemann sums have
a uniform cost bound. We have thus obtained $\pm y-\zeta_0 x$.
For any fixed affine test make $M$ large enough that summing
with the absolute coefficients spends at most one unit of $-x$,
then add the remainder. Finite colour indicators and their
complements are available from the coefficient field projections, with cost bounded by
\eqref{geo:cost} for the empty list over the fixed colour field.
On each colour take the desired affine function and penalize the
other colours by a sufficiently large constant before taking a
finite maximum. This proves \eqref{ip:layers}, including after
any fixed linear change of real coordinates on each colour.

\section{Graphs in the special fibre and transport at a prime}
\label{cr:main}

The direction of the relative Frobenius in this calculation matters.
On dual slots a descent from the upper band to the lower one takes
a point to its Frobenius image. On the original slots the change
from the lower band to the upper one multiplies a quaternion on the
right. We give the argument for one marked embedding at a time,
using the same local evaluation throughout.

We use the following data from Sections~\ref{geo:main},
\ref{fl:main}, \ref{eu:main}, \ref{co:main} and~\ref{mom:main}.
The ordinary coordinates, their model matrices and the neutral
tests occur in one system. We use the exact section functors on
positive widths, with their extensions by tests, including on
individual packets and on the paired quotients. The phase
projections specialize with their graphs, commute with the actions
on an unused axis and preserve its packets. The approximating
trials for both parts of a projection can omit any finite set of
axes. We need the calibrated form on each \emph{single} band at
a fixed positive depth, and the local comparison of finite
families of packets at unramified labels. All these assertions
about the construction are inputs to the local implication below.

\subsection{A quotient at the chosen evaluation}

For the moment write $d$ for the dimension, $F$ for the totally
real field of degree $d$ and $\sigma$ for the selected embedding.
An object $X$ here includes its self-adjoint $F$-action and a
rigidified symmetric ample line $\Theta_X$. Write
$\kappa_X=\chi(X,\Theta_X)$. Keep the conjugate actions as distinct
labels even on isomorphic varieties. A bar denotes a geometric
special fibre at the place selected by the evaluation $\omega$
at a retained odd prime $p$. All the homomorphisms between marked
objects in this subsection are $F$-linear. Write $\dagger$ for
the adjoint under the two polarizations.

For $s:\bar X'\to\bar X$ put $n_s=s^\dagger s$. We have
\begin{equation}\label{cr:norm}
 n_s\in F,\qquad
 \operatorname{tr}_F(v):=v+v^\dagger\in F
 \quad (v\in\End_F^0(\bar X')).
\end{equation}
Indeed the rational first homology in characteristic zero has
rank two over $F$. On the prime-to-$p$ Tate module the same
multiplicities persist by good reduction. The summands for
distinct embeddings are orthogonal, and a self-adjoint endomorphism
of a two-dimensional symplectic space is scalar. Faithfulness
after extension to $\Q_\ell$ for $\ell\ne p$ now gives
\eqref{cr:norm} by passing to the quotient of the endomorphism
space by $F$ \cite[Theorem~12.5]{MilneAV}. The argument also works
in characteristic zero. For $s\ne0$ apply Rosati positivity
\cite[Theorem~17.3]{MilneAV} on the product to the block $s\alpha$
for $0\ne\alpha\in F$. This gives
$\sum_\tau\tau(n_s)\tau(\alpha)^2>0$. Density in $F\otimes_\Q\R$
gives nonnegative coefficients, hence total positivity since
$n_s\ne0$. In particular $s$ is an isogeny.
The real norm form $\sigma(n_s)$ on
$\Hom_F^0(\bar X',\bar X)\otimes_{F,\sigma}\R$ is positive definite
by the orthogonal decomposition of the Rosati trace form.

\begin{proposition}\label{cr:graph}
There are $\sigma$-linear maps $b$ and $b_\omega$ to $\HH$ on
the rational homomorphism spaces in characteristic zero and on
the special fibre, respectively. They preserve identities and
composition, and
\[
 b_\omega(s^\dagger)=\overline{b_\omega(s)},\qquad
 |b_\omega(s)|^2=\sigma(n_s),\qquad
 b_\omega(\widetilde v)=b(v)
\]
for the reduction $\widetilde v$ of an ordinary homomorphism.
The adjoint and norm formulas hold also for $b$.

More precisely, take two ordinary marks $x,y$ on $X,X'$ of
widths $a,b_0$ and positive background widths $C,C'$ at the
other embeddings. Let $s$ be integral and fix $H>0$. For
$C,C',a,b_0$ sufficiently large, there is a quotient in the
residue category of length and null row
\begin{equation}\label{cr:graphsize}
 d_s\big(a\,\sigma(n_s)+b_0\big),\qquad x-b_\omega(s)y,\qquad
 d_s=\frac{H^d}{d!\kappa_X}
       \prod_{\tau\ne\sigma}\frac{C\tau(n_s)+C'}{CC'} .
\end{equation}
If $\bar P=s\bar P'$, restriction to the two jets at $P,P'$
factors through this quotient for any two admissible ordinary
depths $u,u'$ with $u+u'<H$.
\end{proposition}

\begin{proof}
We work in the residue category of \cite[Lemma~9.21]{OA} in the
system carrying the phase projections. For clarity we describe
how the matrices reach this category. On each ordinary axis use
a common divisible level $D$, with $K=D^2$, and marks
$[D]f_m z,[D]f_m w$ on the original variables $z,w$, where
$f_m\to e_\sigma$ in $F\otimes_\Q\R$. The diagonal physical widths
divided by $K$ tend to $(a,C,\ldots,C)$ and
$(b_0,C',\ldots,C')$, with $\sigma$ listed first. The divisibility
conditions on $D$ are imposed for each fixed $m$. The divisors
for normalizing the two section dimensions are
$\kappa_X C^{d-1}K^d$ and $\kappa_{X'}(C')^{d-1}K^d$.

First retain the local matrices on each interval of fixed duration
$t>0$. In model bases the truncation is at $p^l$ with
$l\log p/K\to t$. Extend by zero off the chosen place of a fixed
field of definition. The two changes between model and ordinary
bases have valuations at least $-o_D(K)$ at fixed $m$, hence at
least $-o(K)$ along the composite filter. Graphs of local maps,
sums, intersections, tensor products and the restriction maps to
shorter intervals pass to this filter by \cite[Theorem~5.62 and
Corollary~5.63]{OA} (source lines 32531--32561, 37542--37552).
The local coordinates can thus be used after the strong extensions.
Only now take the residue at $\omega$, by dividing evaluated
lengths by $t$ and letting $t=2^{-l'}\downarrow0$.

Two consequences will be used. A unit minor of the reduced matrix
splits off free coordinates by integral operations at every fixed
duration. Their evaluated length on the selected sector is their
normalized rank times the duration \cite[Theorem~6.66]{OA}.
Thus the residue rank is at least the normalized limiting rank
modulo the maximal ideal. Entries of valuation at least $\delta K$
for fixed $\delta>0$ vanish on every interval of duration less
than $\delta\log p$. These two conclusions apply to varying matrices
and require no representation of $\omega$ as a sequence of
evaluations.

Let $Z$ be the graph $z=sw$, with ideals $J$ on the special fibre
and $I$ on the good model over an unramified extension. The map
$(z,w)\mapsto z-sw$ on the fibre is smooth, including for an
inseparable $s$. Its differential in the first variable is the
identity. Hence for $i\ge1$
\[
 I^i\cap(p)=pI^{i-1},\qquad I^i/pI^{i-1}=J^i,\qquad
 J^i/J^{i+1}\simeq
 \mathcal O_Z^{\oplus\binom{i+d-1}{d-1}},
\]
where the last formula applies also at $i=0$.

Put $r=\lfloor HK\rfloor$ and let $\mathcal L$ be the physical
line. For the widths in the statement we have
\begin{equation}\label{cr:vanish}
 H^{>0}(\bar{\mathcal L}J^i)=0\qquad (0\le i\le r).
\end{equation}
Here is a uniform choice. Fix the exterior polarization $L$ on
the product and choose $b_1$ with $J(b_1L)$ generated by global
sections. The graded algebra $\bigoplus_i J^i(ib_1L)$ is a
quotient of a polynomial algebra over the structure sheaf
with finitely many variables of degree one. Resolve this quotient
through $2d+1$ steps by sums of shifted graded free modules with
line twists. At each step finite generation on a finite affine
cover bounds the degrees of the generators, and sufficiently
high twists of the corresponding coherent pieces are globally
generated. In degree $i$, after untwisting, the terms are sums of
$\mathcal O(-(ib_1+B)L)$ for a fixed finite list of $B$.
Take all limiting diagonal entries greater than $b_1H+2$.
For large $m$ and then sufficiently divisible $D$ every resulting
twist of $\bar{\mathcal L}$ is ample. Here a totally positive
coefficient is ample also after reduction, since it is a positive
rational combination of squares in $F$ by approximation of the
vertices of an enclosing simplex. Vanishing for ample lines on
abelian varieties proves \eqref{cr:vanish} by the resolution.

The exact sequence with kernel $pI^{i-1}$ and \eqref{cr:vanish}
lift a basis adapted to the filtration by $J^i$ through order $r$,
each vector of order $i$ lifting to $H^0(\mathcal L I^i)$.
Indeed the case $i=0$ follows by base change, and the higher
cohomology of $\mathcal L I^i$ then vanishes by induction.
Quotient by the span of the lifts in level $r$. For any column
in $H^0(\mathcal L I^r)$, subtraction of the top lifts followed
by division by $p$, successively, puts its coefficients in
level $i<r$ in $p^{r-i}$. Those in levels $i\le r-\epsilon K$
therefore disappear in the residue. Each remaining level has
$O(K^{d-1})$ copies of a space of dimension $O(K^d)$, uniformly
for large $m$ at fixed widths. Their total normalized rank is
$O(\epsilon)+o(1)$. This proves independence of lifts and descent
of the multiplication maps. Fixed nonzero denominators act
invertibly in the residue category.

At a pair reducing to $Z$, the ideal $I$ lies in the ideal generated
by a uniformizer and the parameters at the two points. The jets
of level $r$ lifts consequently have at least
$(H-u-u')K-O(1)$ uniformizer factors. A fixed ramification index
only divides this lower bound by a constant in the valuation
normalized by $v(p)=1$. This proves the assertion about jets,
using the model surjections at admissible depths to identify the
jet quotients.

On the diagonal domain choose generating sections with no common
zero also on the special fibre. Their Koszul complexes on the
graph quotient are exact after reduction by the conormal filtration
and ample vanishing on $Z$. Their terms have the normalized model
dimensions in the residue category. Since each differential has
rank at least its reduced rank and successive differentials have
zero composite, the complexes are exact there as well. The number
of copies of the graph in the filtration is $\binom{r+d-1}{d}$.
The restriction of the polarization to its parameter $w$ has
limiting entries $a\,\sigma(n_s)+b_0$ and $C\tau(n_s)+C'$ for
$\tau\ne\sigma$. Riemann--Roch now gives \eqref{cr:graphsize}
for the length.

\smallskip
\noindent\emph{Mixed widths.}
An ordinary graph of $v:X'\to X$ uses just the source variable
with marks $[D]f_m v w,[D]f_m w$ and one source background of
limit $1$ off $\sigma$. Its diagonal length is
$a\,\sigma(n_v)+b_0$ and we assign it $d_v=1$. For a product of
graphs let $R$ take the source variables to the pairs $(s w,w)$,
one pair for each graph, using the reductions of the ordinary
graphs when working locally. Let $W$ vary among symmetric rational
widths within each type. The length polynomial is
\begin{equation}\label{cr:compression}
 P(W)=\Big(\prod_s d_s\Big)\det_{\HH}\big((R^\dagger W R)_\sigma\big).
\end{equation}
In this formula one may identify an isogeny class using fixed
isogenies divided at $\sigma$ by the positive square roots of
their norms. The real endomorphism algebra has a multiplicative
positive definite norm and scalar symmetric part by \eqref{cr:norm},
so is $\R,\C$ or $\HH$. Indeed two orthogonal imaginary units
anticommute and generate $\HH$, and an imaginary vector orthogonal
to that algebra would both commute and anticommute with their
product. The determinant is the product of real eigenvalues on
each Hermitian block, multiplied over blocks. This auxiliary
choice computes intersections independently of the tests.

To see \eqref{cr:compression} first on the model, the square of
the ratio of Euler characteristics for a self-adjoint ample
matrix and the unit polarization is its degree, computed by the
determinant on the Tate module
\cite[Proposition~12.9 and Theorem~13.3]{MilneAV}.
Eliminate one diagonal pivot at a time by congruences of
determinant one. Each pivot lies in $F$ and gives its square
at every embedding on the Tate module. The same Schur complements
on the Hermitian matrices give each pivot once. Taking the
positive sign proves the intersection formula near a large
diagonal. Off $\sigma$ all mixed increments disappear in the
limit, leaving the background factors already counted in $d_s$.
At $\sigma$ the matrix is the displayed compression.

For the actual residue length use the extension of
Section~\ref{eu:main}. Embed the line at a fixed marker level in
a sum of high diagonal lines, then embed the locally free cokernel
in another such sum. These subbundle embeddings can be taken
over the model by relative generation of the twisted duals.
Pull back by the marks and tensor with the background before
restricting to the product of thick graphs. The kernel of the
reduced matrix on sections gives the model value just computed.
The lower rank bound for the matrix gives an upper bound for
the length of its kernel in the residue category. Equality holds
on the diagonal. Both polynomials are affine along each rational
square direction, on the model because a compressed increment
has rank at most one. On the section side the diagonal computation
also holds with separate $F$-valued widths, depending only on
$\sigma$, as required by Lemma~\ref{eu:affine}.
In a basis of square directions the nonnegative difference has
average over the vertices of any small box about the diagonal
equal to its central value zero. Varying the side lengths gives
equality on a neighbourhood and then identically. This reasoning
also applies to the ordinary graphs in characteristic zero.

\smallskip
\noindent\emph{Ordered products.}
Denote the form of a graph by $\mathcal H$ and temporarily write
$\beta_s=\mathcal H(x_s,y_s)/d_s$. In the notation
$e(x,y)=\partial_{(x-y)^2}-\partial_{x^2}-\partial_{y^2}$ we
obtain, for parallel $s,u$,
\begin{equation}\label{cr:inner}
 \frac{e(x_s,x_u)e(y_s,y_u)P}{d_sd_u}
 =-2\Re(\overline{\beta_s}\beta_u)
 =-\sigma\big(\operatorname{tr}_F(s^\dagger u)\big).
\end{equation}
For the first equality apply \cite[Proposition~8.13, (8.5)]{OA}
at a split width with the two tests on separate factors.
For the second take the coefficient of $tz$ in the two by two
determinant in \eqref{cr:compression} with off-diagonal entry
$-t s^\dagger u-z$. The formula for two copies of $s$ gives
$|\beta_s|^2=\sigma(n_s)$. Using different backgrounds, thicknesses
or widths on the copies gives the same inner product, so the
quaternion is independent of these choices. In particular the
reduction of an ordinary graph and the graph of the reduced map
give the same quaternion. Specialization of the ordinary graph
retains its tested polynomial by exactness and preservation of
length. Equation~\eqref{cr:inner} identifies the Gram matrices,
hence all real linear relations after scalar extension by $\sigma$.
The diagonal entries $d_s\sigma(n_s),d_s$ now show that
$x_s-\beta_s y_s$ is a null row.

For composable $s,t$ and a map $u$ parallel to $ts$, take three
distinct copies with their own variables. Write $P$ for their
product polynomial. As in \cite[\S3]{NF}, put
\[
 T=e(x_s,y_t)e(x_t,x_u)e(y_s,y_u)P.
\]
At the split width the three off-diagonal directions in cyclic
order in \eqref{cr:compression} have entries
$-s^\dagger,-t^\dagger u,-1$. The two oriented cycles give
\[
 \frac{T}{d_sd_td_u}=-\sigma\big(\operatorname{tr}_F((ts)^\dagger u)\big).
\]
On the test side contract the first and last brackets using
(8.5) of \cite{OA}. In the resulting path from $y_t$ to $y_u$
of label $q$, pair the first edge with the middle bracket using
the same identity. This isolates the $t$ factor with label $v$.
The path left on the $u$ factor reads $v$ followed by $q$.
Thus, for $\mathcal Q=\{1,i,j,ij\}$,
\[
 \frac{T}{d_sd_td_u}
 = -2\!\sum_{q,v\in\mathcal Q}\!
       \Re(q\beta_s)\Re(v\beta_t)\Re(qv\beta_u)
 = -2\Re\big(\overline{\beta_t\beta_s}\,\beta_u\big),
\]
since $\sum_{q\in\mathcal Q}\Re(qz)q=\bar z$. Set $u=ts$.
The squared norms of $\beta_t\beta_s$ and $\beta_{ts}$ and their
inner product all equal $\sigma(n_t n_s)$. This gives composition.
An idempotent of norm one equals one, and $s^\dagger s=n_s$ gives
the adjoint formula. Clearing denominators proves the assertion
for rational homomorphisms. All comparisons used finitely many
maps at a time with the same tests, so restrictions to smaller
lists agree.
\end{proof}

For fixed $p$ and a fixed map on a residue field sector the
coordinates of $b_\omega$ are Borel. Indeed one may fix the
thickness, the widths and the finitely many matrices needed for
polynomial interpolation with the four tests. The lengths in
this interpolation are Borel by \cite[Lemma~9.21]{OA}.
For an endomorphism $\Pi$ with $\Pi^\dagger\Pi=q$ we have
\[
 2\Re b_\omega(\Pi)=\sigma(\Pi+\Pi^\dagger),\qquad
 |b_\omega(\Pi)|^2=q.
\]
Both identities on the two-dimensional summand also follow by
taking the symplectic adjoint there, which is the adjugate.

\subsection{The two directions of a crossing}

Let $a$ be arithmetic Frobenius at the selected place of the
finite Galois extension of $\Q$ over which the data are defined.
For a fixed vertical index $j$ let $X_{j[g]}$ denote the
horizontal object with its action transported by the colour $g$.
For $k\ge1$ put $q=p^k$. On going up from a band $I$ to
$I+k\log p$ the colours satisfy $g=a^k g'$. Write
\begin{equation}\label{cr:relative}
 \Phi:\bar X_{j[g']}\longrightarrow\bar X_{j[g]},\qquad
 r^{(k)}_{a,g',j}=q^{-1/2}b_\omega(\Phi)
\end{equation}
for the relative $q$-power Frobenius and its normalized coordinate.
Conjugate polarizations give $\Phi^\dagger\Phi=q$.
The coordinate $r^{(k)}_{a,g',j}$ is a unit quaternion and is
the ordered product of the $k$ one-step coordinates by
Proposition~\ref{cr:graph}.

\begin{proposition}\label{cr:transport}
With the data at the beginning of this section, the crossing
intertwines the phase projections by
\begin{equation}\label{cr:rule}
 (t,g,\gamma_{g,j})\longmapsto
   (t+k\log p,g',\gamma_{g,j}r^{(k)}_{a,g',j}).
\end{equation}
This holds for each allowed duration, for all the marked indices
together. In particular, writing $r_{a,g',j}=r^{(1)}_{a,g',j}$,
we have $\gamma'_{g',j}=\gamma_{g,j}r_{a,g',j}$ for one step.
\end{proposition}

\begin{proof}
We adapt \cite[Proposition~9.30]{OA}. The additional points
are the choice of unramified labels, the range of the cone
formula, and the use of a finite collection of vertical packets
which may leave a small part of the slot uncovered.

\smallskip
\noindent\emph{Labels.}
A finite table of upper horizontal points $P'$ unramified at $p$
can be read over one finite Galois field unramified there. For a
fine colour $\rho$ over $g'$, the dual crossing down has lower
colour $a^k\rho$ and point $P=a^kP'$, using the lift of $a$ at
the selected place. Its coefficient on the vertical axis has
label
\begin{equation}\label{cr:label}
 (a^k\rho)^{-1}P=\rho^{-1}P'.
\end{equation}
Taking the full inverse image by the common dyadic multiplication
preserves this equality and unramifiedness, as $p$ is odd. Thus
the \emph{ordinary horizontal} points satisfy $\bar P=\Phi\bar P'$.
The graph in \eqref{cr:relative} has no extra multiplication
factor.

Here is why one can use unramified labels to generate each fixed
paired cone. After ordinary replacement on a frequency and age
cell, write $L_1,L_2$ for the physical polarizations on the two
axes and $b$ for a strictly admissible diagonal depth. For a
large divisible $m$ choose a finite map to $\mathbb P^d$ on the
diagonal given by $m(L_1+L_2)$ with a fibre $\Xi$ which is
étale also at the selected prime and its conjugates. Intersect
$d$ general hyperplanes transversally in a very ample embedding,
then take one section avoiding the intersection. One may first
make these choices over finite extensions of the residue fields
and then lift by weak approximation after adjoining sufficiently
many roots of unity of order prime to $p$. The generic conditions
are open and can be met in the same congruence classes.
The finite étale fibres give labels whose normal closure is
unramified at $p$.

Suppose an ordinary section at divisible level $n$ vanishes
to total order $nb$ at each $(P,P)$ with $P\in\Xi$. If its
first nonzero normal term on the diagonal is of order $i<nb$,
its coefficients are sections of $n(L_1+L_2)$ vanishing on
$\Xi$ to order at least $nb-i$, by triviality of the conormal
bundle. The pushforward of the structure sheaf under the finite
flat map embeds in a sum of $\mathcal O(c_m)$ for fixed $c_m$.
Hence the coefficients give polynomials of degree at most
$n/m+c_m$, vanishing to order at least $nb-i$ at the image point.
It follows that $i/n\ge b-1/m-c_m/n$. For real widths one can
first increase the physical polarizations to rational ones,
multiplying by sections of the excess lines nonzero at the
chosen points. The same argument works in the special fibre.
First let $n$ tend to infinity, then $m$ tend to infinity.
The diagonal filtration and continuity in the depth give the full
normalized rank. The local comparison of Proposition~\ref{co:ordinary}
on the cells, with a small inward rounding of the depths, now
gives the same cut from these labels in the slot. Equivalently,
use the independent rectangles of Proposition~\ref{co:law} on
fibres chosen by the same unramified construction. Their limiting
length exhausts that of the specialized cut. The finite approximating
tables may depend on $p$.

\smallskip
\noindent\emph{Commutation.}
Write $B=e^t$ on $I$, $B_-=\inf_{t\in I}e^t$ and let $h$
be the thickness. Fix $\lambda\ge\sup_I B$ and
$\lambda'\ge q\sup_I B$ as the prices of age on the two bands.
In the dual convention the two families of
slots embed into one another on an interval of duration $D_0$
at a cost in thickness of
\[
                  \Delta=D_0/(B_-\log p)
\]
per crossing \cite[Lemma~6.55]{OA}. Composites are the thickness
inclusions, strict for subdivision in duration. We can therefore
compute in a common enlargement, using only finite stages and
discarding objects of evaluated length zero.

Apply an upper phase projector to a lower slot by crossing up and
back. For any finite set of lower trials construct the upper
projector using other axes. The two changes of label cancel by
\eqref{cr:label}, so each vertical packet maps into the packet
with the same label. The omitted ordinary horizontal and test
factors can be kept as external factors throughout both crossings.
Thus a lower generating rectangle satisfying
$Bv+z_0+\lambda u\le e$ at vertical and horizontal depths $v,z_0$
and age $u$ maps into the corresponding cone at threshold
$e+2\lambda\Delta$. The same containment holds for the trial
tests by naturality of the section maps on the common diagram.
It is preserved by finite joins and meets.

We check that this displacement has no effect on the limiting
phase. Use a dyadic change of vertical coordinate by $d_0=2^l$
and write $R=d_0^{-2}$. In terms of the new coordinate the old
width $d_0^2 A$ gives limiting widths $(A,R,\ldots,R)$.
Normalize its length to $A$ by absorbing a constant in the slot
multiplier. Use $(c,R,\ldots,R)$ horizontally. The calibrated
length and form densities on the lower band for vertical mark
$y$ and horizontal mark $z$ are
\begin{align}
 D_e(B,u)&=\frac{(e-\lambda u)_+^d}{d!\kappa_X B^d}
                         \left(\frac{B+1}{R}\right)^{d-1},
                         \label{cr:density}\\
 &D_e(B,u)(c+BA),\qquad
 D_e(B,u)|\alpha\sqrt B\,\gamma+\beta|^2
                     \quad\text{on }\alpha y+\beta z .\notag
\end{align}
Indeed the matched polarization has entry $BA+c$ at $\sigma$ and
$(B+1)R$ at the other $d-1$ places. The two normalization factors contribute
$\kappa_X^2 R^{2d-2}$ and the change of physical vertical depth
contributes $B^{-d}$. The upper band uses $qB,c',\gamma',z'$,
with the \emph{same} $y$.

Take $A=c=R$ for the approximating trials and $e=\eta R$, where
$\eta>0$ is fixed sufficiently small. Then $D_e/R$ tends uniformly
on each fixed box to a strictly positive function of frequency,
and replacing $e$ by $e+2\lambda\Delta$ changes this ratio by
$O(1/R)$ as $R\to\infty$ through powers of four. The same bound
holds for the changes of the coefficients of the two success
rates, proportional to $D_e(c+BA)/(Ac)$ and
$D_e\sqrt B/\sqrt{Ac}$. Therefore the increasing tests in
Section~\ref{mom:main} and Lemma~\ref{co:events} approximate a
lower phase event and its complement at both thresholds simultaneously.
To see this first
for a coordinate half-space, choose a level outside the atoms at
both thicknesses, take $R$ large and then a sufficiently long
finite sample. Finite combinations and approximation in measure
for the sum of the two laws give the Borel case. Thus the upper
projector preserves both images of the lower splitting. Reversing
the roles proves commutation in the common enlargement.

\smallskip
\noindent\emph{The common residue slot.}
For any fixed increase in thickness the crossings are available
on a tail of the dyadic durations. Replacing the finitely many
earlier terms by zero leaves the residue object unchanged. In this
category the two slots of equal thickness have the same image in
a common enlargement, since their sum lies in arbitrarily small
enlargements of either and lengths are continuous. The same holds
for the corresponding subbands and the packets in \eqref{cr:label}.
For a fixed additional active cone, let the thickness increase tend
to zero in the rectangle containment proved above. Continuity of
\eqref{cr:density} proves that each band's projectors preserve
the other's active cone.

Products of the commuting projections now give a joint probability
on $(B,\gamma,\gamma')$ on each colour of positive mass, where the
second frequency is $qB$. In fact they give a finitely additive
law on the rectangle algebra with regular countably additive
marginals. For a decreasing sequence with empty intersection,
approximate each member from within by a finite union of compact
rectangles, with errors of arbitrarily small total mass controlled
by the marginals. A finite intersection of the approximants is
empty, proving countable additivity. The fraction of the slot on
any such cell is independent of the width $A$ on a fresh active
axis. Before imposing a cone this projected length is affine on
all $A>0$ and lies between zero and the full length $C_0A$,
so it is proportional to $A$. The same fractions are obtained
upon activating an unused axis, by the compatibility with
restriction and external factors. In particular at $A=R$
the original width is $d_0^2 R=1$, independently of the chosen
power of four. The two projections may be read without that axis.
Thus we may choose $R$ after fixing a cell of positive joint mass.

\smallskip
\noindent\emph{A finite list of packet maps.}
Write $r_\omega=r^{(k)}_{a,g',j}$. Suppose a closed product cell
of joint mass $\theta>0$ satisfies
\begin{equation}\label{cr:gap}
                     |\gamma'-\gamma r_\omega|\ge\xi>0 .
\end{equation}
On the active axis set $A_0=c=c'=R$. Use vertical packets of
depth at most one, two horizontal packets of depth one, and the
graph quotient of $\Phi$ with $H=3$. Choose
$e=e'=\eta R$ with fixed $\eta>0$ sufficiently small for both
bands. Then take $R$ sufficiently large for the graph and jet
surjections and for
\[
 e>\sup_I B+1+\lambda h,\qquad e'>q\sup_I B+1+\lambda'h .
\]
These choices work on the whole tail $A,c,c'>R/2$. Indeed the
physical polarizations on every embedding have a lower bound
which is a positive multiple of $R$, depending only on the fixed
bands. The vanishing argument for \eqref{cr:vanish} applies also
on the diagonal at depth a small multiple of $R$. The single
point interpolation with a fixed ample margin holds at the
lower end, and multiplication by a section of the excess line
nonzero at the point preserves it under increase of width.
For Proposition~\ref{co:ordinary} apply the same interpolation
argument to a neighbourhood of one third of the lower physical
polarization. The extra pullback of a very ample line by the
difference map in Proposition~\ref{co:law} costs a fixed multiple
of $\eta R$ in the two physical polarizations, so it too fits
after reducing $\eta$. Enlarging the selected entry leaves
these margins available. Each application involves only fixed widths, so the
constants for approximating the cuts may depend on them.
This order of choice lets us increase
$A$ while keeping the two horizontal lengths
\[
                  l=l'=\frac{1}{d!\kappa_X R^{d-1}}
\]
strictly positive and fixed.

Choose $0<\delta<\theta/2$ and a rational
\begin{equation}\label{cr:large}
                 A_1>\max\left\{A_0,\frac{2A_0cc'}{\theta ll'}\right\}.
\end{equation}
At $A_1$ take finitely many vertical packets spanning at least
$(1-\delta)C_0A_1$ in the dual slot, with labels unramified at $p$.
The filling argument in Proposition~\ref{co:ordinary} can
be used with the additional bound one on their depths. Approximate
the physical polarization from below by a rational ample $L$,
losing less than half the allowed error. As long as the unused
normalized dimension exceeds a fixed positive tolerance, choose
$\alpha>0$ so that $\chi(L)-\chi((1-\alpha)L)$ is smaller
than that tolerance. At a fixed divisible level $n_0$ the old
vanishing conditions then leave a nonzero section $s$ of
$n_0(1-\alpha)L$ by dimension count, independently on the generic
and the specified special fibres. Choose a new point off its zeros
on each fibre, avoiding also the old points, by the transverse
fibre construction above. Multiplying sections of $n\alpha L$ by
$s^{n/n_0}$ fills the jets there up to a uniform small positive
depth at most one, while preserving the old vanishings. Each step
adds at least a fixed positive normalized dimension until the
tolerance is reached. The model surjections give local independence
by the packet comparison. Impose the finitely many conjugate
conditions in this construction before fixing the labels. On
each finer colour take the corresponding horizontal pair $P,P'$
of \eqref{cr:label}. The two phase projections preserve each
summand of the finite colour refinement, as their approximants
do. The crossing matches the summands by \eqref{cr:label}.
One may therefore compute the bound below separately on each
summand and add, since the two horizontal packet lengths are
independent of the colour. All subsequent comparisons use this
fixed list on the entire segment from $A_0$ to $A_1$.

Return to the original convention and let $r(A)$ be the image
length of the map to the list of triple packets on the cell
\eqref{cr:gap}. It has three factorizations beginning with
surjections. They are the two respective cone quotients tensored
with the other horizontal axis, and the vertical slot tensored
with the graph quotient \eqref{cr:graphsize}. For the first two
use the displayed threshold inequalities, and for the third use
$1+1<3$ and $\bar P=\Phi\bar P'$. Their section actions respect
the packet maps. Indeed, on a horizontal jet the generating
sections give the Koszul complex on a zero-dimensional local
scheme. On a vertical packet we use the single packet exactness
and compatibility of contractions in Sections~\ref{fl:main}
and~\ref{co:main}. The two phase projectors act on the vertical
slot, preserving the individual packets and both cones, hence
taking their joint summand preserves the three surjections.

We check the hypotheses of Proposition~\ref{eu:variation} on
each part of a finite subdivision of the cell. Its source $S$
is the corresponding summand of the vertical slot tensored
with the two full horizontal axes. The target is the direct sum
of the triple packets on this part. The map to each packet
separately is surjective, as are the maps to the three
intermediate quotients. Their kernels have exact generating
complexes by the exact sequences of complexes. Hence these
surjections extend to mixed widths and after adjoining tests
by Lemma~\ref{eu:extension}. Each quotient has length bounded by
that of $S$, and the target by the number of packets times that
length. The unprojected source has the required diagonal
dependence by the ordinary and elliptic actions. Applying
Lemma~\ref{eu:affine} first to its summand and then to these
quotients gives the same dependence for all the objects in the
comparison. Tensoring in the residue category is exact and
multiplies lengths by \cite[Lemma~9.21]{OA}.

At $A_0$ we have $r(A_0)\le C_0 A_0cc'$. At $A_1$ the vertical
span on the cell has length at least $(\theta-\delta)C_0 A_1$.
On adding each new triple in the dual picture, quotient first by
the previous vertical span tensored with both full horizontal
axes. The resulting contribution is the new vertical dimension
times $ll'$ by exactness and multiplicativity of the residue
tensor product. The original gain is at least this large. Thus
\begin{equation}\label{cr:strict}
 r(A_1)\ge ll'(\theta-\delta)C_0 A_1> r(A_0).
\end{equation}

\smallskip
\noindent\emph{The three rows.}
Subdivide the cell into products of diameter at most $\epsilon$
in frequency and in each phase. For representatives $B_0,\gamma_0,
\gamma'_0$ of the individual parts set
\[
 u_1=y-\sqrt{B_0}\gamma_0z,\qquad
 u_2=y-\sqrt{qB_0}\gamma'_0 z',\qquad
 u_3=z-\sqrt q\,r_\omega z'.
\]
Put $\alpha=\sqrt{B_0}\gamma_0$,
$\beta=\sqrt{qB_0}\gamma'_0$ and
$d_*=\beta-\alpha\sqrt q\,r_\omega$. Then
\[
 u_1+\alpha u_3-u_2=d_*z',\qquad
 |d_*|\ge\sqrt{qB_-}\,\xi
\]
by \eqref{cr:gap}, choosing the representatives in the closed
product cell. Since $y=u_2+\beta z'$, the required left
multiples, with coefficients bounded independently of the mesh,
are
\[
 y=(\beta d_*^{-1})u_1+(1-\beta d_*^{-1})u_2
                  +(\beta d_*^{-1}\alpha)u_3 .
\]
The rank variation inequality of Proposition~\ref{eu:variation}
(cf.\ \cite[Lemma~9.16, (9.21)]{OA}) bounds the increase on
this part by a fixed constant times
\[
      \int_{A_0}^{A_1}\sum_{i=1}^3\mathcal H_{i,A}(u_i,u_i)\,dA ,
\]
where the forms belong to the three intermediate quotients on
that part. The last integrand vanishes by \eqref{cr:graphsize}
and positivity on direct summands. For the first, fix the lower
frequency and phase parts, then sum over the upper phase parts.
The row $u_1$ stays fixed, so positivity bounds this sum by the
whole lower marginal form. Formula \eqref{mom:cal} for this
marginal holds throughout the segment: it holds at the dense
set of rational square widths with strict margins, and the
length polynomials and their derivatives extend continuously
to the segment. By \eqref{cr:density} its value is
at most $O(\epsilon^2)c'$ times the integral of $D_e$ on that
lower part. For the second row reverse the order, using the
upper marginal with external factor $c$. Both total integrals
are finite and independent of $A$. This argument never requires
a formula for either cone conditional on the other band's phase.
Summing over the mesh gives
\[
 0<r(A_1)-r(A_0)\le C_1(A_1-A_0)\epsilon^2 .
\]
The list in \eqref{cr:strict} and all widths are fixed before
$\epsilon\downarrow0$, a contradiction. Countably many such
closed products cover the complement of the graph of
\eqref{cr:rule}, proving transport in the residue category.

\smallskip
\noindent\emph{Recovering positive durations.}
Take the product of a lower projector and the complement of
the corresponding upper projector. It is an idempotent in the
common enlargement, zero in the residue category. On an interval
of integer duration $D_0$ represent two consecutive applications
by $f:X_0\to X_1$ and $f':X_1\to X_2$, with the same increases
of thickness at each application. Commutation and compatibility
of the paths give $f'f=\iota f$ for the thickness inclusion
$\iota:X_1\hookrightarrow X_2$. Filter $J_0=\operatorname{im}f$
by intersection with the subdivision filtration on $X_1$ at
step $b=2^{-n}$. Since $f'|_{J_0}=\iota|_{J_0}$ and $\iota$
is strict, each grade of $J_0$ injects into the image of the
corresponding graded map of $f'$. By compatibility with cuts and
shifts this latter image has the length of the same product on an
interval of duration $b$, hence length $o(b)$ by
\cite[Lemma~9.21]{OA}. There are $D_0/b$ grades, so $J_0$ has
evaluated length zero. This use of the second map avoids assuming
strictness of $f$.

Cutting proves vanishing for each shorter duration. For any
smaller admissible thickness increase, include the target in
the larger one and use injectivity. Interchanging the roles of
the projectors gives the other inclusion. Finally the same
argument holds on every marked index with the same $\omega$.
The resulting intertwining identities multiply on finite
intersections. They pass to Borel sets by approximation in the
sum of the source measure and the transported target measure
at that evaluation. This proves \eqref{cr:rule} on the joint
system.
\end{proof}

\section{Checks in Lean}\label{app:lean}

A separate project in Lean 4.6.0 with Mathlib v4.6.0 checks
selected algebraic steps in Appendices~\ref{geo:main},
\ref{co:main} and~\ref{mom:main}. Names below are relative
to the namespace \texttt{NewformComparison}.

\smallskip\noindent
\emph{Residual sections.}
In Section~\ref{co:replacement} let $M$ be multiplication on
the residual sections and $J$ the additional Taylor table.
The theorem \texttt{Divisor.divisor\_and\_jets\_on\_thickenings}
starts from the two nonzero maximal minors of $M$ and $JM$ on
the special fibre. Over every quotient of the local ring it gives
the projector description of $\ker M^\vee$, injectivity of
$J^\vee$ and disjointness of its image from that kernel.
The theorem \texttt{Fibre.graded\_bound\_of\_minors} applies
the calculation on successive grades when the coordinate maps
detect zero modulo the base. If the witnesses may be chosen freely,
\texttt{Fibre.Coordinates} on a grade is equivalent to
$U\cap V\subseteq K$. Indeed, for the converse take $M=J=(1)$
over $\F_2$ with zero ideal and send $W$ to zero if $W\subseteq V$
and to the whole line otherwise. This map is monotone and detects
zero on $U$ modulo $K$ by the assumed inclusion.
The theorem \texttt{Grading.pencil\_grading} compares two
filtered subobjects by the length valuation, without choosing
a simultaneous splitting.

\smallskip\noindent
\emph{Projection and local comparison.}
The theorem \texttt{Saturation.from\_finite\_charges} proves
the passage from the stated comparison data to exact intersection
in Lemma~\ref{geo:compare}.
The input on the model is an upper bound for the sum of the
graded intersection lengths, together with the inclusion of
the known base. The two finite charges are compared in the
initial spaces. The predicate \texttt{Saturation.Compared} allows
the ambient lattices and lifts to vary with the finite test.
Their simultaneous realization in one arithmetic system is a
paper argument. The proof first projects and shortens the
specialization, then takes the detecting limit in rank distance.
Finally it exhausts $[f>0]$ by the levels at $D/(n+1)$.
The long intervals may vary with $n$. In particular
\texttt{Charge.excess\_le} proves the upper bound in
\eqref{geo:defect}. The convergence of the cuts and the
transfer of the individual finite charges are inputs from
Appendix~\ref{geo:main}. For strictly increasing length, the
existential bound \texttt{Local.GradedBound} is equivalent to
the model intersection identity. In the reverse direction one
may use the single step from zero to the full space. The
geometric content of this input is the construction of the
coordinate maps and minors on the actual grades in
Section~\ref{co:replacement}.

\begin{samepage}
\smallskip\noindent
\emph{Thresholds.}
The theorem \texttt{Thresholds.eliminate\_age} proves the
signed identity in Section~\ref{mom:main} for any $g+1$ distinct
nodes. The proof with positive weights appears in
\texttt{Thresholds.recover\_phase}. For the stated windows and $M\ge2$,
\texttt{Thresholds.window\_age\_bound} bounds the decrease of
$R$ per unit of age by $2A_1(t)(g+1)g(2g+2)^{g-1}/M$.
The finite prefix formula is
\texttt{Thresholds.correction\_by\_prefixes}.\par
\end{samepage}

These checks cover the indicated implications. The construction
of the geometric and arithmetic data, the analytic argument
and Theorem~\ref{thm:main} as a whole are proved on paper.


\medskip
\begin{thebibliography}{99}

\bibitem{Arthur}
J.~Arthur,
\href{https://www.math.toronto.edu/arthur/pdf/Classifying_automorphic_representations.pdf}{\emph{Classifying automorphic representations}},
in \emph{Current Developments in Mathematics 2012}, especially
Theorem~4.4 of the linked text.

\bibitem{BLGG}
T.~Barnet-Lamb, T.~Gee and D.~Geraghty,
\href{https://arxiv.org/abs/0912.1054}{\emph{The Sato--Tate conjecture for Hilbert modular forms}},
J. Amer. Math. Soc. \textbf{24} (2011), 411--469.

\bibitem{Blasius}
D.~Blasius,
\href{https://arxiv.org/abs/math/0511007}{\emph{Hilbert modular forms and the Ramanujan conjecture}},
in \emph{Noncommutative Geometry and Number Theory},
Aspects Math. \textbf{E37}, Vieweg, 2006, 35--56.

\bibitem{JF}
W.~Chen,
\href{https://hexagonmath.org/abs/2612.04694v2}{\emph{Joint Frobenius distributions for elliptic curves
over $\Q$ and the strong Tate conjecture}},
Hexagon preprint 2612.04694v2 (2026).

\bibitem{NF}
W.~Chen,
\href{https://hexagonmath.org/abs/2612.04779v1}{\emph{Joint Sato--Tate for elliptic curves over arbitrary number fields}},
Hexagon preprint 2612.04779v1 (2026).

\bibitem{Faltings}
G.~Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten
\"uber Zahlk\"orpern}, Invent. Math. \textbf{73} (1983), 349--366.
Erratum, Invent. Math. \textbf{75} (1984), 381.

\bibitem{HT}
P.~Humphries and J.~Thorner,
\href{https://arxiv.org/abs/2103.05634v2}{\emph{Zeros of Rankin--Selberg $L$-functions in families}},
Compos. Math. \textbf{160} (2024), 1041--1072.

\bibitem{LMFDB}
The LMFDB Collaboration,
\href{https://www.lmfdb.org/ModularForm/GL2/Q/holomorphic/23/2/a/a/}{\emph{Classical modular form orbit 23.2.a.a}},
The L-functions and Modular Forms Database, coefficient field and
Fourier expansion.

\bibitem{MilneAV}
J.~S.~Milne, \href{https://www.jmilne.org/math/xnotes/AVs.pdf}{\emph{Abelian varieties}},
in \emph{Arithmetic Geometry}, Springer, 1986, 103--150.
Corrected version, 2022.

\bibitem{NT}
J.~Newton and J.~A.~Thorne,
\href{https://doi.org/10.4007/annals.2026.203.1.4}{\emph{Symmetric power functoriality for Hilbert modular forms}},
Ann. of Math. (2) \textbf{203} (2026), 283--347.
\href{https://arxiv.org/abs/2212.03595}{Preprint version}.

\bibitem{OA}
OpenAI,
\href{\oapdf}{\emph{The Riemann hypothesis for elliptic curves over $\Q$
and their symmetric powers}}, 19 December 2026.
The linked PDF and \href{\oaurl}{\TeX{} source} are fixed at
\href{https://github.com/openai/math/commit/25d68c071b4859f800ddbe07a3d51f37830104d2}{\texttt{openai/math}, commit \texttt{25d68c071b48}}.

\bibitem{OS}
P.~O'Sullivan,
\href{https://arxiv.org/abs/0908.0626}{\emph{Algebraic cycles on an abelian variety}},
J. Reine Angew. Math. \textbf{654} (2011), 1--81.

\bibitem{Ribet}
K.~A.~Ribet,
\href{https://doi.org/10.1007/BFb0063943}{\emph{Galois representations attached to eigenforms with Nebentypus}},
in \emph{Modular Functions of One Variable V}, Lecture Notes in
Math. \textbf{601}, Springer, 1977, 17--51.

\bibitem{Ribet80}
K.~A.~Ribet,
\href{https://math.berkeley.edu/~ribet/Articles/annalen_253.pdf}{\emph{Twists of modular forms and endomorphisms of abelian varieties}},
Math. Ann. \textbf{253} (1980), 43--62.

\bibitem{RibetAV}
K.~A.~Ribet,
\href{https://math.berkeley.edu/~ribet/Articles/korea.pdf}{\emph{Abelian varieties over $\Q$ and modular forms}},
in \emph{Modular Curves and Abelian Varieties}, Progr. Math.
\textbf{224}, Birkh\"auser, 2004, 241--261.

\bibitem{Thorner}
J.~Thorner,
\href{https://doi.org/10.1093/imrn/rnaf307}{\emph{Exceptional zeros of Rankin--Selberg $L$-functions and joint Sato--Tate distributions}},
Int. Math. Res. Not. IMRN (2025), no.~20, rnaf307.

\bibitem{Wald}
M.~Waldschmidt,
\href{https://webusers.imj-prg.fr/~michel.waldschmidt/articles/pdf/SurveyTrdceEllipt2006.pdf}{\emph{Elliptic functions and transcendence}},
in \emph{Surveys in Number Theory}, Dev. Math. \textbf{17},
Springer, 2008, 143--188.

\end{thebibliography}
\end{document}